\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm,top=23mm,bottom=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage[hidelinks,pdfauthor={Mario Berta, Marco Fanizza, Thomas C. Fraser},
 pdftitle={The quantum entropy cone beyond strong sub-additivity}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\rank}{rank}
\newcommand{\id}{\mathbf 1}
\newcommand{\norm}[1]{\lVert #1\rVert}

\newcommand{\av}[2]{\mathbb E_{#1}\!\left[#2\right]}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,decorations.pathreplacing}
\definecolor{wireink}{HTML}{23394B}
\definecolor{prep}{HTML}{136D71}
\definecolor{testink}{HTML}{394793}
\definecolor{pairink}{HTML}{8A4716}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\bra}[1]{\langle #1\rvert}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\tr}{\Tr}
\newcommand{\avg}[2]{\av{#1}{#2}}
\newcommand{\eps}{\varepsilon_n}
\newcommand{\spec}[2]{\mathcal L_{#1}(#2)}
\newcommand{\ok}{\mathsf K}
\newcommand{\env}{\mathsf E}

\newcommand{\F}{\mathcal F}
\newcommand{\indic}[1]{\id\{#1\}}
\newcommand{\qcone}{\overline{\Sigma_N^*}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:#1}}
\tikzset{wire/.style={draw=wireink,line width=.6pt},
 flow/.style={wire,-{Stealth[length=1.8mm]}},
 make/.style={draw=prep,fill=prep!6,rounded corners=2pt,line width=.65pt},
 gate/.style={draw=testink,fill=testink!5,rounded corners=2pt,line width=.65pt},
 env/.style={draw=pairink,fill=pairink!5,rounded corners=2pt,line width=.65pt},
 note/.style={font=\small,text=wireink},
 every picture/.style={every node/.style={text=wireink,font=\small},inner sep=2pt}}
\title{\vspace{-2.6em}\LARGE\bfseries The quantum entropy cone\\[2pt] beyond strong sub-additivity}
\author{Mario Berta \and Marco Fanizza \and Thomas C.~Fraser}
\date{}
\begin{document}
\maketitle
\vspace{-2.4em}

\begin{abstract}
We prove that for every $N\geq 5$, the quantum entropy cone of
$N$ parties is strictly contained in the cone defined by strong
sub-additivity and weak monotonicity. Our proof replaces the
classical copy lemma with a quantum argument based on purification
and post-selection. By controlling the spectrum of the environment
arising from the preparation of auxiliary systems, we derive an
unconditional linear entropy inequality that separates an extreme
ray of the five-party outer cone. Iterating this five-party
construction gives a hierarchy of increasingly tight outer bounds
that stabilises at depth four. The dual of the resulting
outer cone has $1\,652\,818$ classes of extreme rays beyond the
basic inequalities, up to permutations including the purifying
system. For six parties, we
derive an additional inequality independent of all groupings of our
five-party inequalities. For four parties we prove that every
inequality obtained by this construction follows from strong
sub-additivity and weak monotonicity.
\end{abstract}

\section{Introduction}

Given a state on $N$ quantum systems, form the vector of the von
Neumann entropies of its $2^N-1$ nonempty marginals. Which linear
inequalities hold for every such vector, irrespective of the
dimensions of the systems? Write $\Sigma_N^*$ for the set of entropy
vectors. Since a linear inequality passes to limits, our question
amounts to determining the closed convex cone $\qcone$
\cite{Pippenger,CDW}.

We use logarithms to base two and work in finite dimensions unless
otherwise stated. Juxtaposition denotes the joint system. We write
$S(U)=-\tr\rho_U\log\rho_U$ and $S(\varnothing)=0$, and use
\[
  S(U\mid V)=S(UV)-S(V),\qquad
  I(U:V\mid W)=S(U\mid W)-S(U\mid VW)
\]
for the conditional entropy and conditional mutual information.
For trivial $W$ the latter is the mutual information $I(U:V)$.
A subscript on $S$ or $I$ specifies the state when necessary.

For disjoint systems $U,V,W$, strong sub-additivity and weak
monotonicity \cite{LR} say, respectively,
\[
 I(U:V\mid W)\ge0,\qquad
 S(U\mid V)+S(U\mid W)\ge0 .
\]
These inequalities define a polyhedral outer bound $\Sigma_N$,
the \emph{basic cone}. We call an assignment of numbers to the
subsets of the $N$ systems an \emph{entropy table}. We set the entry for
the empty set to zero. A table in $\Sigma_N$ is called basic.
Whether it is the entropy vector of a state is a separate question.

Pippenger showed that $\qcone=\Sigma_N$ for $N\le3$
\cite{Pippenger}. For larger $N$, Linden and Winter \cite{LW}
and Cadney, Linden and Winter \cite{CLW} obtained further
inequalities under the assumption that certain instances of strong
sub-additivity hold with equality. In the four-party inequality
of Linden and Winter, Majenz \cite[Theorem~2.9]{Majenz} showed that
one of the three conditional mutual informations required to vanish
can be retained as an additive error term.

A constrained inequality can rule out the existence of a state
with a prescribed table. It may still be possible to approximate
that table arbitrarily well by entropy vectors of states for
which the equalities hold only approximately.
To exclude this possibility we seek an unconditional inequality.

We prove that
\[
             \overline{\Sigma_N^*}\subsetneq\Sigma_N
                       \qquad(N\geq 5).
\]
It suffices to prove this for five parties, since we can adjoin
trivial systems.

Consider the correlations across the partition $AB:CD$. By
strong sub-additivity, neither $I(B:C)$ nor $I(A:D)$ can exceed
$I(AB:CD)$. Their sum, however, can count the same information
twice. For instance, if all four systems carry the same fair bit,
each of these three mutual informations is one bit. How large
can the excess be? Our bound involves a fifth system $X$ and a
purifying system $Y$.

\begin{theorem}[Five-party inequality]\label{th:main}
Let $\rho_{ABCDX}$ be a state of five quantum systems and let
$\rho_{ABCDXY}$ be any purification. Write
\begin{equation}\label{eq:d}
 z=I(AB:CD),\qquad r=I(B:C),\qquad s=I(A:D).
\end{equation}
Then
\begin{equation}\label{eq:main}
\boxed{\begin{aligned}
 r+s-z \;\le\;{}& I(X:Y)+I(A:B\mid C)+I(A:B\mid D)\\
 &{}+I(X:DY\mid B)+I(Y:CX\mid A)\\
 &{}+3\big[I(B:AC\mid X)+I(A:BD\mid Y)\big]\\
 &{}+3\big[I(D:AC\mid B)+I(C:BD\mid A)\big]\\
 &{}+12\big[(z-r)+(z-s)\big]-6|r-s| .
\end{aligned}}
\end{equation}
The two linear inequalities obtained by replacing $|r-s|$ with
$r-s$ and $s-r$, respectively, each separate an extreme ray of
$\Sigma_5$. They hold also in arbitrary dimensions whenever the
marginal entropies occurring in them are finite.
\end{theorem}

This is an inequality on five systems. By purity every entropy
involving $Y$ equals the entropy of the complementary subset of
$ABCDXY$. For instance,
$I(X:Y)=S(X)+S(ABCDX)-S(ABCD)$.

The differences $z-r$ and $z-s$ measure how much mutual information
we lose by retaining just one of the two pairs. The last line of
\eqref{eq:main} is nonnegative, since it can be written as
\[
 6\big[(z-r)+(z-s)\big]+12\min\{z-r,z-s\}.
\]
In particular, suppose that each pair accounts for all the
correlation across $AB:CD$ and that the conditional mutual
informations on the right vanish. Then \eqref{eq:main} reduces
to $I(X:Y)\ge I(AB:CD)$. Equality holds for the state
$(\ket{000000}+\ket{111111})/\sqrt2$ on $ABCDXY$.

The distinction between the two cones is already visible in
this special case. Section~\ref{sec:separation} gives a basic
table with $r=s=z=2$ on which $I(X:Y)$ and all the conditional
mutual informations in \eqref{eq:main} vanish.
It violates both linear inequalities by two bits. Moreover, it
spans an extreme ray of $\Sigma_5$, meaning that it cannot be
written as a sum of two nonproportional basic tables.

In independent work, Peng \cite{Peng} also uses spectral
estimates for post-selection and reports a separation from the
basic cone for twelve parties and nonpolyhedrality of the quantum
entropy cone for twenty parties.

\subsection*{The copy lemma and post-selection}\label{sec:copy}

How can one obtain a new inequality by using only entropy inequalities
one already knows? In classical information theory the inequalities
that follow from the nonnegativity of conditional entropy and
conditional mutual information are called the Shannon inequalities.
Zhang and Yeung \cite{ZY} were the first to find a linear entropy
inequality beyond these. The key to one proof is the following
\emph{copy lemma} \cite[Lemma~2]{DFZ}.

Given jointly distributed random variables $A,B,C,D$, draw $R$
according to the conditional law of $C$ given $AB$, using independent
randomness. Then
\begin{equation}\label{eq:copy}
             p_{ABR}=p_{ABC},\qquad I(CD:R\mid AB)=0,
\end{equation}
where we identify the alphabets of $R$ and $C$. The original joint
law is unchanged. We may now apply the Shannon inequalities to
five variables and use \eqref{eq:copy} to eliminate entropies
involving $R$. Section~\ref{sec:zy} gives the argument explicitly.

Can we use the Zhang--Yeung inequality itself to obtain a
five-party quantum inequality? One might try conditioning every
term on a fifth system $E$, replacing $S(J)$ by $S(J\mid E)$.
Sun \cite{Sun} and Fanizza \cite{Fanizza} found violations of this
inequality on pure states and on fully separable states, respectively.
This leaves open the question about the original four-party
inequality. On classical inputs our inequality
\eqref{eq:main} follows from the Shannon inequalities
(Remark~\ref{rem:classical}).

To see how the copy argument itself can be adapted, it is
instructive to make the classical copy by rejection sampling. Choose
$R$ uniformly on the alphabet $\mathcal C$ and, given $a,b,r$,
accept with probability $p_{C\mid AB}(r\mid a,b)$. For every input
tuple of positive probability the chance of acceptance is
\[
  \frac1{|\mathcal C|}\sum_r p_{C\mid AB}(r\mid a,b)=\frac1{|\mathcal C|}.
\]
Conditioning on acceptance therefore preserves the input law and
gives precisely \eqref{eq:copy}. On $n$ copies the probability is
$|\mathcal C|^{-n}$. Its smallness causes no difficulty. What
matters is its independence of the input.

A quantum copy in this sense is impossible even when $B,D$ are
trivial and $AC$ is a maximally entangled pair of qubits. Every
extension of this pure state is a product across $AC$ and the
remaining systems, so $AR$ cannot be maximally entangled.

Which part of the argument can we keep? We can still supply an
auxiliary register, test it together with part of the input and
condition on success. This time the input may change. In place
of the two equalities in \eqref{eq:copy} we shall seek one-sided
estimates on just those entropies needed to eliminate the
auxiliary register by strong sub-additivity.

\paragraph{Tests and preparations.}
By a \emph{test} we mean a measurement with two outcomes, success
and failure. We specify the operation on success by a contraction
$G$, that is, a linear map with $G^\dagger G\le\id$. For input
$\sigma$, the probability of success and the state conditional
on success are
\begin{equation}\label{eq:postselect}
  p=\tr(\sigma M),\qquad M=G^\dagger G,\qquad
  \xi=\frac{G\sigma G^\dagger}{p}\quad(p>0).
\end{equation}
We call conditioning on this outcome \emph{post-selection}.
The \emph{effect} $M$ determines the probability of success, but
in general we need $G$ to determine the state on success. For
instance, all unitaries have the same effect $\id$. For a
projection $E$ we take $G=M=E$.
More generally, our tests on pairs of systems use $G=T\ge0$
and have effect $T^2$.

We use the same convention for a \emph{preparation}, in which the
output of $G$ includes a new auxiliary register. Registers on
which $G$ does not act are understood to carry the identity.
On a pure input $\ket\psi$ we can keep the unnormalised vector
$G\ket\psi$ until the very end. Its squared norm is the probability
of success. Registers we set aside form the \emph{environment}.

\paragraph{What can a successful test tell us?}
Suppose we have a system $U$ correlated with a reference $R$.
Supply an auxiliary system $V$ and test $UV$, leaving $R$ untouched.
On the state $\xi$ after success, the chain rule and
strong sub-additivity give
\begin{equation}\label{eq:gainintro}
 I_\xi(U:V)-I_\xi(U:V\mid R)\le I_\xi(U:R).
\end{equation}
Suppose the test creates a large mutual information between
$U$ and $V$, little of which remains when we condition on $R$.
Then $U$ and $R$ must themselves have large mutual information.
The difficulty is that this conclusion holds on $\xi$. We want a
bound on the correlation with $R$ \emph{before} the test.

Start with $\tau_{RU}$ and choose a target state $\rho_{UV}$
with $\rho_U=\tau_U$. Supply $V$ independently in the state
$\rho_V$. Take $n$ copies of this input and make a single joint
test on $U^nV^n$. Here and below $o(n)$ denotes a quantity
sublinear in $n$, and $o(1)$ a quantity tending to zero.

How much correlation can such a test produce, and with what
probability? Recall that almost all the weight
of $\rho_U^{\otimes n}$ lies on eigenvectors with eigenvalues
$2^{-nS_\rho(U)+o(n)}$. They span a \emph{typical subspace}.
The product of the two local typical subspaces has dimension
$2^{n(S_\rho(U)+S_\rho(V))+o(n)}$. Within this product subspace
we can find a projection $E$ of rank $2^{nS_\rho(UV)+o(n)}$
that accepts the target $\rho_{UV}^{\otimes n}$ with probability
tending to one. We call $E$ a \emph{joint typical projection}.
Its construction takes a little care since the joint and local
spectral projections need not commute (Section~\ref{sec:typ}).

Now apply $E$ to the actual input, whose marginal on the tested
systems is $\rho_U^{\otimes n}\otimes\rho_V^{\otimes n}$.
On the product subspace its eigenvalues agree to exponential
order. Thus the ratio of dimensions gives the success probability
$p_n$ to the same accuracy. In fact,
\[
  \frac1n I_\xi(U^n:V^n)
       = I_\rho(U:V)+o(1)
       = \frac1n\log\frac1{p_n}+o(1).
\]
The entropy per copy of $V$ tends to $S_\rho(V)$, while its
conditional entropy per copy given $U$ goes from $S_\rho(V)$ to
$S_\rho(V\mid U)$. Thus the correlation gained in this experiment
is just the cost of post-selection to first order. This cost enters
the entropy estimates through the normalisation in
\eqref{eq:postselect}.

What happens to $R$? Its entropy rate is preserved, but its
conditional entropy given $U$ can increase. For this test,
\begin{equation}\label{eq:untouched}
 \frac1n S_\xi(R^n)\longrightarrow S_\tau(R),\qquad
 \liminf_{n\to\infty}\frac1n S_\xi(R^n\mid U^n)
       \ge S_\tau(R\mid U).
\end{equation}
Consequently $I_\xi(U^n:R^n)/n\le I_\tau(U:R)+o(1)$, just the
direction we need in \eqref{eq:gainintro}. Section~\ref{sec:one}
proves these assertions and gives an example of strict inequality.

\paragraph{Where the sign of the conditional entropy matters.}
In the classical construction the probability of acceptance was
constant on the input. Here it suffices to control how large it
could be. Let $q_n$ be the maximum success probability over all
states on $U^n$, with the independent input on $V^n$ fixed.
The entropy rate of the reference $R$ is preserved as soon as
$\log(q_n/p_n)=o(n)$.

Our joint typical projection $E$ satisfies
\[
 \tr_{V^n} E\le 2^{nS_\rho(V\mid U)+o(n)}\id_{U^n}.
\]
Since $E$ is supported on the local typical subspace of $V^n$,
on which $\rho_V^{\otimes n}$ has largest eigenvalue at most
$2^{-nS_\rho(V)+o(n)}$, we obtain
$q_n\le 2^{-nI_\rho(U:V)+o(n)}$. Since $p_n\le q_n$, this gives
$\log(q_n/p_n)=o(n)$ as required.
For a maximally entangled target of local dimension $d$, $E$ is
the tensor power of the pure state, $\tr_{V^n}E=d^{-n}\id_{U^n}$
and $p_n=q_n=d^{-2n}$. Replacing $S_\rho(V\mid U)=-\log d$ by zero
would lose $\log d$ bits per copy in the estimate of $q_n$.
The same sign has an operational meaning in quantum state
merging, where a negative conditional entropy measures the
entanglement gained in transferring a system \cite{HOW}.

The success probability alone tells us little about the term
$I_\xi(U^n:V^n\mid R^n)$ in \eqref{eq:gainintro}. If $R$ was
initially independent of $U$, for instance, this term cancels the
entire gain. In the proof below we use several tests. We estimate
the slack in \eqref{eq:gainintro} directly. By the chain rule
it is $I_\xi(U:R\mid V)=S_\xi(U\mid V)-S_\xi(U\mid VR)$.
To bound $S_\xi(U\mid VR)$ from below we shall again use a
negative conditional entropy of the input, this time through the
spectrum of the environment.

\subsection{The argument in four steps}\label{sec:summary}

We now explain how the terms in Theorem~\ref{th:main} arise.
Write $m=r+s$ for the sum of the two pairwise mutual informations
and $d=m-z$ for the excess we wish to bound. On many copies of
the purification we prepare four auxiliary
systems, two from $X$ and two from $Y$. We test each of $A,B,C,D$
together with one of these systems and condition on joint success.
We estimate the changes in entropy and use strong sub-additivity
to eliminate the auxiliary systems. The two sums with coefficient
three in \eqref{eq:main} will come from the preparations. The last
line will come from the tests.

\subsubsection*{Step 1. Take many copies}

Restricting the input to typical subspaces lets us estimate ranks
and largest eigenvalues in terms of the original entropies.

Write $\ket\Psi$ for $n$ copies of the pure state on $ABCDXY$
and $\omega_H=\rho_H^{\otimes n}$ for any marginal. We suppress
the superscript $n$ on registers. For positive operators we write
$M\lesssim N$ if $M\le 2^{o(n)}N$ in the operator order, and use
the same convention for scalars. Put $\eps=n^{-1/4}$ and let
$\Pi_H$ be the spectral projection of $\omega_H$ onto the interval
$[2^{-n(S(H)+\eps)},2^{-n(S(H)-\eps)}]$. We start the experiment
with the subnormalised vector
\[
  \ket{v_0}=(\Pi_{AB}\otimes\Pi_{CD}\otimes\Pi_{XY})\ket\Psi,
  \qquad \norm{\ket{v_0}-\ket\Psi}=o(1),
\]
where the norm estimate follows from typicality
(Section~\ref{sec:typ}).

The quantity we need to bound from above is the \emph{success
exponent} $-\frac1n\log p$, where $p$ is the probability that
all operations succeed. We call a contribution to this upper bound
a \emph{cost}. An additive error of $o(1)$ in $p$ would tell us
little, since $p$ itself may be exponentially small. We therefore
bound the eigenvalues of the effect from below outside a subspace
of vanishing weight. For a sequence of positive operators $M=M_n$
on $H^n$ we write
\begin{equation}\label{eq:spec}
 M\in\spec{H}{a}
 \quad\Longleftrightarrow\quad
 \tr\omega_H\,\indic{M<2^{-n(a+\delta)}}\longrightarrow0
 \quad\text{for every }\delta>0 .
\end{equation}
Here $\indic{M<t}$ projects onto the eigenvalues below $t$.
We say that $M$ has exponent at most $a$ on $H$. For a success
effect, \eqref{eq:spec} implies $-\frac1n\log p\le a+o(1)$ even
if the input vector is within $o(1)$ of $\ket\Psi$ in norm.
In Step~3 we shall use the spectral statement itself to combine
tests on correlated inputs.

\subsubsection*{Step 2. Prepare the auxiliary systems}

An original system on which we perform a test is a \emph{site}.
Each site has a \emph{partner}, the auxiliary register with which
we test it.
For example, $A$ is a site, $B_1$ its partner and $T_{AB_1}$ the
operator applied on success. The subscript distinguishes the new
register $B_1$ from the original $B$. We use $X$ as a \emph{source}
from which we prepare the partners for $A,C$. Similarly $Y$
supplies the partners for $B,D$.

Figure~\ref{fig:grid} displays two ways of grouping the tests.
A \emph{row} groups together the tests whose partners we prepare
jointly. Here we have one row for each source. The first uses
the inputs $A,C,X$ and the second $B,D,Y$. A \emph{column}
groups the tests according to which side of the partition
$AB:CD$ their sites belong to. For example, the tests on $AB_1$ and $BA_1$
belong to different rows but to the same column. We use the rows
to bound the probability of success and the columns to estimate
the entropies on success.

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
\node at (0,1.02) {Inputs};
\node at (3.15,1.02) {Preparation};
\foreach \x/\lab in {7.05/AB,11/CD}{
 \node[text=testink] at (\x,1.02) {Sites $\lab$};
 \draw[flow,testink] (\x,.68)--(\x,-2.36);}
\foreach \y/\inputs/\sourcechain/\first/\second in
 {0/{A,C,X}/{X\to B_1\to D_1}/AB_1/CD_1,
 -1.42/{B,D,Y}/{Y\to A_1\to C_1}/BA_1/DC_1}{
 \node at (0,\y) {$(\inputs)$};
 \node[text=prep] at (3.15,\y) {$\sourcechain$};
 \draw[flow,prep] (4.72,\y)--(12.61,\y);
 \foreach \x/\pairname in {7.05/\first,11/\second}{
  \draw[gate] (\x-1.10,\y+.37) rectangle (\x+1.10,\y-.37);
  \node at (\x,\y) {$T_{\pairname}$};}}
\node[text=testink] at (7.05,-2.72) {keep $B_1,A_1$};
\node[text=testink] at (11,-2.72) {discard $D_1,C_1$};
\end{tikzpicture}
\caption{The four tests in the five-party proof. Read across to
find the two tests supplied by a given source, and down to find
the partners that are kept or discarded together. The arrows
between registers give the order of the preparations. The four
tests themselves commute.}
\label{fig:grid}
\end{figure}

Consider the first row. We prepare $B_1$ from $X$, then $D_1$
from $B_1$. We still need $B_1$ for its own test. How much does
it cost to prepare a new register while retaining the one we
started with?

To isolate one preparation, let $X$ be the system at our disposal,
$B$ the system whose role the new register $B_1$ is to play, and
$L$ the remaining systems on which we wish to test $B_1$. Fix a
reference state on $XBL$ and let $R$ purify it. To design the
preparation it suffices to know the marginal on $XB$. The map
itself acts on $X$ alone, so the original $B$ may be in use
elsewhere. Supplying $B_1$ independently in the state $\omega_B$
would cost $I(B:L)$ for a subsequent test on $B_1L$
by \eqref{eq:fresh}. The following lemma replaces this cost by
$I(B:L\mid X)$ and allows the test to act on $X$ as well.

\begin{lemma}[Conditional preparation]\label{lem:temporary}
There are contractions $W=W_{X,B}:X\to XB_1B_2$, with $B_1,B_2$
isomorphic to $B$, depending only on the reference marginal on
$XB$. For every sequence of positive operators $M$ on $XB_1L$,
with $B_1$ identified with $B$ in the reference marginal,
\begin{equation}\label{eq:temporary}
 M\in\spec{XB_1L}{v}
 \quad\Longrightarrow\quad
 W^\dagger(M\otimes\id_{B_2})W
       \in\spec{XL}{v+I(B:L\mid X)} .
\end{equation}
The reductions to the two registers $X$ and $B_1$ satisfy
\begin{equation}\label{eq:margW}
 \tr_{B_1B_2}WW^\dagger\le\id_X,\qquad
 \tr_{XB_2}WW^\dagger\lesssim2^{n(S(X)-S(B))}\id_{B_1}.
\end{equation}
\end{lemma}

In \eqref{eq:temporary}, $M$ can be the effect of the entire
experiment that follows the preparation. The operator on the
right then gives the effect on the original input. The adjoint
in this expression comes from the probability rule
\eqref{eq:postselect}. We do not apply it to the output vector.

In Section~\ref{sec:prepW} we construct $W$ by projecting $X$
together with one half of an unnormalised maximally entangled
vector. The partial trace bound \eqref{eq:leg} allows a scale
factor $2^{-nS(B\mid X)/2+o(n)}$, exponentially large if
$S(B\mid X)<0$.

For the second preparation in the first row we take $W_{B,D}$,
with $B_1$ as input and $L=AC$. Both $B_1$ and $D_1$ will be tested.
For the first preparation, from $X$, we can do more. Once $B_1$
has been supplied, the remaining registers $XB_2$ are left
untouched. On this environment we project out the eigenspaces
of $\tr_{B_1}WW^\dagger$ above a suitable threshold. The point
is to do so without increasing the cost of any subsequent test
on $B_1L$. The threshold depends on the quantity
\begin{align}
 h_{\rm env}
   &=S(B\mid L)-I(X:R\mid B)
     =-S(B\mid XR)-I(X:R\mid B)\notag\\
   &=S(XR)-S(BR)+S(B)-S(BX).
 \label{eq:coherent}
\end{align}
The identities follow from purity on $XBLR$. The quantity
$-S(B\mid XR)$ is the coherent information from $B$ to $XR$.
The amount available to us in Step~4 is reduced by the
conditional mutual information $I(X:R\mid B)$.

\begin{lemma}[Environment cutoff]\label{lem:env}
For each $\eta>0$ the preparation in Lemma~\ref{lem:temporary}
can be followed by a projection on $XB_2$ giving a contraction
$J:X\to XB_1B_2$ with
\begin{align}
 \tr_{B_1}JJ^\dagger&\le2^{-n(h_{\rm env}-\eta)}\id_{XB_2},
                    \label{eq:env}\\
 \tr_{XB_2}JJ^\dagger&\lesssim2^{n(S(X)-S(B))}\id_{B_1}.
                    \label{eq:aux}
\end{align}
The same $J$ works for every sequence of effects $F$ on $B_1L$
acting trivially on $XB_2$, in the sense that
\begin{equation}\label{eq:row}
       F\in\spec{B_1L}{v}
       \quad\Longrightarrow\quad
       J^\dagger FJ\in\spec{XL}{v+I(B:L\mid X)} .
\end{equation}
\end{lemma}

We use $J$ for the first preparation in each row and $W$ for
the second. Section~\ref{sec:cutoff} proves the cutoff lemma.
For the two rows in Figure~\ref{fig:grid} put
\begin{equation}\label{eq:rates}
\begin{aligned}
 u_X&=I(B:AC\mid X), & u_Y&=I(A:BD\mid Y),\\
 t_X&=I(D:AC\mid B), & t_Y&=I(C:BD\mid A),\\
 q_X&=I(X:DY\mid B), & q_Y&=I(Y:CX\mid A).
\end{aligned}
\end{equation}
The first preparations cost $u=u_X+u_Y$ and the second ones
$t=t_X+t_Y$.
The terms $q_X,q_Y$ reduce the gains from the two environments.
For the preparation from $X$ we have $L=AC$ and $R=DY$, so that
$h_{\rm env}=-S(B\mid XDY)-q_X$. On the table of
Section~\ref{sec:separation}, preparing $B_1$ from $X$ reduces the
cost from two bits to zero and gives a further bit from the
environment.

\subsubsection*{Step 3. Test the correlations and condition on joint success}

Each test in Figure~\ref{fig:grid} acts on just one site and its
partner. The test on $AB_1$, for example, uses the correlations
of $B$ with $C$ and of $A$ with $D$, although it never acts on
$C$ or $D$.

In general let $U,V,L,H$ be disjoint. Imagine that we had $L,H$
at our disposal. We could then test $UL$ and $VH$ with the two
joint typical projections described in the
\hyperref[sec:copy]{introduction}. Instead we
average their product over the known state of $LH$ and rescale
the resulting operator on $UV$. Thus we need only a description
of the three marginals on $UL,VH,LH$ (Section~\ref{sec:tests}).
Put $i=I(U:L)$, $j=I(V:H)$ and
$l=I(UV:LH)$. For any $b$ between $i$ and $j$ define
\begin{equation}\label{eq:testrates}
 \gamma=l-b,\qquad \mu=i+j-b,\qquad \delta=b-\mu .
\end{equation}

We shall also need to bound the increase in the largest Schmidt
coefficient across a bipartition, or \emph{cut}, when we apply a test. The square of this coefficient is the largest
eigenvalue of either reduced operator, even for an unnormalised
vector.

\begin{lemma}[Two-system test]\label{lem:test}
There is a positive contraction $T$ on $UV$, supported on
$\Pi_U\otimes\Pi_V$, with $T\in\spec{UV}{\gamma}$ and
\begin{equation}\label{eq:testleg}
 \tr_V T^2\le\tr_V T\lesssim 2^{n(S(V)-\mu)}\id_U,\qquad
 \tr_U T^2\le\tr_U T\lesssim 2^{n(S(U)-\mu)}\id_V .
\end{equation}
Across any bipartition separating $U$ from $V$, application of $T$
multiplies the largest Schmidt coefficient by at most
$2^{n\delta/2+o(n)}$. Moreover, for any additional register $D$ and
positive $\rho_{VD}$ there is a positive $\sigma_{VD}$ such that
\[
 T(\id_U\otimes\rho_{VD})T\le\id_U\otimes\sigma_{VD},
 \qquad \sigma_D\lesssim 2^{n\delta}\rho_D .
\]
The same assertion holds with $U,V$ interchanged.
\end{lemma}

The three parameters serve different purposes. The effect $T^2$
has exponent at most $2\gamma$, since squaring doubles the exponent
in \eqref{eq:spec}. The partial trace in \eqref{eq:testleg} saves
$\mu$ bits per copy. The parameter $\delta$ controls what happens
when $T$ acts on both sides of a bipartition. The last estimate
allows the partner to be correlated with another register $D$
awaiting its own test. Increasing $b$ by one decreases $2\gamma$
by two and $\mu$ by one, and increases $\delta$ by two.

Suppose $r\ge s$. For the tests in the first column of
Figure~\ref{fig:grid} use the reference labels
$(U,V,L,H)=(B,A,C,D)$. In $T_{AB_1}$, for instance, the registers
playing the roles of $U,V$ are $B_1,A$. For the second column use
$(C,D,B,A)$. In both cases $i=r$, $j=s$ and $l=z$. Taking $b=r$
gives
\[
          \gamma=z-r,\qquad \mu=s,\qquad \delta=r-s.
\]
Each test thus costs $2(z-r)$ in the success exponent. Can we add
the four costs? The tests act on disjoint pairs, but their inputs
may be correlated. The point of the spectral bound \eqref{eq:spec}
is that we can intersect the subspaces on which the separate bounds
hold (Section~\ref{sec:spectral}).

\begin{lemma}[Joint success]\label{lem:joint}
Let $M_i\in\spec{H_i}{a_i}$ be a fixed finite collection of
commuting positive operators, extended by identities to the full
system. Their product has exponent at most $\sum_i a_i$ in the sense of
\eqref{eq:spec}. For every sequence $\ket v$ satisfying
$\norm{\ket v-\ket\Psi}=o(1)$ we have
\begin{equation}\label{eq:success}
 \limsup_{n\to\infty}-\frac1n\log
       \bra v\textstyle\prod_i M_i\ket v\ \le\ \sum_i a_i .
\end{equation}
\end{lemma}

We first apply the lemma \emph{within each row}. In the first row
compare the two tests with the original marginal on $ABCD$, using
$B,D$ for $B_1,D_1$. Their joint effect has exponent at most
$4(z-r)$. Working backwards through the preparations,
Lemma~\ref{lem:temporary} adds $t_X$ for preparing $D_1$ from $B_1$
and Lemma~\ref{lem:env} adds $u_X$ for preparing $B_1$ from $X$.
This leaves a single effect on $ACX$. The second row likewise
leaves an effect on $BDY$.

We now apply Lemma~\ref{lem:joint} \emph{to the two rows}.
Their effects commute, since the triples $ACX$ and $BDY$ are
disjoint. Taking $\ket v=\ket{v_0}$, we obtain for the probability
$p$ of joint success
\begin{equation}\label{eq:summarysuccess}
          -\frac1n\log p\le u+t+8(z-r)+o(1).
\end{equation}

\subsubsection*{Step 4. Eliminate the auxiliary systems}

Now read Figure~\ref{fig:grid} by columns. We keep the partners
$\ok=B_1A_1$ in the first column and discard $D_1,C_1$ in the
second. We keep all four original sites. Recall that the difference
between the right and left sides of \eqref{eq:gainintro} is the
conditional mutual information of the original systems given the
auxiliary one. Here the original groups are $AB$ and $CD$ and the
auxiliary system is $\ok$. Writing $U=AB$ and $V=CD$, we obtain
\begin{equation}\label{eq:ssa}
 0\le I_\xi(U:V\mid\ok)
   = S_\xi(U\ok)-S_\xi(\ok)-S_\xi(U\mid V\ok).
\end{equation}
We need an upper bound on the first entropy and lower bounds on
the other two, all for the same outcome. Keep every register that
will be discarded in an environment $\env$, so that we can work
with a pure, unnormalised vector. The following estimates hold
for a single outcome of any experiment (Section~\ref{sec:threeproof}).
We write $\|\cdot\|_\infty$ for the operator norm.

\begin{lemma}[Three entropy estimates]\label{lem:three}
Let $\ket w$ be a subnormalised vector on $UV\ok\env$ with
$p=\langle w\mid w\rangle>0$. Write $w_H=\tr_{H^c}\ket w\bra w$
and $\xi=w_{UV\ok}/p$. Suppose that for some $H_{V\ok}\ge0$
\begin{equation}\label{eq:threeobjects}
 (\tr\sqrt{w_{U\ok}})^2\le a_1,\qquad
 \norm{w_{\ok}}_\infty\le a_2,\qquad
 w_{UV\ok}\le\id_U\otimes H_{V\ok},\quad \tr H_{V\ok}=a_3 .
\end{equation}
Then
\begin{align*}
 S_\xi(U\ok)&\le\log(a_1/p),\\
 -S_\xi(\ok)&\le\log(a_2/p),\\
 -S_\xi(U\mid V\ok)&\le\log(a_3/p).
\end{align*}
In particular
\begin{equation}\label{eq:cubic}
 0\le I_\xi(U:V\mid\ok)\le\log\frac{a_1a_2a_3}{p^3},
 \qquad\text{and hence}\qquad p^3\le a_1a_2a_3 .
\end{equation}
\end{lemma}

Each estimate costs $\log(1/p)$ bits. This accounts for the
factor three multiplying $u+t$. Bounding $S_\xi(UV\ok)$ and
$S_\xi(V\ok)$ separately in the last term could cost us another
$\log(1/p)$ bits.

How do we bound the three quantities in \eqref{eq:threeobjects}?
Since the four tests commute, we can choose which column to apply
last. For $S_\xi(ABB_1A_1)$ we finish with the first column and
use the partial trace bound \eqref{eq:testleg}. For $S_\xi(B_1A_1)$
we bound the largest Schmidt coefficient across the bipartition
separating $B_1A_1$ from the rest. Only the tests in the first
column act on both sides of this cut.

For $S_\xi(AB\mid CDB_1A_1)$ we finish with the second column.
Here the environment estimate \eqref{eq:env} enters. Immediately
after the first preparation in each row, the joint environment and
its complement have the same nonzero spectrum. A bound on the
former therefore controls the latter. The last assertion of
Lemma~\ref{lem:test} lets us carry this bound through the first
column while retaining control of $D_1,C_1$ for the second.
On the table of Section~\ref{sec:separation}, the two environments
contribute one bit each, accounting for the entire violation.

\paragraph{Putting the estimates together.}
To compare the three entropy estimates with \eqref{eq:main},
write
\begin{equation}\label{eq:gamma}
\begin{aligned}
 g&=(z-r)+(z-s),\qquad \Delta=r-s,\\
 P&=I(A:B\mid C)+I(A:B\mid D)+q_X+q_Y .
\end{aligned}
\end{equation}
For $r\ge s$, the bounds in \eqref{eq:threeobjects} can be chosen
so that
\[
 \frac1n\log(a_1a_2a_3)\le z+I(X:Y)+m+P+4\delta-4\mu+2\eta+o(1).
\]
Here $m+P$ is $S(A)+S(B)$ less the two environment gains
\eqref{eq:coherent}. Each test contributes $-\mu$, and each of
the two tests in the first column contributes $\delta$ twice.
By $p^3\le a_1a_2a_3$ and \eqref{eq:summarysuccess}, taking
$n\to\infty$ and then $\eta\downarrow0$ gives
\[
 0\le z+I(X:Y)+m+P+4(r-s)-4s+3(u+t)+24(z-r).
\]
For $s>r$ we interchange the two reference pairs. Rearranging
these bounds gives Theorem~\ref{th:main} in the compact form
\begin{equation}\label{eq:compact}
           d\le I(X:Y)+P+3u+3t+12g-6|\Delta| .
\end{equation}
We give the details in Section~\ref{sec:mainproof}.

The environment gains are essential. In Section~\ref{sec:gain}
we show that a basic table can violate \eqref{eq:main} only if
\[
          -S(B\mid XDY)-S(A\mid YCX)>q_X+q_Y .
\]
Thus at least one of the two conditional entropies must be negative.

\subsection{How far can one iterate the argument?}

Once $B_1$ has supplied $D_1$ in Figure~\ref{fig:grid}, we could
use $B_1$ again to prepare a new partner for $A$. At this point
$C$ already has its partner, so only correlations with $A$ enter
the cost of this extra preparation. Repeating this procedure gives
a tree of preparations. The number of tests stays four.

Let $\mathcal C_k$ consist of the basic five-party tables obeying
all the resulting inequalities when, on the path to any one test,
at most $k$ preparations serve that test alone. There is no limit
on preparations shared by several tests. We allow arbitrary disjoint
blocks of the systems, including the purifier, as row entries and
all choices of reference marginals for the tests. Write
$\mathcal C_\infty$ for the
intersection over all finite $k$. Theorem~\ref{th:depth} gives
\[
 \Sigma_5\supsetneq\mathcal C_0\supsetneq\mathcal C_1
 \supsetneq\mathcal C_2\supsetneq\mathcal C_3
 \supsetneq\mathcal C_4=\mathcal C_\infty .
\]
If we retain just the five quantities
$(d-I(X:Y)-P,u,t,g,\Delta)$ in \eqref{eq:compact}, only the first
improvement after $\mathcal C_0$ survives. One further preparation
in each row allows us to trade a larger coefficient of $t$ for
a smaller one of $g$ (Theorem~\ref{th:treeproj}).

For the full entropy vector, sixteen preparations per experiment
are necessary and sufficient to obtain the final cone
(Corollary~\ref{cor:total}). After eliminating inequalities implied
by the basic inequalities and the others on the list, there remain
$1\,652\,818$ classes up to permutations of the six labels, including
the purifier (Theorem~\ref{th:treecount}).

The equality $\mathcal C_4=\mathcal C_\infty$ tells us how far
one can go with the rules of Section~\ref{sec:treerule}. Whether
$\mathcal C_4$ is the quantum entropy cone is a separate question.
In the classical setting, Dougherty, Freiling and Zeger \cite{DFZ}
studied how the inequalities obtained from the copy lemma depend
on the number of copies. For five random variables, Csirmaz and
Csirmaz \cite{CC} enumerated the inequalities obtained in the first
nine generations of their copying procedure. The full classical
entropy cone is nonpolyhedral for four or more variables, as
Mat\'u\v{s} \cite{Matus} showed.

Section~\ref{sec:separation} verifies the separation from the
basic cone. Sections~\ref{sec:plan}--\ref{sec:prepare} prove the
lemmas of Section~\ref{sec:summary}. In Section~\ref{sec:entropies}
we put them together to prove Theorem~\ref{th:main}. There we also
give a second way to supply the partners, starting from a fresh
pair independent of the input. Sections~\ref{sec:class}
and~\ref{sec:trees} classify the five-party inequalities and prove
the assertions about iteration.

On six parties the choice of how to start each row matters.
Section~\ref{sec:sharp} gives a separating inequality and determines
its sharp coefficients when each row uses one conditional
preparation after the initial supply. Appendix~\ref{app:six}
classifies the tests for two rows starting with independent pairs
and the arrangements of sites and partners for one row of each kind.
On four parties, Theorem~\ref{th:four} shows that even with
arbitrarily many preparations every choice of rows and tests
gives a basic inequality. Section~\ref{sec:four} also examines
the obstruction to adapting the classical copy argument directly.
Both separating inequalities have analytic proofs. Appendices
\ref{app:certs} and~\ref{app:treedata} describe the certificates
for the finite classifications.

\section{Separation from the basic cone}\label{sec:separation}

We first verify the separation assertion of Theorem~\ref{th:main}.
The example will also let us isolate the contribution of the
environment in Section~\ref{sec:gain}.

It is convenient to adjoin a purifying label even for a table
that may have no realisation by a state. Extend the table $f$
to subsets of the $N+1$ labels by $f(J)=f(J^c)$, where $J^c$
denotes the complement. We write $I_f$ for mutual informations
evaluated by substituting $f(J)$ for $S(J)$.

In this notation $\Sigma_N$ is given by the elementary inequalities
$I_f(i:j\mid L)\ge0$ for distinct labels $i,j$ and any subset $L$
of the remaining labels \cite{Pippenger}. Indeed, by the chain rule
we can replace $i,j$ by disjoint groups of labels, also disjoint
from $L$. Taking one endpoint to be the purifier gives weak
monotonicity on the original labels. A purifier in the conditioning
set can be removed by complementation, since
$I_f(i:j\mid L)=I_f(i:j\mid (ijL)^c)$.
We call an inequality \emph{basic} if it holds throughout this
cone and \emph{nonbasic} if some basic table violates it.

Consider the following table on $ABCDXY$, completed by
complementation.

\begin{center}
\begin{tabular}{@{}lcl@{}}
\toprule
Subset & Default entropy & Exceptions\\
\midrule
One label & $3$ & none\\
Two labels & $4$ & $f(XY)=6$\\
Three labels & $5$ & $f(ACX)=f(BDY)=3$\\
\bottomrule
\end{tabular}
\end{center}
By complementation it suffices to check conditioning sets of size
at most two. The unconditional mutual informations are zero or two.
With one conditioning label the default value is $4+4-3-5=0$
and the exceptions can only raise it. For two conditioning labels
$k,l$ the expression is
\[
  I_f(i:j\mid kl)=f(ikl)+f(jkl)-f(kl)-f((ijkl)^c).
\]
Its default value is $5+5-4-4=2$. The overlapping triples cannot
both be exceptional. The two pairs are disjoint, and if either
equals $XY$, each triple contains both or neither of $X,Y$.
Neither triple can then be exceptional. In all cases the value
falls by at most two.

On this table $r=s=z=2$ and $P=u=t=g=I(X:Y)=0$, so that
\eqref{eq:main} is violated by two bits. Interestingly, the
restriction to $ABCD$ is classical. Give each party the same two
fair bits and a private fair bit, with all six bits independent.
Then $f(J)=|J|+2$ on every nonempty subset of $ABCD$.

To show that $f$ spans an extreme ray, take any other table in
the basic cone satisfying with equality every elementary inequality
that holds with equality at $f$. We call such inequalities
\emph{tight} at $f$. Write $a_i$ for its singleton entries and
$p_{ij}$ for its pairwise mutual informations. Then $p_{XY}=0$.
On a triple other than $ACX,BDY$ containing at most one of $X,Y$,
all three conditional mutual informations vanish. By the chain
rule the three $p_{ij}$ agree on that triple. The triples in $ABCD$
together with $XAB,XCD,YAB,YCD$ show that all $p_{ij}$ except
$p_{XY}$ have a common value $p$. Each such triple has entropy
$\sum_i a_i-2p$, summed over its labels. The same formula holds
on $iXY$ by $I(X:Y\mid i)=0$.

Complementation now implies that the singleton sum on each
nonexceptional triple is half the total singleton sum. For any two
labels $i,j$, choose $k,l$ among the other four so that neither $ikl$
nor $jkl$ is exceptional. At most two of the six pairs are forbidden.
Comparing these two triples gives $a_i=a_j=:a$. Finally
$I(A:B\mid XY)=0$ gives $2a=3p$, and $I(A:B\mid CX)=0$ gives
entropy $a$ on $ACX$, hence on $BDY$ as well. This determines
the table up to scale.

\begin{remark}\label{rem:classical}
The separation is specific to the quantum basic cone. To see this,
put $k=I(A:B)$. By the chain rule,
\begin{align}
 k-d&=I(A:B\mid CD)+I(A:C\mid D)+I(B:D\mid C), \label{eq:kd}\\
 I(A:X)+u_X-k&=I(A:X\mid B)+I(B:C\mid AX).\label{eq:kx}
\end{align}
Also $I(X:Y)-I(A:X)=S(X\mid A)+S(X\mid ABCD)$ by complementation.
If $S(X\mid ABCD)\ge0$, strong sub-additivity gives
$S(X\mid A)\ge S(X\mid ABCD)\ge0$. We conclude that
$d\le k\le I(A:X)+u_X\le I(X:Y)+u_X$. This includes every classical entropy
vector, with $Y$ understood as a formal purifying label.
\end{remark}

\section{Entropy estimates for the selected state}\label{sec:plan}

We work backwards from strong sub-additivity. First we prove the
three estimates of Lemma~\ref{lem:three}. We then ask how applying
a test affects the operators in those estimates. Neither step
requires a limit in the number of copies.

\subsection{From operator bounds to strong sub-additivity}\label{sec:threeproof}

\begin{proof}[Proof of Lemma~\ref{lem:three}]
For a state $\sigma$ one has
$-\log\norm{\sigma}_\infty\le S(\sigma)\le2\log\tr\sqrt{\sigma}$.
For the upper bound apply Jensen's inequality to the logarithm with
weights the nonzero eigenvalues $\lambda$ and arguments
$\lambda^{-1/2}$. Apply these two bounds to $w_{\ok}/p$
and $w_{U\ok}/p$, respectively, using \eqref{eq:threeobjects}.

For the conditional entropy put $\theta=H_{V\ok}/a_3$. By operator
monotonicity we can take logarithms in
$p\xi\le a_3\,\id_U\otimes\theta$. Taking the expectation in $\xi$
gives
\begin{equation}\label{eq:domination}
 -S_\xi(U\mid V\ok)+D(\xi_{V\ok}\Vert\theta)
       \le \log(a_3/p).
\end{equation}
Here $D(\rho\Vert\sigma)=\tr\rho(\log\rho-\log\sigma)$ is the
relative entropy, taken to be $+\infty$ unless the support of
$\sigma$ contains that of $\rho$. The operator inequality ensures
the required inclusion. One may regularise before taking logarithms.
Nonnegativity of relative entropy and \eqref{eq:ssa} finish the proof.
\end{proof}

The freedom to choose $\theta$ is useful. We need only exhibit a single operator
$H_{V\ok}$ of small trace to bound $S_\xi(U\mid V\ok)$ from
below. Optimising $-\log(\tr H_{V\ok}/p)$ over all such
operators gives the conditional min-entropy \cite{KRS}.

To apply the first two estimates we use a matrix representation.
For a bipartition $H\mid H^c$ write $N_H$ for the matrix of
amplitudes of $\ket w$, with rows indexed by $H$. Its singular
values are the Schmidt coefficients on this cut. Thus $w_H=N_HN_H^\dagger$
and, writing $\norm{\cdot}_1,\norm{\cdot}_2,\norm{\cdot}_\infty$
for the trace, Hilbert--Schmidt and operator norms, respectively,
\[
 \tr\sqrt{w_H}=\norm{N_H}_1,\qquad
 \tr w_H=\norm{N_H}_2^2=p,\qquad
 \norm{w_H}_\infty=\norm{N_H}_\infty^2 .
\]

\subsection{Which operation should be applied last?}\label{sec:last}

Suppose the last test acts on a site $A$ and its partner $B$.
Let $T$ be the operator for success and $\Pi$ a projection supporting
the input on $A$. A bound $\tr_B T^\dagger T\le t\id_A$ on the
effect of this test has two uses. If we keep $B$, it controls the
trace norm across the cut separating $AB$ from the other systems.
If we discard $B$, it controls the trace in the conditional
entropy estimate.

\begin{lemma}[Last test]\label{lem:last}
If $N$ is an amplitude matrix on the cut $AB$ against the rest,
supported on $\Pi$ on $A$, then
\begin{equation}\label{eq:last1}
 \norm{TN}_1^2\le t\,\rank\Pi\,\norm N_2^2 .
\end{equation}
For a positive operator $\rho_{BD}$ with $\rho_B\le b\id_B$ we have
\begin{equation}\label{eq:last2}
 \tr\big[(T^\dagger T\otimes\id_D)(\Pi\otimes\rho_{BD})\big]
 \le bt\,\rank\Pi .
\end{equation}
For a column of tests on disjoint pairs, $t$ can be taken to be the
product of the individual bounds, with $\Pi$ a joint projection on
all the sites.
\end{lemma}
\begin{proof}
Put $Q=T(\Pi\otimes\id_B)$. Then
$\norm Q_2^2=\tr(\Pi\,\tr_B T^\dagger T)\le t\,\rank\Pi$.
Use $\norm{QN}_1\le\norm Q_2\norm N_2$ for the first assertion.
For the second, trace out $D$ and use the bound on $\rho_B$.
Partial traces of tensor products factorise.
\end{proof}

For the first entropy in \eqref{eq:ssa} we shall finish with the
tests on $U$ and its partners. For the conditional entropy we
shall finish with those on $V$. In the latter calculation we must
control the partners of $V$ while testing those of $U$. The two
sets of partners may be correlated.

\subsection{A test across a bipartition}\label{sec:cross}

For the second bound of \eqref{eq:threeobjects} we must control the
largest Schmidt coefficient. A contraction confined to one side of
the cut can only decrease it. A joint contraction can increase it.
For example, a joint unitary can take a normalised Bell pair to
$\ket{00}$, increasing the largest Schmidt coefficient by $\sqrt2$.
The following bound depends only on the joint operator.

\begin{lemma}\label{lem:cross}
Let $T=\sum_k F_k\otimes H_k$ act across a cut. If $N$ and $N'$
are the amplitude matrices before and after the operation, then
\begin{equation}\label{eq:cross}
 \norm{N'}_\infty^2\le
 \Big\|\sum_k F_k F_k^\dagger\Big\|_\infty
 \Big\|\sum_k H_k H_k^\dagger\Big\|_\infty
 \norm N_\infty^2 .
\end{equation}
The same bound holds with identity maps on arbitrary additional
systems on either side.
\end{lemma}
\begin{proof}
In the bases used to define the matrices,
\[
 N'=\sum_k F_k N H_k^{\mathsf T}
    =\begin{bmatrix}F_1&\cdots&F_m\end{bmatrix}
      (\id_m\otimes N)
      \begin{bmatrix}H_1^{\mathsf T}\\ \vdots\\ H_m^{\mathsf T}\end{bmatrix}.
\]
The two sums in \eqref{eq:cross} give the squared operator norms of
the outer factors, up to a transpose. Tensoring the local operators
with identities leaves these norms unchanged.
\end{proof}

There is a related estimate for the conditional entropy. Suppose
we test $AB$ while leaving a register $D$ untouched. We call $D$
a \emph{spectator}. It may be correlated with $B$. To apply
\eqref{eq:last2} at the next test, we need to know how much the
marginal bound on $D$ can increase.

\begin{lemma}[A crossing test with a spectator]\label{lem:spectator}
Let $T=T^\dagger=\sum_k F_k\otimes H_k$ on $AB$ and let
$f=\|\sum_k F_kF_k^\dagger\|_\infty$,
$h=\|\sum_k H_kH_k^\dagger\|_\infty$.
For any positive operator $\rho_{BD}$ there is a positive $\sigma_{BD}$
such that
\begin{equation}\label{eq:spectator}
 T(\id_A\otimes\rho)T^\dagger\le \id_A\otimes\sigma,
 \qquad \sigma_D\le fh\,\rho_D .
\end{equation}
Identity operators on $D$ are implicit.
\end{lemma}
\begin{proof}
Since $T$ is self-adjoint we can estimate the quadratic form on the
left by applying $T$ to the ket. For any $\ket v$,
\begin{align*}
 \|(\id_A\otimes\sqrt\rho)T\ket v\|^2
 &=\Big\|\sum_k(F_k\otimes\id_{BD})
           (\id_A\otimes\sqrt\rho\,H_k)\ket v\Big\|^2\\
 &\le f\sum_k\|(\id_A\otimes\sqrt\rho\,H_k)\ket v\|^2 .
\end{align*}
Here $f$ is the squared norm of the block row with entries $F_k$.
Take $\sigma=f\sum_k H_k^\dagger\rho H_k$. Taking the partial trace
over $B$ moves $H_k^\dagger$ to the right of $H_k$, giving the
second assertion.
\end{proof}

In our application $D$ is a partner in the second column. The
lemma lets us keep $B$ in the conditioning system, while the
bound needed for the next test depends on $\rho_D$ alone.

\section{Success probabilities and two-system tests}\label{sec:typ}

Lemma~\ref{lem:three} requires upper bounds on $a_1,a_2,a_3$ and a
\emph{lower} bound on $p$. A useful test must therefore do three
things at once. It must have a sufficiently large probability on
the actual input, a small partial trace for Lemma~\ref{lem:last}
and a controlled action across a cut for Lemma~\ref{lem:cross}.
We begin with a single projection.

We use the many-copy notation of Section~\ref{sec:summary}.
For any vector $\ket f$ write $f_H=\tr_{H^c}\ket f\bra f$.
For an operator $M$ on $UV$ and a positive operator $\tau_U$
on $U$, possibly unnormalised, write
\[
  \avg{\tau_U}{M}=\tr_U[(\tau_U\otimes\id_V)M].
\]
If $\tau_U$ is a state and $M$ an effect, this is the effect on
$V$ when $U$ is supplied independently in the state $\tau_U$.
The map is positive for any $\tau_U\ge0$, as is seen by putting
$\sqrt{\tau_U}$ on either side of $M$ under the partial trace.

\subsection{Typical projections}

For the spectral projection $\Pi_H$ of Section~\ref{sec:summary},
sample a positive eigenvalue $\lambda$ of $\rho_H$ with its
spectral weight and put $Z=-\log\lambda$ \cite{Schumacher}.
Then $\mathbb E Z=S(H)$ and $Z$ has finite variance. For the
average $\bar Z_n$ of $n$ independent copies, Chebyshev's inequality
gives
\[
 \norm{(\id-\Pi_H)\ket\Psi}^2
 =\Pr\{|\bar Z_n-S(H)|>\eps\}
 \le\frac{\operatorname{Var}(Z)}{n\eps^2}
 =\frac{\operatorname{Var}(Z)}{\sqrt n}=o(1).
\]
Moreover,
\begin{equation}\label{eq:typ}
 \rank\Pi_H\lesssim 2^{nS(H)},\qquad
 \Pi_H\lesssim 2^{nS(H)}\omega_H,\qquad
 \Pi_H\omega_H\Pi_H\lesssim2^{-nS(H)}\Pi_H .
\end{equation}
For disjoint systems $U,V$ we need a projection that has large
weight on the joint state and is supported on the two local
typical subspaces. The joint and local projections need not
commute. We therefore put
\[
 L=\Pi_U\otimes\Pi_V,\qquad F=L\Pi_{UV}L,\qquad
 E_{UV}=\indic{F\ge 1/2}.
\]
A fixed product of contractions each of which changes $\ket\Psi$ by
$o(1)$ in norm has the same property, by telescoping. Thus
$\tr\omega_{UV}F\to1$, and so does $\tr\omega_{UV}E_{UV}$ since
$\id-E_{UV}\le2(\id-F)$. Writing $E=E_{UV}$, we have $E\le L$
and $E\le2F$. Consequently
\begin{equation}\label{eq:leg}
 \tr_V E\le 2^{1+n(S(UV)+\eps)}\Pi_U\omega_U\Pi_U
 \le 2^{1+n(S(V\mid U)+2\eps)}\Pi_U .
\end{equation}
In the first inequality we used $\Pi_{UV}\le 2^{n(S(UV)+\eps)}\omega_{UV}$
and dropped $\Pi_V$ under the partial trace. The support on $\Pi_V$ also
gives
\begin{equation}\label{eq:avgleg}
 \avg{\omega_V}{E}\lesssim 2^{-nS(V)}\tr_V E
          \lesssim 2^{-nI(U:V)}\id_U .
\end{equation}

\subsection{What does one successful test preserve?}\label{sec:one}

We prove the claims about a single joint typical projection
made in the introduction, starting with the untouched reference
in \eqref{eq:untouched}.
First consider any test on $UV$ with success effect $0\le M\le\id$
and input $\tau_{RU}\otimes\beta_V$. Denote by $p>0$ its probability
of success and let $q=\max_{\theta_U}\tr M(\theta_U\otimes\beta_V)$,
where the maximum is over all states on $U$.
The conditional state of the reference satisfies
\begin{equation}\label{eq:reference}
                         p\,\xi_R\le q\,\tau_R .
\end{equation}
Indeed, for any rank-one projection on $R$ one may first condition on
its outcome. The state supplied to $U$ then changes, but $V$ is still
independent and in state $\beta_V$. This proves \eqref{eq:reference}
on taking matrix elements.

Now supply $\tau_{RU}^{\otimes n}\otimes\beta_V^{\otimes n}$ to a
test on $U^nV^n$, with $p$ and $q$ defined as above for the whole
block. The condition $\log(q/p)=o(n)$ suffices to preserve the entropy
rate of $R$. Indeed, let $\bar\xi$ be the average of the one-site
marginals of the selected state on $R^n$. Writing $D$ for quantum
relative entropy, operator monotonicity of the logarithm gives
\[
  S(\bar\xi)-\frac1n S(\xi_{R^n})+
  D(\bar\xi\Vert\tau_R)
  =\frac1n D(\xi_{R^n}\Vert\tau_R^{\otimes n})
  \le \frac1n\log(q/p).
\]
Subadditivity and concavity make the entropy difference
nonnegative. Thus both terms on the left tend to zero. Pinsker's
inequality gives $\bar\xi\to\tau_R$ in trace norm. By continuity
in the fixed dimension of $R$ we obtain
$S(\xi_{R^n})/n\to S(\tau_R)$.

For the test leading to \eqref{eq:untouched}, take
$\tau_U=\rho_U$, $\beta_V=\rho_V$ and project onto
$E=E_{UV}$ as constructed above.
Equation~\eqref{eq:avgleg} bounds $q$ uniformly over all inputs on
$U^n$. To determine the actual probability $p$, observe that
$\rank E\le\rank\Pi_{UV}$ and
\[
 1-o(1)\le\tr(E\Pi_{UV}\omega_{UV}\Pi_{UV})
              \lesssim2^{-nS(UV)}\rank E .
\]
Thus $\rank E=2^{nS(UV)+o(n)}$. On the range of $L$ the product
$\omega_U\otimes\omega_V$ has eigenvalues
$2^{-n(S(U)+S(V))+o(n)}$ uniformly, giving
$p=2^{-nI(U:V)+o(n)}$ as claimed.

The exponent $I_\rho(U:V)$ has a familiar interpretation in
quantum hypothesis testing. Among tests accepting
$\rho_{UV}^{\otimes n}$ with probability tending to one, it is
the optimal decay rate of the largest acceptance probability on
$\theta_{U^n}\otimes\rho_V^{\otimes n}$, with $\theta_{U^n}$
arbitrary \cite[Corollary~18]{HT}. Here we also need to know
the state left by a successful test.

In fact all three entropy rates of the tested pair are recovered.
Write $\zeta$ for the full state conditional on success, including
any reference registers. Its marginal on the tested pair is
$\zeta_{UV}=E(\omega_U\otimes\omega_V)E/p$. Thus
\[
 \zeta_{UV}\lesssim2^{-nS(UV)}E,\qquad
 \zeta_U\lesssim2^{-nS(UV)}\tr_V E\lesssim2^{-nS(U)}\Pi_U ,
\]
and similarly for $V$. Bounding the entropy from below by minus the
logarithm of the largest eigenvalue and from above by the logarithm
of the rank proves
\[
 \lim_{n\to\infty}\frac1n S_\zeta(H^n)=S(H)\quad(H=U,V,UV),
 \qquad
 \lim_{n\to\infty}\frac1n I_\zeta(U^n:V^n)=I(U:V).
\]
The mutual information acquired by the two systems is exactly the
exponential cost of the outcome, in bits per copy.

What about the correlation of $U$ with $R$? The estimate on $q$
and the calculated value of $p$ give $\log(q/p)=o(n)$. Purify
$\tau_{RU}$ by $C$ before taking tensor powers. Each of $R,C,RC$
is a reference for $U$ alone, so the argument above preserves
all three entropy rates. In particular we know the limiting value
of $S_\zeta(R^n\mid C^n)/n$. Weak monotonicity now gives
\[
 S_\zeta(R^n\mid U^n)\ge -S_\zeta(R^n\mid C^n)
                         =n S_\tau(R\mid U)+o(n).
\]
Here the equality uses purity of $\tau_{RUC}$. This proves
\eqref{eq:untouched}. Adding the rate of $U$ gives $\liminf_n S_\zeta(R^nU^n)/n\ge S_\tau(RU)$.

Entanglement swapping \cite{ZZHE} gives strict inequality.
Start with Bell pairs $RU$ and $VS$, both in the state
$(\ket{00}+\ket{11})/\sqrt2$, and project $UV$ onto the same
state. With probability $1/4$ we obtain Bell pairs $UV$ and $RS$.
Each qubit retains one bit of entropy, while $S(R\mid U)$ rises
from $-1$ to $1$. Moreover $S(RS)$ falls from two to zero. The
guarantee for an untouched reference need not hold for two
references taken together if they belong to opposite inputs.

\subsection{Combining several tests}\label{sec:spectral}

Lower bounds on the probabilities of individual tests cannot in
general be multiplied, even for commuting tests. For example, on a
Bell pair the local tests for $0$ and $1$ in the same Schmidt basis
each succeed with probability one half and never succeed together.
For strictly positive commuting effects $K_i$ on a state $\tau$
one can instead add expected logarithms. Indeed, Jensen's inequality
in their common eigenbasis gives
\[
 \log\tr\bigl(\tau\textstyle\prod_i K_i\bigr)
       \ge\sum_i\tr(\tau\log K_i).
\]
Each term on the right depends only on the corresponding marginal.
Our effects may have kernels, in which case even a test succeeding
with probability tending to one may have expected logarithm
$-\infty$. We obtain an additive bound on the exponent by discarding
a set of vanishing spectral weight.

\begin{proof}[Proof of Lemma~\ref{lem:joint}]
For $\delta>0$ intersect the spectral projections which keep
eigenvalues at least $2^{-n(a_i+\delta)}$. They commute. The weight
lost on $\ket\Psi$ is at most the sum of the individual losses,
hence $o(1)$. Their intersection also has weight $1-o(1)$ on
$\ket v$. On it the lower bounds multiply. Let $\delta\downarrow0$.
\end{proof}

We used the proximity of the two vectors only to estimate the
weight of the intersection. Transferring the success probability
itself with an additive error of $o(1)$ would be of no use when
that probability is exponentially small. Peng's independent
argument also passes from trace norm estimates to a spectral
lower bound on a subspace of large weight
\cite[Lemma~8]{Peng}. For a related bound on the change in
conditional entropy due to normalisation, see
\cite[Lemma~9]{Peng}.

\subsection{Changing the input of a test}\label{sec:change}

Suppose the effect $M$ has a good lower bound on the joint input
$\omega_{UV}$, in the sense of \eqref{eq:spec}. What remains of
this bound if we supply $U$ independently and view the test as an
operation on $V$ alone? The following change of measure is related
to the strong converse in quantum hypothesis testing \cite{ON}.
We allow an unnormalised weight on $U$, since we shall also need
the ordinary partial trace.

\begin{lemma}\label{lem:transfer}
Let $M\in\spec{UV}{a}$, let $E$ be a projection on $UV$ with
$\|(E-\id)\ket\Psi\|=o(1)$ on a purification of $\omega_{UV}$,
and suppose $\|\ket\phi-\ket\Psi\|=o(1)$ with
$\phi_{UV}\lesssim2^{nb}\tau_U\otimes\omega_V$. Here $\tau_U$ is an arbitrary positive
operator on the block. If $c_n=2^{nf+o(n)}$, then
\begin{equation}\label{eq:transfer}
 N=c_n\avg{\tau_U}{E M E}\in\spec{V}{a+b-f}.
\end{equation}
\end{lemma}
\begin{proof}
Fix $\delta>0$. Let $Q=\indic{M\ge2^{-n(a+\delta/2)}}$ and
$P_0=\indic{N<2^{-n(a+b-f+\delta)}}$, extended by identities.
We must show that $P_0$ has vanishing weight under $\omega_V$.
There is no reason for $Q$ and $P_0$ to commute, so we compare
them in a matrix element. Since $Q$ and $E$ almost preserve $\ket\Psi$,
$\tr\omega_V P_0=\bra\Psi Q E P_0\ket\phi+o(1)$. Cauchy--Schwarz
and $Q\le 2^{n(a+\delta/2)}M$ give
\begin{align*}
 |\bra\Psi Q E P_0\ket\phi|^2
 &\le 2^{n(a+\delta/2)}
      \tr[E M E\, P_0\phi_{UV}P_0]\\
 &\lesssim 2^{n(a+\delta/2+b-f)}
      \tr[\omega_V P_0 N P_0]\le 2^{-n\delta/2+o(n)} .
\end{align*}
Here we used the upper bound on $\phi_{UV}$ in the second line.
The last inequality follows from the definition of $P_0$, proving
\eqref{eq:transfer}.
\end{proof}

There are two choices of weight which we shall need repeatedly.
For $M\in\spec{UV}{a}$ and $E$ as in Lemma~\ref{lem:transfer},
\begin{align}
 \avg{\omega_U}{E M E}&\in\spec{V}{a+I(U:V)},\label{eq:fresh}\\
 \tr_U(E M E)&\in\spec{V}{a-S(U\mid V)}.\label{eq:bare}
\end{align}
Indeed, for the first take $\ket\phi=\Pi_U\Pi_V\Pi_{UV}\ket\Psi$.
The bounds \eqref{eq:typ} give $b=I(U:V)$. For the second omit
$\Pi_U$, obtaining $b=-S(U\mid V)$. In both cases $\Pi_{UV}$
bounds the joint state by $2^{-nS(UV)+o(n)}\id$ and the remaining
projections restrict its support. Compression by a projection of
acceptance $1-o(1)$ alone preserves the exponent, by taking $U$
trivial. Equation~\eqref{eq:fresh} is the cost of supplying an
independent system. The unweighted trace \eqref{eq:bare} will
explain the appearance of conditional mutual information when the
system is prepared from the input.

\subsection{A test on two systems}\label{sec:tests}

We want to test $UV$ using the correlations of $U$ with $L$ and
of $V$ with $H$. If we had all four registers we could simply
apply $E_{UL}$ and $E_{VH}$. To obtain an operator on $UV$ alone
we average over $LH$, keeping the correlations between $L$ and $H$.

\begin{proof}[Proof of Lemma~\ref{lem:test}]
With the parameters of \eqref{eq:testrates} put
\begin{equation}\label{eq:test}
 M=\avg{\omega_{LH}}{E_{UL}E_{VH}},\qquad
 T=\frac{2^{nb}M}{\max\{1,2^{nb}\norm{M}_\infty\}} .
\end{equation}
This is a positive contraction since the projections commute.
The support follows from the definition of $E$. Since $E_{UL}E_{VH}$
is bounded by either projection, \eqref{eq:avgleg} gives
$\norm{M}_\infty\lesssim 2^{-n\max(i,j)}$. Hence the denominator in
\eqref{eq:test} is $2^{o(n)}$. The product of the projections has
exponent zero on the original $UVLH$ marginal. By
\eqref{eq:fresh} with the identity projection, averaging over
$LH$ costs $I(UV:LH)=l$. Multiplying by $2^{nb+o(n)}$ therefore
gives the bound $\gamma=l-b$. Tracing over $V$ first gives
\[
 \tr_V T\le 2^{nb}\tr_V M
 \lesssim 2^{n(b+S(V)-j)}\avg{\omega_L}{E_{UL}}
 \lesssim 2^{n(S(V)-\mu)}\id_U .
\]
Here \eqref{eq:leg} was applied to $E_{VH}$, and \eqref{eq:avgleg}
to $E_{UL}$. Exchanging the pairs proves the other inequality.

For the last two assertions purify $\omega_{LH}$ to $\ket q$ on $LHR$.
Inserting an orthonormal basis $\ket k$ of $LHR$ between the projections
gives
\[
 2^{nb}M=2^{n\delta/2}\sum_k F_k\otimes H_k,\qquad
 F_k=2^{ni/2}\bra q E_{UL}\ket k,\quad
 H_k=2^{nj/2}\bra k E_{VH}\ket q .
\]
We now bound the two factors in Lemma~\ref{lem:cross}.
\begin{align*}
 \sum_k F_k F_k^\dagger&=2^{ni}\avg{\omega_L}{E_{UL}}\lesssim\id_U,\\
 \sum_k H_k H_k^\dagger&=2^{nj}\tr_H[E_{VH}(\id\otimes\omega_H)E_{VH}]
     \lesssim 2^{n(j-S(H))}\tr_H E_{VH}\lesssim\id_V .
\end{align*}
The second line uses the support on $\Pi_H$. The scalar prefactor
in $T$ is at most $2^{n\delta/2}$ after division by the denominator in
\eqref{eq:test}. Thus in Lemmas~\ref{lem:cross} and~\ref{lem:spectator}
the product of the two squared row norms is at most
$2^{n\delta+o(n)}$. This proves both the Schmidt coefficient
and the spectator bounds. The two projections commute, so their
order may be reversed.
\end{proof}

Thus $\delta$ is the exponent we pay when the test acts across a
cut. At $b=(i+j)/2$ this cost vanishes. We shall also use both
endpoints of the interval, choosing $b$ separately for each test.

\subsection{Two columns of tests}\label{sec:columns}

We now group the tests into two columns, as in Step~4 of
Section~\ref{sec:summary}. We allow any number of sites in
each column. Let $R,S$ denote the two disjoint groups of sites,
$B_R,B_S$ their respective partners and $T_R,T_S$ the products
of their tests. We keep $\ok=B_R$ and discard $B_S$.

Each partner occupies its own register. Its \emph{type} is the
system of the original state whose marginal we use as a reference.
For example, the partner $B_1$ of $A$ in Figure~\ref{fig:grid} has
type $B$. Write $s_e$ for the type at site $e$. For $J=R,S$ put
\[
 M_J=\sum_{e\in J} S(s_e),\qquad \mu_J=\sum_{e\in J}\mu_e,\qquad
 \delta_J=\sum_{e\in J}\delta_e ,
\]
where $\mu_e,\delta_e$ are the test parameters of
\eqref{eq:testrates} at $e$. The sum $M_J$ uses only entropies
of the original state. It makes no assumption about the joint
state of the partners.

The next lemma specifies what we need from the preparations. The
first two hypotheses control the norm of the vector and the
marginal on the retained partners. The last one keeps the two
sets of partners together until we can apply the spectator bound.

\begin{lemma}[Two columns]\label{lem:columns}
Let $\ket v$ be the subnormalised vector just before these tests,
supported on $\Pi_R\otimes\Pi_S$ on the sites. Suppose that
\begin{align}
 \|v\|^2&\lesssim 2^{-n\lambda},&
 v_{B_R}&\lesssim 2^{n(\tau-M_R)}\id_{B_R},\label{eq:inputs1}\\
 v_{RSB_RB_S}&\lesssim\id_R\otimes\Pi_S\otimes\rho_{B_RB_S},&
 \rho_{B_S}&\lesssim 2^{-n(\kappa+M_S)}\id_{B_S}\label{eq:inputs2}
\end{align}
for some positive operator $\rho$. Write $\ket w=T_R T_S\ket v$,
$p=\|w\|^2>0$, $\ell_n=-\frac1n\log p$ and
$\xi=w_{RS\ok}/p$. Up to additive $o(1)$,
\begin{align}
 \tfrac1n S_\xi(R\ok)&\le S(R)+M_R-\mu_R-\lambda+\ell_n,\label{eq:first}\\
 -\tfrac1n S_\xi(\ok)&\le \tau-M_R+\delta_R+\ell_n,\label{eq:second}\\
 -\tfrac1n S_\xi(R\mid S\ok)&\le S(S)-\kappa-\mu_S+\delta_R+\ell_n.
 \label{eq:third}
\end{align}
\end{lemma}
\begin{proof}
For \eqref{eq:first} apply $T_S$ first. The norm cannot increase.
Equation~\eqref{eq:last1} for $T_R$ now gives the first bound of
Lemma~\ref{lem:three}, since \eqref{eq:testleg} gives
$t\lesssim2^{n(M_R-\mu_R)}$ and $\rank\Pi_R\lesssim2^{nS(R)}$.

For \eqref{eq:second} take the cut with $B_R$ alone on one side.
The $S$ tests act on the other side. The $R$ tests cross the cut,
and contribute $\delta_R$ to the exponent of the squared largest
Schmidt coefficient by Lemma~\ref{lem:test}.

For \eqref{eq:third} apply $T_R$ first. By
the spectator bound of Lemma~\ref{lem:test}, the operator on
the right of \eqref{eq:inputs2} becomes bounded by
$\id_R\otimes\Pi_S\otimes\sigma$, where
$\sigma_{B_S}\lesssim 2^{n\delta_R}\rho_{B_S}$. This follows also
for a whole column by tensoring the factorisations in the proof of
Lemma~\ref{lem:test}. Next apply $T_S$ and trace out $B_S$. This
gives $w_{RS\ok}\lesssim\id_R\otimes H_{S\ok}$ with
\[
 \tr H_{S\ok}=\tr\big[T_S^2(\Pi_S\otimes\sigma_{B_S})\big]
 \lesssim 2^{n(S(S)-\kappa-\mu_S+\delta_R)}
\]
by \eqref{eq:last2}. Lemma~\ref{lem:three} concludes the proof.
\end{proof}

Adding the three inequalities cancels $M_R$. By strong
sub-additivity the sum of the left hand sides is nonnegative, so
\begin{equation}\label{eq:columns}
 0\le S(R)+S(S)-\kappa+\tau-\lambda
          +2\delta_R-\mu_R-\mu_S+3\ell_n+o(1).
\end{equation}
The asymmetry between the columns is now apparent. Each test on
$R$ contributes its $\delta_e$ twice, once in the Schmidt
coefficient estimate and once in the spectator estimate.
The tests on $S$ can be performed last in the conditional
estimate, so $\delta_S$ never enters.

\section{Preparing a system from part of the input}\label{sec:prepare}

We construct the maps of Lemmas~\ref{lem:temporary} and~\ref{lem:env}.
Recall that $R$ purifies $XBL$. In both cases the system $B$ of
the reference state may be in use elsewhere. Our construction
acts on $X$ and two new registers. The distinction is whether
$X$ itself will be used again.

\subsection{The cost of a conditional preparation}\label{sec:prepW}

The cost $I(B:L\mid X)$ in Lemma~\ref{lem:temporary} also
arises in quantum recovery. Given $\rho_{XL}$, how well can one
reconstruct $\rho_{XBL}$ by acting on $X$ alone? Fawzi and
Renner \cite{FR} bounded the achievable fidelity from below in
terms of $I(B:L\mid X)$.
For $n$ copies, Berta, Brand\~ao and Hirche
\cite[Theorem~4.1]{BBH} constructed recovery maps for which the
relative entropy of the target state with respect to the recovered
state is at most $nI(B:L\mid X)+o(n)$. In our application we must control
the effect of any subsequent test on $XB_1L$ as well as the
marginals of the preparation. We obtain both estimates from the
same typical projection.

\begin{proof}[Proof of Lemma~\ref{lem:temporary}]
For a system $X$ and two new systems $B_1,B_2$ isomorphic to $B$,
put $\ket{\Omega_{B_1B_2}}=\sum_j\ket j_{B_1}\ket j_{B_2}$ in fixed
matching bases. Define $W=W_{X,B}:X\to XB_1B_2$ by
\begin{align}
 W_{X,B}\ket x&=\alpha_{X,B}(E_{XB_1}\otimes\id_{B_2})
                      (\ket x_X\otimes\ket{\Omega_{B_1B_2}}),\notag\\
 \alpha_{X,B}^2&=2^{-1-n(S(B\mid X)+2\eps)} .\label{eq:map}
\end{align}
The entangled vector is unnormalised. Summing its matching indices gives
\begin{equation}\label{eq:mapident}
 W^\dagger W=\alpha_{X,B}^2\tr_{B_1}E_{XB_1}\le\id_X,\qquad
 \tr_{B_2} WW^\dagger=\alpha_{X,B}^2 E_{XB_1}.
\end{equation}
Here we used \eqref{eq:leg}. Thus $W$ is a contraction even if $S(B\mid X)<0$
and $\alpha_{X,B}$ grows exponentially.

Tracing out $B_1$ or $X$ in the second identity and using
\eqref{eq:leg} gives the two marginal bounds \eqref{eq:margW}.

For the comparison on $XL$, contract the two copies of the
entangled vector in \eqref{eq:map}. This gives
\[
 W^\dagger(M\otimes\id_{B_2})W
   =\alpha_{X,B}^2\tr_{B_1}(E_{XB_1}M E_{XB_1}).
\]
By \eqref{eq:bare} the exponent of the unweighted trace is bounded
above by $v-S(B\mid XL)$. The normalisation of $W$ adds
$S(B\mid X)$. The resulting bound is
\[
 v+S(B\mid X)-S(B\mid XL)=v+I(B:L\mid X).
\]
\end{proof}

Should we apply the adjoint of the preparation after the test?
Put $\iota=I(B:L\mid X)$ and let $G\in\spec{B_1L}{v}$ be a
positive contraction. Figure~\ref{fig:twoends} compares two
experiments with the same preparation $W$ and test operator $G$.

In the upper experiment we apply $W^\dagger$ to return to the
original registers. The operator for success is $W^\dagger G W$.
By \eqref{eq:temporary} the exponent bound for this operator is
$v+\iota$. Squaring it to obtain the effect doubles the bound
to $2v+2\iota$.

In the lower experiment the operator for success is simply $GW$.
Its effect is $W^\dagger G^2W$, so we apply \eqref{eq:temporary}
to $G^2$ and obtain $2v+\iota$. We save one occurrence of
$I(B:L\mid X)$. This is the experiment we use. The adjoint in
the expression for the effect comes from the Born rule.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
\foreach \offset in {0,-2.68}{
 \begin{scope}[shift={(0,\offset)}]
 \draw[flow] (0,0) node[left] {$X$}--(1,0);
 \draw[make] (1,.27) rectangle (2.2,-1.37);
 \node at (1.6,-.55) {$W$};
 \foreach \y/\reg in {0/X,-.55/{B_2}}{
    \draw[wire,pairink] (2.2,\y)--(7.12,\y);
    \node[fill=white,text=pairink] at (3.15,\y) {$\reg$};}
 \draw[flow] (2.2,-1.1)--(4.1,-1.1) node[midway,fill=white] {$B_1$};
 \draw[flow] (0,-1.84) node[left] {$L$}--(4.1,-1.84);
 \draw[gate] (4.1,-.84) rectangle (5.45,-2.1);
 \node at (4.775,-1.47) {$G$};
 \draw[wire] (5.45,-1.1)--(7.12,-1.1);
 \draw[flow] (5.45,-1.84)--(9.28,-1.84) node[right] {$L$};
 \end{scope}}
\draw[make] (7.12,.27) rectangle (8.32,-1.37);
\node at (7.72,-.55) {$W^\dagger$};
\draw[flow] (8.32,0)--(9.28,0) node[right] {$X$};
\foreach \y/\reg in {-2.68/X,-3.23/{B_2}}{
 \draw[flow,pairink] (7.12,\y)--(9.28,\y) node[right,text=pairink] {$\reg$};}
\draw[flow] (7.12,-3.78)--(9.28,-3.78) node[right] {$B_1$};
\node at (12.36,-.48) {$(W^\dagger G W)^2$};
\node[text=prep] at (12.36,-1.18) {$2v+2\iota$};
\node at (12.36,-3.16) {$W^\dagger G^2 W$};
\node[text=prep] at (12.36,-3.86) {$2v+\iota$};
\end{tikzpicture}
\caption{The order of compression and squaring. At right are the
success effects and their exponent bounds. Below, $B_1$ is retained
and $XB_2$ becomes the environment. Lemma~\ref{lem:cutoff} allows us to
restrict this environment before applying $G$.}\label{fig:twoends}
\end{figure}

\subsection{Keeping the auxiliary system}\label{sec:cutoff}

If the input on $X$ is bounded by $\lambda\id_X$, the environment
after $W$ is bounded by $\lambda D_{\rm env}$, where
$D_{\rm env}=\tr_{B_1}WW^\dagger$. Suppose we want the latter
operator to have norm at most $2^{-nt}$. We can simply discard its
eigenspaces above this threshold. Since $W=W\Pi_X$ is a contraction,
\[
 \tr D_{\rm env}\le\rank\Pi_X,\qquad
 \rank\indic{D_{\rm env}>2^{-nt}}\lesssim2^{n(S(X)+t)} .
\]
How large can we take $t$ without losing the probability estimate
for a subsequent test? The following lemma gives a sufficient
condition involving only the rank of the discarded projection.
Recall $h_{\rm env}$ from \eqref{eq:coherent}.

\begin{lemma}[Discarding a subspace of the environment]\label{lem:cutoff}
Let $P$ be any sequence of projections on $XB_2$ satisfying
\begin{equation}\label{eq:rankR}
           \rank P\lesssim 2^{n(S(X)+t)},\qquad t<h_{\rm env}.
\end{equation}
Then $J=(\id-P)W_{X,B}$ satisfies \eqref{eq:row} for every
sequence of effects on $B_1L$.
\end{lemma}

\begin{proof}[Proof of Lemma~\ref{lem:env}]
Discard the eigenspaces of $D_{\rm env}$ above the desired threshold,
that is, take
\begin{equation}\label{eq:cutoff}
 P=\indic{D_{\rm env}>2^{-n(h_{\rm env}-\eta)}},\qquad
 J=(\id-P)W_{X,B}.
\end{equation}
The rank estimate above applies with $t=h_{\rm env}-\eta$.
Lemma~\ref{lem:cutoff} gives \eqref{eq:row}. The spectral
restriction gives \eqref{eq:env} directly. For \eqref{eq:aux}
we can omit the projection under the partial trace and use
\eqref{eq:margW}.
\end{proof}

We give the proof of Lemma~\ref{lem:cutoff} in
Appendix~\ref{app:cutoff}. The point of the strict inequality in
\eqref{eq:rankR} is that the discarded subspace has negligible
contribution to a particular matrix element. A small additive error in
the probability of the subsequent test would be of no use here.

There is a reason for distinguishing the two outputs in
Figure~\ref{fig:twoends}. Suppose that we next want to test both
$X$ and $B_1$, each with a different partner. The environment
$XB_2$ in Lemma~\ref{lem:cutoff} now contains a tested system.
The joint effect no longer acts trivially on the environment.
Instead we keep both outputs and apply Lemma~\ref{lem:temporary}
to that effect. We can still trace out one partner at the end
because Lemma~\ref{lem:spectator} controls its marginal through
the other test. This is why the second preparation needs neither
an application of $W^\dagger$ nor a second environment cutoff.

\section{Two ways of preparing a row}\label{sec:entropies}

The question left by Lemma~\ref{lem:columns} is how to supply the
partners. Suppose we want a system of type $B$ to be correlated both
with $A$ and with $C$. Two projections on $AB_1$ and $CB_1$ will
usually fail to commute. We can avoid this problem by preparing a
second system, say $D_1$, from $B_1$ and testing $AB_1$ and $CD_1$.
This costs $I(D:AC\mid B)$ in the success exponent. The question is
now how to supply $B_1$ in the first place. In
Figure~\ref{fig:row} we prepare it from $X$ as in
Theorem~\ref{th:main}. Alternatively we can supply an independent
pair and use one of its members as $B_1$.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
\draw[flow] (0,0) node[left] {$X$}--(1,0);
\draw[env] (1,.34) rectangle (2.34,-1.85);
\node at (1.67,-.76) {$J_X$};
\foreach \y/\reg in {0/X,-.68/{B_2}}{
  \draw[flow,pairink] (2.34,\y)--(10.2,\y) node[right] {$\reg$};}
\draw[decorate,decoration={brace,amplitude=3pt},pairink] (11.06,.16)--(11.06,-.84);
\node[right,text=pairink] at (11.22,-.34) {environment};
\draw[flow] (2.34,-1.55)--(4.05,-1.55) node[midway,above] {$B_1$};
\draw[make] (4.05,-1.26) rectangle (5.4,-4.28);
\node at (4.725,-2.61) {$V_B$};
\draw[flow,pairink] (5.4,-4.07)--(10.2,-4.07) node[right] {$D_2$};
\foreach \y/\site/\reg/\out in {-1.55/A/B_1/{kept},-2.95/C/D_1/{traced out}}{
  \draw[flow] (5.4,\y)--(7.23,\y) node[midway,above] {$\reg$};
  \draw[flow] (6.2,\y-.58) node[left] {$\site$}--(7.23,\y-.58);
  \draw[gate] (7.23,\y+.23) rectangle (8.61,\y-.83);
  \node at (7.92,\y-.29) {$T_{\site\reg}$};
  \draw[flow] (8.61,\y)--(10.2,\y) node[right] {$\reg$};
  \draw[flow] (8.61,\y-.58)--(10.2,\y-.58) node[right] {$\site$};
  \node[anchor=west,text=prep] at (11.17,\y) {\out};}
\end{tikzpicture}
\caption{The first row for five parties. The preparation $J_X$
supplies $B_1$ from $X$, leaving $XB_2$ in the environment. The
second preparation $V_B=W_{B,D}$ supplies $D_1$ from $B_1$.
We keep $B_1$ and trace out $D_1D_2$. Interchanging $A,B$,
$C,D$ and $X,Y$ gives the other row.}\label{fig:row}
\end{figure}

\subsection{Rows, sites and reference systems}\label{sec:scheme}

Fix a purification on labelled systems. A \emph{block} is a union
of labels, possibly empty. We arrange the inputs in rows of three
blocks, all blocks mutually disjoint. The first two entries of
each row are sites in columns $R$ and $S$, respectively. The third
entry $z_i$ of row $i$ has one of two roles. In a \emph{source row}
it supplies the first partner. In an \emph{independent row} it is
itself a site, since we supply the initial pair independently.

Write $Z_*$ for the union of the third entries and $E$ for the
union of those that are tested. Thus $E$ is a third column of
sites. Its partners will be discarded. We shall need the total
correlation of the third entries,
\[
             \mathcal T(Z_*)=\sum_i S(z_i)-S(Z_*).
\]
For two rows this is just $I(z_1:z_2)$.

Recall that a type specifies a reference marginal. While the
physical inputs to the rows are disjoint, the same type may
occur in several rows. Its original register need never be
available to the preparation.

\emph{Source row.}

Write the row as $(a,c,x)$, with source $x$. Choose a type $p$
outside $acx$ and a type $q$ outside $acp$. We call the first
preparation, from $x$ to $p$, the \emph{outer} preparation.
It uses the cutoff of Lemma~\ref{lem:env}. The \emph{inner}
preparation, from the new register of type $p$ to $q$, uses
\eqref{eq:map}. Match the two partners with $a,c$ in either
order. With $O=(acxp)^c$, put
\begin{align}
 D_x&=I(p:ac),& v_x&=I(x:O\mid p),& h_x&=S(p\mid ac)-v_x,\notag\\
 u_x&=I(p:ac\mid x),&t_x&=I(q:ac\mid p).\label{eq:rowpar}
\end{align}
Here $O$ is taken in the entire purification. In particular
$S(p)-h_x=D_x+v_x$. We allow $q$ to contain the label $x$.
The comparisons on $pqac$ and $pxac$ are successive, so that
no joint marginal with a repeated label is required.

\emph{Independent row.}
Write the row as $(a,c,z)$, all three entries now sites. Choose
disjoint types $P,Q$ outside the row. Supply a pair in the state
$\omega_{PQ}$, independently of the input and of all other pairs.
The two members of the pair may of course be correlated. From $Q$
prepare a new system $P'$ of type $P$. The second output of type
$P$, denoted by $P''$, goes into the environment. In any ordering
$J,K,N$ of the sites, pair them with $P,Q,P'$ respectively.
Put
\begin{equation}\label{eq:indpar}
            D_i=I(PQ:JKN),\qquad C_i=I(P:KN\mid Q).
\end{equation}
The subscript $i$ here denotes an independent row. The original
$P$ is a spectator during the preparation from $Q$, as shown in
Figure~\ref{fig:ind}.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
\draw[make] (0,.29) rectangle (1.74,-1.73);
\node at (.87,-.72) {$\omega_{PQ}$};
\draw[flow] (1.74,0)--(6.42,0) node[midway,above] {$P$};
\draw[flow] (1.74,-1.44)--(2.84,-1.44) node[midway,above] {$Q$};
\draw[make] (2.84,-1.14) rectangle (4.28,-4.04);
\node at (3.56,-2.55) {$W_{Q,P}$};
\foreach \y/\reg in {-1.44/Q,-2.88/{P'}}{
 \draw[flow] (4.28,\y)--(6.42,\y) node[midway,above] {$\reg$};}
\foreach \y/\reg/\site in {0/P/J,-1.44/Q/K,-2.88/{P'}/N}{
 \draw[flow] (5.46,\y-.58) node[left] {$\site$}--(6.42,\y-.58);
 \draw[gate] (6.42,\y+.24) rectangle (7.78,\y-.82);
 \node at (7.1,\y-.29) {$T_{\site}$};
 \draw[flow] (7.78,\y)--(9.58,\y) node[right] {$\reg$};
 \draw[flow] (7.78,\y-.58)--(9.58,\y-.58) node[right] {$\site$};}
\draw[flow,pairink] (4.28,-3.88)--(9.58,-3.88) node[right] {$P''$};
\draw[decorate,decoration={brace,amplitude=3pt},prep] (10.62,-1.16)--(10.62,-3.58);
\node[anchor=west,align=left,text=prep] at (10.83,-2.37) {comparison\\on $PQKN$};
\end{tikzpicture}
\caption{An independent row. The lower two tests are compared with
the marginal on $PQKN$, using $P'$ as $P$. The subsequent comparison
uses the original $P$ of the fresh pair. Thus one may test three
physical pairs while using just two auxiliary types.}\label{fig:ind}
\end{figure}

\emph{Test at a site.}
At each site $e$ order the site and the type $s_e$ of its partner
as $U,V$. Write $T_e$ for the test acting on the two physical
registers. Choose blocks $W,H$ for which $U,V,W,H$ are mutually
disjoint.
The notation $UV/W/H$ denotes the test of \eqref{eq:test} with
$L=W$ and $b=i=I(U:W)$. Thus $j=I(V:H)$ and $l=I(UV:WH)$.
The choices of $W,H$ at different sites are unrestricted.
For instance $BA/C/D$ uses the reference pairs $BC,AD$ with
$i=I(B:C)$ and $j=I(A:D)$. The contribution $c_e$ of a test to
the final inequality depends on its column as follows.
\begin{equation}\label{eq:testcost}
 c_e=6l-\alpha i-\beta j,\qquad
 \begin{array}{c|ccc}
          &R&S&E\\ \hline
   \alpha&4&6&6\\
   \beta &3&1&2
 \end{array}.
\end{equation}

We call the two constructions in this section \emph{direct rows}.
Once the initial register of type $p$ or the pair of type $PQ$
is available, a single conditional preparation supplies the
remaining partner.

\begin{theorem}[Disjoint rows]\label{th:rows}
For any collection of the preceding rows the following inequality
holds for the marginal entropies of the input.
\begin{equation}\label{eq:rows}
\begin{aligned}
 F={}&I(R:S)+\mathcal T(Z_*)+\sum_e c_e\\
     &+\sum_{x\ {\rm source}}[D_x+v_x+3(u_x+t_x)]
                 +3\sum_{i\ {\rm independent}}(D_i+C_i)\ \ge0 .
\end{aligned}
\end{equation}
\end{theorem}

\subsection{Success by rows and entropies by columns}\label{sec:prob}

\begin{proof}[Proof of Theorem~\ref{th:rows}]
Let $O_*$ be the union of the labels outside all rows. We start
with the subnormalised vector
\[
 \ket{v_0}=(\Pi_R\otimes\Pi_S)\Pi_{Z_*}\Pi_{Z_*O_*}\ket\Psi .
\]
This changes $\ket\Psi$ by $o(1)$ in norm. We will use two bounds,
\begin{equation}\label{eq:twocaps}
 (v_0)_{Z_*}\lesssim 2^{-nS(Z_*)}\id,\qquad
 (v_0)_{Z_*O_*}\lesssim 2^{-nS(RS)}\id .
\end{equation}
Indeed, the first projection applied is spectral for $\omega_{Z_*O_*}$.
It bounds the joint reduction by the second scalar and also by
$\omega_{Z_*O_*}$. Tracing out $O_*$ and using $\Pi_{Z_*}$ gives the
first bound. The remaining operations on $RS$ cannot increase either
reduced operator.

\emph{Success probability.}
In a source row write $J_x$ for the outer map and $V_x=W_{p,q}$
for the inner map, indexing both by the source $x$. The effect
on $xac$ is
\begin{equation}\label{eq:effect}
   J_x^\dagger V_x^\dagger T_a^2 T_c^2 V_x J_x .
\end{equation}
On the reference marginal $pqac$, Lemma~\ref{lem:joint} bounds
the exponent of the joint effect by $2(\gamma_a+\gamma_c)$.
Lemma~\ref{lem:temporary} adds $t_x$ in passing to $pac$.
Lemma~\ref{lem:env} adds $u_x$ in passing to $xac$. Both
comparisons are on effects. No adjoint is applied to the successful
vector.

For an independent row we first restrict the supplied pair to
typical subspaces. Including this step, the preparation on $PQ$ is
\[
 U_i=(\id_P\otimes W_{Q,P})E_{PQ}\Pi_{PQ}.
\]
Start with the tests at $K,N$, using $P'$ as $P$ in the reference
marginal $PQKN$. By Lemma~\ref{lem:temporary} the effect
$W_{Q,P}^\dagger T_K^2 T_N^2 W_{Q,P}$ on $QKN$ has exponent at
most $2(\gamma_K+\gamma_N)+C_i$. We can now combine it with
$T_J^2$ on the disjoint pair $PJ$, using the original $P$.
Multiplication on both sides by $E_{PQ}$ and then by $\Pi_{PQ}$
preserves the exponent bound by Lemma~\ref{lem:transfer}. Finally,
averaging over $\omega_{PQ}$ adds $D_i$ by \eqref{eq:fresh}.
The exponent on $JKN$ is thus at most
$D_i+C_i+2(\gamma_J+\gamma_K+\gamma_N)$.

Each row has now left a single effect on its three original blocks.
These effects commute since the triples are disjoint, even though
the inputs can be correlated. Applying Lemma~\ref{lem:joint} to
$\ket{v_0}$ gives the following bound on the probability $\pi_n$
of joint success.

\begin{equation}\label{eq:cost}
  \ell_n=-\tfrac1n\log\pi_n
 \le \sum_x(u_x+t_x)+\sum_i(D_i+C_i)+2\sum_e\gamma_e+o(1).
\end{equation}

\medskip\noindent\emph{Entropy estimates.}
Purify the independent pairs, perform all preparations and apply
the product $T_E$ of the tests in the third column. Write $B_E$
for their partners. We check the hypotheses of Lemma~\ref{lem:columns}
on the resulting vector, before applying $T_R,T_S$.
Put $M=\sum_x S(p_x)$ and $h=\sum_x h_x$, where $p_x$ is the
outer type of source row $x$. Use the same $\eta>0$ in
Lemma~\ref{lem:env} for each of the $m_0$ source rows. We claim
that we may take
\begin{equation}\label{eq:parameters}
 \lambda=\mu_E,\qquad \tau=\mathcal T(Z_*)-\mu_E,\qquad
 \kappa=S(RS)+h-M-m_0\eta .
\end{equation}
Empty sums are zero.

We first record two marginal estimates. Write $\tr_{\ne B}$ for
the trace over all outputs except $B$, and $S(B)$ for the entropy
of its reference type. For either partner $B$ of a source row,
\eqref{eq:margW} gives
\begin{equation}\label{eq:innerleg}
       \tr_{\ne B} V_xV_x^\dagger
       \lesssim 2^{n(S(p_x)-S(B))}\id_B .
\end{equation}
For a partner $B=P,Q,P'$ of an independent row, its actual
subnormalised marginal satisfies
\begin{equation}\label{eq:freshleg}
   \tr_{\ne B} U_i\omega_{PQ} U_i^\dagger
        \lesssim 2^{-nS(B)}\id_B .
\end{equation}
Indeed, before applying $W_{Q,P}$ the operator on $PQ$ is at
most $2^{-nS(PQ)+o(n)}E_{PQ}$ by \eqref{eq:typ}. For $B=P$ use
\eqref{eq:leg} and contractivity. For the other two partners
trace out $P$ first, obtaining an upper bound
$2^{-nS(Q)+o(n)}\id_Q$, and apply \eqref{eq:margW}.

\emph{Norm.} Each site of $E$ has an independent partner with the
bound \eqref{eq:freshleg}. By \eqref{eq:testleg}, its test effect
averaged over the partner is bounded by $2^{-n\mu_e+o(n)}\id_e$.
These effects tensor over the independent rows. The source operations
act on other systems and are contractions. This gives $\lambda=\mu_E$.

\emph{Marginal on the retained partners.} Use the first bound of
\eqref{eq:twocaps} jointly on the sources and $E$. Each source row
contributes a factor $2^{n(S(x)-S(B))}$ on its retained partner
$B$, by \eqref{eq:aux} and \eqref{eq:innerleg}. To see the contribution
of the independent rows, let $\nu$ be their joint auxiliary marginal
on the retained and third partners $B_R^{\rm ind}B_E$.
Tracing out $E B_E$ after $T_E$ gives
\begin{align*}
 \tr_{E B_E}\big[T_E(\id_E\otimes\nu)T_E\big]
 &=\tr_{B_E}\big[\nu\,\tr_E T_E^2\big]\\
 &\lesssim 2^{n(\sum_{z_i\in E} S(z_i)-\mu_E)}\nu_{B_R^{\rm ind}} .
\end{align*}
This uses cyclicity on the traced systems. In particular there is no
independence assumption between partners of the same row. Apply
\eqref{eq:freshleg} to the remaining partners. The exponent is
$\sum_i S(z_i)-S(Z_*)-\mu_E-M_R$, as claimed.

\emph{Conditional bound.} Here we can omit $T_E$ under the reduction
to $RSB_RB_S$, by contractivity on the complement. Use the second
bound of \eqref{eq:twocaps}. Immediately after the outer preparations,
the reduction on their environments together with $E O_*$ is bounded
by
\[
  2^{-n(S(RS)+h-m_0\eta)+o(n)}\id
\]
by \eqref{eq:env}. The opposite reduction on $RS$ and the outer
partners has the same nonzero spectrum. It is still supported
on $\Pi_S$. Apply all $V_x$ and trace out their unused outputs.
Tensor with the actual independent auxiliary states reduced to
their first two columns. This gives \eqref{eq:inputs2}, since
tracing out $B_R$ now costs at most $2^{n(M-M_S)+o(n)}$ by
\eqref{eq:innerleg} and \eqref{eq:freshleg}. This proves
\eqref{eq:parameters}.

Insert \eqref{eq:parameters} and \eqref{eq:cost} into
\eqref{eq:columns}. The two site entropies combine with $-S(RS)$
to give $I(R:S)$, and $M-h=\sum_x(D_x+v_x)$.
Each test contributes $6\gamma_e$ through the three occurrences
of $\ell_n$. Including its contribution to the entropy bounds gives
\begin{equation}\label{eq:charges}
 \begin{array}{c|ccc}
       & R&S&E\\ \hline
 c_e &6\gamma_e+2\delta_e-\mu_e&6\gamma_e-\mu_e&6\gamma_e-2\mu_e .
 \end{array}
\end{equation}
For $b=i$ we have $\gamma=l-i,\ \delta=i-j,\ \mu=j$, giving
\eqref{eq:testcost}. Let $n\to\infty$ and then $\eta\downarrow0$.
\end{proof}

All expressions in \eqref{eq:charges} are affine in $b$.
The other endpoint $b=j$ is realised by writing the test as $VU/H/W$.
Consequently any fixed interpolation is a convex combination of the
endpoint inequalities. We count the latter in the classifications.
We call an inequality \emph{directed} when we have fixed a
particular endpoint at every site.

\subsection{The four tests proving the five-party inequality}\label{sec:mainproof}

\begin{proof}[Proof of Theorem~\ref{th:main}]
Return to the two source rows in Figure~\ref{fig:grid}. The source $X$
supplies partners of types $B,D$ for $A,C$, in this order. The
source $Y$ supplies $A,C$ for $B,D$. Thus $R=AB$, $S=CD$ and
$\mathcal T(Z_*)=I(X:Y)$. Here we follow Figure~\ref{fig:row}
and label the inner preparations by their input types, writing
$V_B=W_{B,D}$ and $V_A=W_{A,C}$. The successful vector is
\begin{equation}\label{eq:branch}
 \ket w=T_{AB_1}T_{BA_1}T_{CD_1}T_{DC_1}
      (V_B\otimes V_A)(J_X\otimes J_Y)\ket{v_0},
       \qquad \ok=B_1A_1 .
\end{equation}

For both tests in the first column take $BA/C/D$ and for both
in the second take $CD/B/A$. Thus $l=z$, $i=r$, $j=s$ throughout.
Notice that the reference pairs $BC,AD$ are the same in both columns.
Their order has been chosen so that the first mutual information is
$r$. By the chain rule
\[
  \sum_x (D_x+v_x)=I(B:AC)+I(A:BD)+q_X+q_Y=m+P.
\]
With the notation of \eqref{eq:compact}, substitution in
\eqref{eq:rows} gives
\begin{align}
 0&\le z+I(X:Y)+m+P+3(u+t)+2(6z-4r-3s)+2(6z-6r-s)\notag\\
  &=I(X:Y)+P+3u+3t+12g-6(r-s)-d.\label{eq:directed}
\end{align}
Reverse the tests to $AB/D/C$ and $DC/A/B$ to get the other sign.
Together these two bounds give \eqref{eq:compact}, which is
\eqref{eq:main} upon expanding the terms. The separation was
proved in Section~\ref{sec:separation}.

For arbitrary dimensions first replace entropies involving the purifier
by those of their complements. We can then pass to finite-rank
approximations of the original state $\rho_{ABCDX}$.
Choose increasing finite-rank projections on each local support tending
strongly to the identity there. These supports are separable since the
marginals are trace class. Let $P_k$ be their product,
$p_k=\tr P_k\rho\to1$ and $\rho^{(k)}=P_k\rho P_k/p_k$.
The states and their reductions converge in trace norm. For every
displayed marginal $H$, partial trace gives
$p_k\rho_H^{(k)}\le P_{H,k}\rho_H P_{H,k}$.
Here $P_{H,k}$ is the product of the local projections on $H$.
Denote the eigenvalues of $\rho_H^{(k)}$ and $\rho_H$ in decreasing
order by $\lambda_j^{(k)}$ and $\lambda_j$, respectively. By the
min--max principle $\lambda_j^{(k)}\le\lambda_j/p_k$, and trace
norm convergence gives termwise convergence. For large
$k$, $p_k\ge1/2$. On a sufficiently far tail $2\lambda_j\le1/\mathrm e$,
so $-\lambda_j^{(k)}\log\lambda_j^{(k)}
\le -2\lambda_j\log\lambda_j$. This is summable by hypothesis. Dominated
convergence passes each linear inequality to the limit without introducing a
difference of infinite entropies.
\end{proof}

\subsection{What does the environment buy us?}\label{sec:gain}

Consider two changes to the bound \eqref{eq:compact}. Replace
$3t$ by $6t$ and take $b=(r+s)/2$ in each test, keeping the other
costs fixed. The midpoint averages the two directed bounds, so
these changes increase the right hand side by $3t+6|\Delta|$.
The doubled charge is motivated by the success exponents in
Figure~\ref{fig:twoends}. Applying the adjoint to the output
would also change the registers on which we estimate entropies,
so here we compare only the coefficients in the inequality.
On the table of Section~\ref{sec:separation} \emph{both} savings
vanish. What, then,
accounts for the separation?

The two environment terms in \eqref{eq:parameters} are
\begin{equation}\label{eq:hforms}
 h_X=-S(B\mid XDY)-q_X=S(B\mid AC)-q_X,\qquad
 h_Y=-S(A\mid YCX)-q_Y=S(A\mid BD)-q_Y .
\end{equation}
On the table they are one bit each. With these terms the upper
bound on $S_\xi(AB\mid\ok)/n$ from \eqref{eq:first} and
\eqref{eq:second} is zero in the limit. The lower bound on
$S_\xi(AB\mid CD\ok)/n$ from \eqref{eq:third} tends to two as
$\eta\downarrow0$. This would be an increase of conditional entropy
under further conditioning.

In fact deleting $-h_X-h_Y$ from the calculated upper bound gives a
basic inequality even with the two savings. Write $M=S(A)+S(B)$,
$k=I(A:B)$, and let $\F_0$ be the resulting expression on the right
of $0\le \F_0$. Then
\[
 \F_0=z+I(X:Y)+M-2m+3u+3t+12g-6|\Delta| .
\]
By \eqref{eq:kx} and the chain rule,
\[
 2k-u\le I(A:X)+I(A:Y)\le I(A:XY)+I(X:Y)
       \le 2S(A)-k+I(X:Y).
\]
For the first bound use also $I(A:Y)+u_Y\ge k$. The last two gaps
are $I(X:Y\mid A)$ and $I(A:CD\mid B)$, respectively. Averaging with
the analogous inequality for $B$ yields $M+I(X:Y)+u\ge3k$. Hence
\begin{equation}\label{eq:cert}
 \F_0=\big[M+I(X:Y)+u-3k\big]+3(k-d)+2u+3t+11g-6|\Delta|\ge0
\end{equation}
by \eqref{eq:kd} and $g\ge|\Delta|$. A separating table must therefore
satisfy $-S(B\mid XDY)-S(A\mid YCX)>q_X+q_Y$.

One should distinguish the different conditional entropies in
\eqref{eq:hforms}. On our ray $S(X\mid AC)=S(Y\mid BD)=-1$.
These particular signs are immaterial. Add to the table the entropy
vectors of two independent maximally entangled qubit pairs, on $BX$
and $AY$, respectively. Each pair adds one to the entropy of a set
precisely when it separates the two qubits. Thus $S(X\mid AC)$ and
$S(Y\mid BD)$ both become zero, while $h_X$ and $h_Y$ both increase
to two. The quantities $d,P,u,t,g,\Delta,I(X:Y)$ are unchanged. The
conditional entropies that enter the necessary condition above are
those of $B$ given $XDY$ and of $A$ given $YCX$.

\section{How many parties does a row need?}\label{sec:class}

How many labels do we need for \eqref{eq:rows} to exclude a
table allowed by the basic inequalities? We allow arbitrary
blocks, including empty ones, and count the purifying label
throughout.
We call the linear form $F$ of a single directed experiment a
\emph{generator}. The first task is to decide which generators
can be negative on the basic cone. In Section~\ref{sec:treecount} we
ask which of them follow from the others.

In \eqref{eq:rows} each row contributes its preparation terms and
the costs of its tests. The two remaining terms, $I(R:S)$ and
$\mathcal T(Z_*)$, involve all rows. Suppose a row's contribution
is nonnegative throughout the basic cone. By the chain rule,
deleting the row also decreases the two remaining terms by sums of
basic inequalities. The inequality for the smaller experiment therefore
implies the original one. We may discard all such rows.

How negative can the contribution of a single test be? Give its
site $e$ weight $w=1$ in columns $R,S$ and $w=2$ in column $E$.
With the notation of \eqref{eq:testcost}, we have
$\alpha+\beta=6+w$ and
\begin{equation}\label{eq:testlower}
\begin{aligned}
 \Lambda_e&:=c_e+w I(U:V)\\
 &=(\alpha-w)(l-i)+(\beta-w)(l-j)
             +w\big[I(UW:VH)-I(W:H)\big]\ge0 .
\end{aligned}
\end{equation}
All the differences are nonnegative by the basic inequalities.
Thus a test can subtract at most $wI(U:V)$ from $F$. We call
$\Lambda_e$ the \emph{loss} relative to this bound. Replacing
each $c_e$ by $-wI(U:V)$ gives a lower bound on the contribution
of a row. Its negative, the \emph{deficit} of that row, is the
most we need to compensate by the two terms shared by all rows.

\subsection{The cost of losing a site}

For a source row let $a',c'$ be the sites matched with $p,q$,
respectively. Its deficit satisfies
\begin{align}
 d_x&=I(a':p)+I(c':q)-D_x-v_x-3u_x-3t_x\notag\\
 &\le I(a:c)-I(a:c\mid p)-v_x-3u_x-2t_x .\label{eq:sourcebound}
\end{align}
Indeed, $I(c':q)\le I(c':p)+t_x$ by the chain rule, and
\[
 I(a:p)+I(c:p)-I(ac:p)=I(a:c)-I(a:c\mid p).
\]
If $x$ is empty then $u_x=D_x$. The possible savings in the two
tests are at most $D_x$ and $D_x+t_x$, so the preparation terms
alone cover them. Also, if any of the four arguments $U,V,W,H$
of a test is empty, then $c_e\ge0$ by \eqref{eq:testcost}. The
other test saves at most $D_x+t_x$. In either case we may delete
the row.

For an independent row write $(x,y,z)$ for its three sites in
column order, $M=PQ$ and $D=I(M:xyz)$. Dropping $3C_i$, the
deficit is at most
\[
  \delta=I(x:s_x)+I(y:s_y)+2I(z:s_z)-3D .
\]
Each mutual information on the right is at most $D$. If one test
has an empty argument, the remaining tests have total weight at
most three, so again we may delete the row.

Let $O$ be the block of labels outside $xyzPQ$. We claim
\begin{equation}\label{eq:deficit}
 \delta\le\min\{I(x:y),I(z:P),I(z:Q),I(z:O)\}.
\end{equation}
For the first inequality replace both occurrences of $I(z:s_z)$ by $D$ and
enlarge the other partners to $M$. Then
\[
 \delta\le I(x:M)+I(y:M)-D
          \le I(x:y)-I(x:y\mid M)\le I(x:y).
\]
For the second, keep a term paired with $P$, say $I(e:P)$, and one
$z$ term, using $I(z:s_z)\le I(z:M)$. There are two occurrences if
$e=z$. Bound the other two by $D$. Now
\[
  \delta\le I(e:P)+I(z:M)-D\le I(z:P),
\]
since $D\ge I(e:P)+I(z:Q\mid P)$. Interchange $P,Q$ for the third bound.
For the last, keep the $x$ term and a $z$ term. Use
\[
 I(z:M\mid O)=I(z:M\mid xy)=D-I(M:xy),\qquad
 I(z:M)\le I(z:O)+I(z:M\mid O).
\]
The first equality uses complementarity. Hence
$\delta\le I(x:M)+I(z:M)-D\le I(z:O)$.
This proves \eqref{eq:deficit}.

It follows from \eqref{eq:sourcebound} and \eqref{eq:deficit}
that $I(R:S)$ alone covers the deficit of any one row. We need
at least two rows with three nonempty entries each. Four parties
and their purifier supply only five labels, whereas three rows
would require nine. Thus on five or six parties it suffices to
consider exactly two rows.

On five parties the six entries use all six labels singly. If a
row is independent, its three external labels are partitioned into
$P,Q,O$. Either a block is empty or one block consists of the
other row's third entry $z'$. In both cases \eqref{eq:deficit}
bounds the deficit by $I(z:z')=\mathcal T(Z_*)$. As $I(R:S)$
covers the other row, a separation on five parties requires
\emph{two source rows}.

\subsection{Which direct rows separate on five parties?}\label{sec:fiveclass}

Fix the two source rows of Figure~\ref{fig:grid}. Write $p_X,q_X$
for the types prepared in order in the first row, and $p_Y,q_Y$
for those in the second. Here and in the classification proofs
$q_X,q_Y$ denote types. We return to the entropy quantities of
\eqref{eq:rates} when we compare coefficients in
Section~\ref{sec:treeproj}. A test $UV/W/H$ \emph{omits} the
labels outside $UVWH$. The following theorem and its six-party
counterpart in Appendix~\ref{app:six} concern the generators left
after the row deletions above.

\begin{theorem}[Direct rows]\label{th:fiveclass}
On five parties every nonbasic generator of \eqref{eq:rows} has,
up to relabelling, the two source rows $(A,C,X),(B,D,Y)$.
For this layout a generator is nonbasic precisely when it can be
obtained by the following choices.
\begin{enumerate}
\item Choose $p_X\in\{B,D\}$ and $p_Y\in\{A,C\}$. Call the other
member of the respective pair $m_X$ and $m_Y$.
\item Use $(q_X,q_Y)=(m_X,m_Y),(Y,m_Y)$ or $(m_X,X)$.
The matching within each row is arbitrary.
\item Choose one common alternative to $XY$, either $Xm_X$ or
$Ym_Y$. If $q_X=Y$ it must be $Xm_X$, and if $q_Y=X$ it must
be $Ym_Y$. Each test uses four singletons and omits either $XY$
or the chosen alternative.
\end{enumerate}
There are $61\,440$ ordered choices for a fixed layout. Up to
permutations of all six labels they give $17\,012$ distinct linear
forms.
\end{theorem}

For instance, take $p_X=B,p_Y=A$ and $q_X=D,q_Y=C$ as in
Theorem~\ref{th:main}. The tests there all omit $XY$. One may
also omit $XD$ in some tests, or $YC$ in some tests. Using both
of these alternatives in the same inequality makes it basic.

\begin{proof}
For sufficiency, start with the table of Section~\ref{sec:separation}.
Raise the entropy of the chosen alternative pair from four to six
and do the same for its complement. There are four tables, according
as the raised pair is $BX,DX,AY$ or $CY$. They satisfy the elementary
inequalities. Indeed, the two pairs with entropy six now have a
label in common, so two disjoint pairs cannot both be exceptional.
Each raised pair meets both exceptional triples, which also rules out
a simultaneous decrease from a triple and a pair in a doubly
conditioned inequality.

Every allowed test has $l=i=j=I(U:V)=2$ on the corresponding table.
In fact the four labels used contain neither exceptional pair and
their complement has entropy six. The four costs are therefore $-2$
each. The remaining terms of \eqref{eq:rows} sum to six, giving
$F=-2$. The substitution is checked in Appendix~\ref{app:certs}.

For necessity first set all $\Lambda_e$ equal to zero. The resulting
form
\[
       G=I(AB:CD)+I(X:Y)-d_X-d_Y
\]
must itself be nonbasic. Appendix~\ref{app:prune} shows by the chain
rule that this requires the first two conditions. A convenient
further lower bound from \eqref{eq:sourcebound} is
\[
       G'\,=\,I(AB:CD)+I(X:Y)-I(A:C)-I(B:D)+\sum_x(u_x+t_x).
\]
By \eqref{eq:testlower}, each loss $\Lambda_e$ is at least
$l-i$, hence at least any one elementary term in a chain
expansion of $I(V:WH\mid U)$ or $I(UV:H\mid W)$.
For every individually forbidden test, one such term $J_e$ makes
$G'+J_e$ basic. For two tests forcing different alternatives,
one term from each makes $G'+J_e+J_f$ basic. These are finite
identities, 52 in all after symmetry, verified as described in
Appendix~\ref{app:certs}. The two exclusions suffice because there
are only two alternatives.

Finally, each row admits two choices of the first type and two
matchings, giving $4^2=16$ choices in all. If neither second type
is a source, each alternative to $XY$ can be used on either or
both of two eligible tests. Counting the choice of $XY$ throughout
just once gives $1+2\cdot3=7$ possibilities. If one second type
is a source, the alternative is fixed, leaving four possibilities.
For a fixed omitted pair we may order both $U,V$ and $W,H$, giving
four orders per test. Thus the count is $(16\cdot7+32\cdot4)4^4$.
Expanding in entropy coordinates and identifying forms related by
permutations gives the last assertion.
\end{proof}

One may also fix the types and matchings, allowing all tests and
relabellings. Call such a choice a \emph{pattern}. The 48 patterns
reduce to 26 under row exchange, two of which give identical sets
of forms up to relabelling. Each of the remaining 25 classes
is indispensable if one generates the cone of inequalities by entire
patterns. For each class an integer table in the supplement satisfies
all the others and violates a member of that class. Theorem~\ref{th:treecount}
will instead test individual inequalities against all the others.

\section{How many preparations are needed?}\label{sec:trees}

Suppose that, after preparing $D_1$ from $B_1$ in
Figure~\ref{fig:row}, we use $B_1$ to prepare another register
$D'_1$. We can now test $C$ against $D_1$ and $A$ against $D'_1$.
What does the extra preparation cost? When we prepare $D_1$,
both $A$ and $C$ still need partners. This costs $I(D:AC\mid B)$
in the success exponent. When we prepare $D'_1$, only $A$ remains,
so we pay just $I(D:A\mid B)$. In particular, whenever the first
cost vanishes we can change the partner of $A$ for free.

We can repeat the operation with a different type at each step.
Once $A$ and $C$ have separate partners, we can continue to
prepare systems on either branch of the resulting tree.
How long do we need to make these branches?

\subsection{The cost of a preparation tree}\label{sec:treerule}

Keep the disjoint rows and tests of Section~\ref{sec:scheme}.
The root of a preparation tree supplies a register to be used in
one row. For a source row $(a,c,x)$ we start with a register of
type $p$, prepared from $x$ by the map $J_{x\to p}$ of
Lemma~\ref{lem:env}. For an independent row $(a,c,z)$ we supply
a fresh marginal of type $m$ outside $acz$.

At any stage we have a register of type $r$ and a set $L$ of
sites for which it must supply partners. We also write $L$ for
their union, which is disjoint from $r$. There are two operations.
\begin{enumerate}
\item \emph{Enlarge.} For $s$ disjoint from $rL$, apply $W_{r,s}$.
Keep the output of type $rs$ and leave the other copy of $s$ in
the environment. The cost in the success exponent is $I(s:L\mid r)$.
\item \emph{Split.} Write $r=r_1r_2$, apply the projection
$E_{r_1r_2}$ of Section~\ref{sec:typ}, and divide the sites
between the two factors. This costs zero. Assigning no site to a
factor amounts to discarding it.
\end{enumerate}
A branch ends when its register serves as the partner of a single
site. These final registers are the leaves of the tree. Each site
is tested once. After a split the two branches cannot be joined
again, although the labels occurring in their types may overlap.
We fix a finite tree before taking the limit in $n$.

For example, the direct source row enlarges $p$ to $pq$ and
immediately splits it into $p$ and $q$. The projection $E_{pq}$
acts as the identity on the output of $W_{p,q}$ by \eqref{eq:map}.
For a direct independent row take $m=PQ$, split off $P$ for
one site and use $W_{Q,P}$ for the other two.

\begin{proposition}[Iteration]\label{prop:trees}
Let $B_i$ be the sum of the enlargement costs in row $i$.
For preparation trees, \eqref{eq:rows} holds with $I(R:S)$,
$\mathcal T(Z_*)$ and the test costs unchanged. The contribution
of the preparations in row $i$ is
\begin{equation}\label{eq:treecost}
 \begin{array}{ll}
 D_x+v_x+3u_x+3B_i & \text{for a source row }(a,c,x),\\
 3I(m:acz)+3B_i & \text{for an independent row }(a,c,z).
 \end{array}
\end{equation}
\end{proposition}
\begin{proof}
For the probability estimate work backwards from the leaves.
Starting with a register of type $r$, the remaining preparations
and tests define an effect on $rL$. Its exponent is at most the
sum of the remaining enlargement costs plus
$2\sum_{e\in L}\gamma_e$. This holds at the leaves by
Lemma~\ref{lem:test}. At a split the two effects act on disjoint
factors of the reference marginal on $r_1r_2L$. Apply
Lemma~\ref{lem:joint} to their product. Multiplying on both
sides by $E_{r_1r_2}$ preserves the exponent bound by
Lemma~\ref{lem:transfer}, with the averaged system trivial. At an
enlargement Lemma~\ref{lem:temporary} adds
$I(s:L\mid r)$.
In the opening example, by the time we combine the tests on
$D_1C$ and $D'_1A$, we have already pulled the latter back
through its preparation to an effect on $B_1A$. We never need a
reference marginal containing two occurrences of $D$.

At the root apply Lemma~\ref{lem:env}, or, in the independent
case, first insert $\Pi_m$ on the fresh input and use
\eqref{eq:fresh}. Thus in \eqref{eq:cost} we replace $t_x$ and
$C_i$ by the respective $B_i$, and $D_i$ by $I(m:acz)$.

For the entropy estimates let $V$ denote the contraction of the
tree starting at $r$, before the tests. For each single output
partner of type $b$ we claim
\begin{equation}\label{eq:treeleg}
             \tr_{\ne b} VV^\dagger
       \lesssim 2^{n(S(r)-S(b))}\id_b .
\end{equation}
Here $\tr_{\ne b}$ traces out all outputs except this partner.
Follow the path to it. At an enlargement, tracing out the
untouched copy gives $\alpha_{r,s}^2 E_{rs}$ by \eqref{eq:mapident},
hence a factor $2^{n(S(r)-S(rs))+o(n)}$. At a split towards $r_1$,
use \eqref{eq:leg} to obtain $2^{n(S(r)-S(r_1))+o(n)}$. Operations
on the other branch can only decrease the reduction in question.
The entropy differences telescope. For the independent input,
$\Pi_m\omega_m\Pi_m\lesssim 2^{-nS(m)}\id_m$ now gives
\eqref{eq:freshleg}.

In particular the conditional estimate does not require the two
partners to be independent. In \eqref{eq:inputs2} we keep their
\emph{joint} operator after applying the tree to the outer partner.
Only after tracing out $B_R$ do we use \eqref{eq:treeleg}, on the
path to the $S$ partner. This is precisely the use of
\eqref{eq:innerleg} in Section~\ref{sec:prob}. The parameters
\eqref{eq:parameters} are unchanged, and the three occurrences of
$\ell_n$ in Lemma~\ref{lem:columns} give \eqref{eq:treecost}.
\end{proof}

\subsection{Four successive improvements}\label{sec:depth}

A preparation may serve several sites, or just one. We use two
different ways of counting it. For each test, follow the path
from the root to its partner and count the enlargements along
this path that serve \emph{only} this site. The \emph{depth} of
the experiment is the largest of these counts. For the
\emph{total number of maps} we count every $J$ and every $W$ once.
Splits, discards and tests count towards neither quantity. Thus a
direct source row has depth zero and uses two maps.

Let $\mathcal C_k\subseteq\Sigma_5$ consist of the tables satisfying
all tree inequalities of depth at most $k$. We place no limit on
the preparations common to several sites. Similarly, let
$\mathcal D_m\subseteq\Sigma_5$ impose all tree inequalities with
at most $m$ maps in total. The subscript $\infty$ means the
intersection over all finite bounds. Increasing either allowance
can only shrink the corresponding cone of tables.

\begin{theorem}[Depth on five parties]\label{th:depth}
We have
\begin{equation}\label{eq:depthchain}
 \boxed{\quad
 \Sigma_5\supsetneq\mathcal C_0\supsetneq\mathcal C_1
 \supsetneq\mathcal C_2\supsetneq\mathcal C_3
 \supsetneq\mathcal C_4=\mathcal C_\infty .\quad}
\end{equation}
The cone $\mathcal C_0$ is exactly the one obtained from direct
rows. Throughout the chain it suffices to use two source rows,
with one $J$ and one $W$ in each before the split, followed by
a separate path to each of the four tests. Each strict inclusion
after $\mathcal C_0$ can be witnessed by lengthening just one path.
\end{theorem}

\begin{proof}
We first reduce the common part of each tree, then shorten the
paths after the split. At each step we replace an inequality
$F\ge0$ by one of the form $F'\ge0$ with $F-F'$ basic. This
suffices because every table satisfying the new inequality and
the basic inequalities also satisfies the old one.

\emph{Two source rows.}
An enlargement increases the mutual information of the current
type with any site $e\in L$ by
\begin{equation}\label{eq:pathinc}
 I(e:rs)-I(e:r)=I(e:s\mid r)\le I(L:s\mid r).
\end{equation}
Discarding a factor can only decrease it. For a source row with
initial type $p$, let $\delta_x$ be the negative of the sum of the
preparation and test terms of that row.
From \eqref{eq:testlower} the two tests together save at most
$I(a:p)+I(c:p)+2B_i$. Hence
\begin{equation}\label{eq:treespare}
 \delta_x+v_x+3u_x+B_i
 \le \chi_p:=I(a:c)-I(a:c\mid p)\le D_x .
\end{equation}
If a path passes through the empty type, its test saves at most
$B_i$ and the other at most $D_x+B_i$. The row is then basic.
The same conclusion holds for an empty site or source, as before.

In an independent row take the first split with sites on both
sides and call its factors $P,Q$. By telescoping \eqref{eq:pathinc}
with all three sites together, the initial cost $I(m:acz)$ and the
enlargements before the split cover $I(PQ:acz)$. After the split
the sites on each branch have total weight at most three. By
\eqref{eq:pathinc}, the factor three in \eqref{eq:treecost}
therefore covers all further increases in the test savings.
We obtain exactly the bound \eqref{eq:deficit} with $s_e$ the factor
assigned to the branch of $e$. If a site is empty the remaining
sites have total weight at most three and the same argument
applies from the root. The counting
argument of Section~\ref{sec:class} now applies without change.
On six labels we need two source rows, using all the labels singly.

\emph{One enlargement before the split.}
Write $L=AC$, $M=BD$, $p=p_X$, $k=p_Y$. As in
Appendix~\ref{app:prune}, \eqref{eq:treespare} and purity give
\[
 \delta_X\le\min\{I(X:O_X),I(X:p),I(X:L)\},
 \qquad O_X=(LXp)^c .
\]
If $p$ contains $M$ the first bound is at most $I(X:Y)$.
If $p$ contains $Y$, then
$\delta_Y\le I(Y:k)\le I(Y:XL)\le I(X:Y)+u_X$.
In either case \eqref{eq:treespare} covers the other deficit.
Thus $p$ is one of $B,D$ and $k$ one of $A,C$. Write
$M=pn$, $L=kk'$ with $n,k'$ the remaining labels in each pair.

Let $T$ be the type just before the sites $A,C$ separate, and
$b$ the cost accumulated on the common path. Then
\[
                 b\ge I(L:T)-I(L:p).
\]
If $T$ contains $nY$, purity gives
$I(Y:L\mid X)\le I(nY:L\mid X)=I(nY:L\mid p)\le b+u_X$,
where $I(L:p\mid nY)=u_X$. Hence
$\delta_Y\le I(X:Y)+b+u_X$, again covered by \eqref{eq:treespare}.
If $T$ contains $X$, we have $I(L:X\mid p)\le b+u_X$.
The chain rule calculation in Appendix~\ref{app:prune} gives
\[
 \chi_p\le I(X:Y)+u_X+u_Y+I(L:X\mid p).
\]
It follows that $\delta_X\le I(X:Y)+u_Y$, which also makes the
inequality basic.

The split needs two nonempty factors. Thus $T=pn$ or $pY$, and
in either case we can go directly from $p$ to $T$ with one
enlargement at cost $I(L:T\setminus p\mid p)\le b$. We keep
both subsequent paths. The same argument applies to the other row.
At depth zero no further enlargement is allowed. As each factor
is a singleton, this gives precisely the direct rows.

\emph{Four enlargements after the split.}
After the split the changes of type on the path to a site $e$
have a simple cost. Put $f(r)=I(e:r)$. An upward step enlarges
the type and costs the increase in $f$. A downward step discards a
factor and costs zero. If two nonconsecutive types are comparable
by inclusion, go directly from the first to the second. The cost
is at most the sum of the intervening increases in $f$. Remove
such detours, including returns to the same type.

The remaining steps alternate. Call a type at the top of an
upward step a peak, and one at its foot a valley. The starting
type is a singleton. After the first upward step no later type
can contain that singleton, since we could then have taken a
shortcut. Excluding also the site $e$ leaves only four labels.

On four labels there cannot be four more upward steps. Otherwise
we would have
\[
 V_1\subsetneq P_1\supsetneq V_2\subsetneq P_2
 \supsetneq V_3\subsetneq P_3\supsetneq V_4\subsetneq P_4
\]
where $V_i$ are valleys, $P_i$ are peaks, and no nonconsecutive
pair is comparable. If no $V_i$ is a singleton,
the $P_i$ must be the four triples. The pair $V_1$ would lie in two
of them. If one $V_i$ is a singleton, the other three form an
antichain (no one contains another) on the remaining three labels.
They are thus either all singletons or all pairs. Four singletons
leave no possible $P_4$.
In the other case two consecutive pairs have a common peak containing
all three pairs. This proves saturation at depth four.

\emph{Strictness.}
The first separation is Theorem~\ref{th:main}. For the other four
we give the minima of $F$ over two source rows on four basic tables.
Column $j$ allows up to $j$ enlargements on \emph{every} path
after the split. The last column evaluates one experiment on
each table. For table $i$ it uses $i$ such enlargements on a
single path and none on the other three.
\begin{center}
\begin{tabular}{@{}crrrrrr@{}}
\toprule
Table & $0$ & $1$ & $2$ & $3$ & $4$ & One path\\
\midrule
1 &0&$-20$&$-20$&$-20$&$-20$&$-10$\\
2 &0&0&$-84$&$-84$&$-84$&$-18$\\
3 &0&0&0&$-12$&$-12$&$-12$\\
4 &0&0&0&0&$-60$&$-32$\\
\bottomrule
\end{tabular}
\end{center}
Thus table $i$ lies in $\mathcal C_{i-1}$ but violates an
inequality of depth $i$. For example, on the fourth table use the
initial pairs $BD,AC$
of Figure~\ref{fig:grid}. Keep three branches unchanged and on the
branch of $D$ replace the partner $C$ successively by $Y,A,X,B$.
A move between successive singletons $r,s$ means adjoining $s$ and
discarding $r$, at cost $3I(e:s\mid r)$ in the inequality.
Use tests $AB/D/C$, $CD/A/B$, $AB/C/D$, $DB/C/A$ at $A,C,B,D$,
respectively. This gives $-32$ although all depth-three inequalities
hold. Appendix~\ref{app:budget} gives the minimisation and the
location of the four certificates.
\end{proof}

\subsection{How many of the inequalities are needed?}\label{sec:treecount}

The $17\,012$ forms of Theorem~\ref{th:fiveclass} are all
nonbasic, but many follow from others on the list. We now ask
which inequalities we must retain when we allow arbitrary depth.

Regard each inequality as a linear functional on the $31$
entropy coordinates. The nonnegative combinations of the basic
inequalities and the directed tree inequalities form the dual
cone of $\mathcal C_\infty$, since Theorem~\ref{th:depth} reduces
the generators to a finite list. We identify positive multiples
of a form, which span the same ray. A ray is \emph{extreme} if a
sum of two elements of the cone can lie on it only when both
summands lie on it. We call an inequality \emph{indispensable} if
it spans a nonbasic extreme ray. We test each labelled form
against all other rays, including its distinct permutations.
Only then do we identify permutations.

\begin{theorem}[Five-party classification]\label{th:treecount}
There are $1\,652\,818$ indispensable classes of tree inequalities
up to permutations of the six purified labels. The following table
gives the least depth of a representative of each class.
\begin{center}
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Depth & $0$ & $1$ & $2$ & $3$ & $4$\\
\midrule
Classes & $5\,872$ & $237\,956$ & $832\,901$ & $561\,021$ & $15\,068$\\
\bottomrule
\end{tabular}
\end{center}
The $5\,872$ classes at depth zero are exactly the indispensable
ones for direct rows alone. With the purifier fixed the full count
is $9\,916\,494$, and with every label fixed it is $1\,189\,979\,280$.
\end{theorem}

For example, the $832\,901$ classes in the middle column require
depth two and remain indispensable even when arbitrarily long
paths are allowed. An inequality needed at depth two could in
principle become redundant at greater depth. Such an inequality
would not enter this count.

\begin{proof}
We describe the two reductions that make the computation possible.
The integer checks are given in Appendix~\ref{app:elimination}.

\emph{Which experiments separate?}
Shorten each path as in Theorem~\ref{th:depth}. At an interior
point of the path replace a peak by the union of its neighbours
and a valley by their intersection.
Each replacement subtracts a basic term, since it lowers a peak of
$I(e:r)$ or raises a valley. Repeat until no change is possible.
Between shortenings the sum of peak sizes minus the sum of valley
sizes decreases. Call the resulting paths reduced.

Keep the initial preparation and matching in each row, and replace
each branch starting at $r_0$ by the contribution $-I(e:r_0)$.
The result is the same lower bound $G$ as in the proof of
Theorem~\ref{th:fiveclass}. What is the difference $F-G$? At the
endpoint we have the nonnegative loss
$\Lambda_e$ in \eqref{eq:testlower}. Along the path the remaining
loss telescopes to
\begin{equation}\label{eq:pathloss}
      2\sum_{r\to rs} I(e:s\mid r)
           +\sum_{rs\to r} I(e:s\mid r).
\end{equation}
Indeed, an enlargement costs three times the increase in mutual
information, of which the test can recover one. A deletion costs
nothing but gives up the corresponding saving.

Write $f_0$ for the separating table of Section~\ref{sec:separation}.
As in Section~\ref{sec:fiveclass}, form four more tables by
raising the entry of just one of $AY,BX,CY,DX$ and its complement
from four to six. For the fixed layout $ACX,BDY$ the
criterion for a reduced directed form $F$ is
\begin{equation}\label{eq:screen}
 F\ \text{is nonbasic}
 \quad\Longleftrightarrow\quad
 F(f)=-2\ \text{on at least one of the five tables}.
\end{equation}
Since all five tables are basic, a negative value on any one of
them proves that the inequality is nonbasic.
Conversely, fix the initial preparations and matching. Of the
five tables, at most three give $G<0$, and on each $G=-2$.
If all the losses vanish on one of them, we are done. Otherwise
choose for each such table one elementary term in the chain
expansion of the losses that is positive on that table. There
are at most three terms to choose. The finite check in
Appendix~\ref{app:elimination} shows that adding just these
terms to $G$ already gives a basic inequality. Hence $F$ too is
basic.

\emph{Which experiments can imply a given inequality?}
Up to permutations there are just two tables to consider, $f_0$
and its modification $f_1$ at $AY$. For $a=0,1$ there is a table
$z_a\in\mathcal C_\infty$ such that a reduced nonbasic form $F$
vanishes on $z_a$ precisely when $F(f_a)=-2$. Every elementary
basic form vanishing on $z_a$ also vanishes on $f_a$.

Suppose $F(f_a)=-2$, and write $F$ as a nonnegative combination
of other reduced forms and elementary basic inequalities.
Evaluating at $z_a$ shows that every summand with positive
coefficient must vanish there, since all are nonnegative on
$z_a$. In other words, the search for an implication is confined to the
\emph{face} of the dual cone consisting of forms that vanish on
$z_a$.
Evaluating now at $f_a$ shows that the coefficients of the
nonbasic terms sum to one.

Consequently, on each face we take the convex hull of the
nonbasic forms and add the cone generated by the elementary
forms vanishing on $z_a$. The vertices of this set are exactly
the indispensable forms on the face. To find the minimum of a
linear functional over the nonbasic forms for a fixed choice up
to the split, we may minimise separately on each of the four
branches. This avoids listing every quadruple. The two calculations
give $51\,695$ classes on the first face and $1\,601\,123$ further
classes on the second. Minimising over all representations of the
same ray gives the depth counts. In $2\,124$ classes the choice
of representation affects the depth.

Why does every indispensable direct inequality remain
indispensable? Set $b(J)=|J|(6-|J|)$. Every elementary basic
form takes value two on $b$. The check of \eqref{eq:screen} leaves only
tests in which $U,V,W,H$ are single labels. Hence on $b$ the
two terms shared by all rows contribute
ten, the two initial rows $32$ each and the four tests $34$ each.
Each additional label adjoined costs six. Thus $F(b)\ge210$, with
equality precisely at depth zero. On any of the faces just used,
a form with value $210$ can therefore be implied only by direct
forms, with no basic summand. Conversely, an implication among direct
forms remains valid at every depth.
\end{proof}

\subsection{A sharp bound on the total number of maps}\label{sec:total}

Allowing four further preparations on each branch would give
$2+2+4\cdot4=20$ maps. We can do better because a long path on
one branch restricts the choices on the others if the inequality
is to be indispensable.

\begin{corollary}[Total number of preparations]\label{cor:total}
The cones with a bound on the total number of maps satisfy
\begin{equation}\label{eq:totalchain}
 \boxed{\quad
 \Sigma_5=\mathcal D_3\supsetneq
 \mathcal D_4\supsetneq\mathcal D_5\supsetneq\cdots
 \supsetneq\mathcal D_{15}\supsetneq\mathcal D_{16}
 =\mathcal D_\infty .\quad}
\end{equation}
Here $\mathcal D_4=\mathcal C_0$ and
$\mathcal D_{16}=\mathcal C_4$. In particular two outer
preparations, at most fourteen conditional preparations and
four tests suffice.
\end{corollary}
\begin{proof}
Each of the two source rows needs one $J$ and at least one $W$
to supply two nonempty branches. The reductions of
Theorem~\ref{th:depth} never increase the total number of maps.
Count the same extreme rays as in Theorem~\ref{th:treecount},
now by the least total number of maps in one experiment.
\begin{center}
\begin{tabular}{@{}rr@{\qquad}rr@{\qquad}rr@{}}
\toprule
Maps & Classes & Maps & Classes & Maps & Classes\\
\midrule
4 & $5\,872$   & 9  & $352\,786$ & 14 & $2\,909$\\
5 & $46\,434$  & 10 & $257\,820$ & 15 & $604$\\
6 & $141\,554$ & 11 & $138\,845$ & 16 & $100$\\
7 & $267\,815$ & 12 & $54\,927$  &    & \\
8 & $370\,518$ & 13 & $12\,634$  &    & \\
\bottomrule
\end{tabular}
\end{center}
Every total from four to sixteen occurs. A positive sum on an
extreme ray can use only summands on that ray. Thus each new
total gives a strict inclusion. Conversely, by the finite
reduction the cone of inequalities is polyhedral, and all its
nonbasic extreme rays have now been accounted for.
\end{proof}

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
\node[note] at (1.45,.78) {Before the split};
\node[note] at (7.14,.78) {Partner types after the split};
\node[note] at (11.4,.78) {Site};
\node[note] at (13.35,.78) {Test};
\foreach \y/\source/\p/\q in {0/X/D/B,-2.16/Y/C/A}{
  \node[env,minimum width=2.7cm,minimum height=.72cm] at (1.45,\y-.43)
  {$J_{\source\to \p},\ W_{\p,\q}$};
  \draw[wire] (2.8,\y-.43)--(3.21,\y-.43);
  \draw[flow] (3.21,\y-.43)--(3.21,\y)--(3.86,\y);
  \draw[flow] (3.21,\y-.43)--(3.21,\y-.86)--(3.86,\y-.86);}
\foreach \y/\site/\seq/\lastx/\test in {
 0/A/{D,X,B,Y,C}/4/{AC/B/D},
 -.86/C/{B,Y,A}/2/{AC/B/D},
 -2.16/B/{C,Y,A,X,D}/4/{BD/A/C},
 -3.02/D/{A,X,B}/2/{BD/A/C}}{
  \foreach \reg [count=\i from 0] in \seq {
    \node[make,minimum width=.58cm,minimum height=.52cm] at (4.2+1.46*\i,\y) {$\reg$};
    \ifnum\i>0
      \draw[flow,prep] (4.2+1.46*\i-1.15,\y)--(4.2+1.46*\i-.32,\y);
    \fi}
  \draw[wire] (4.2+1.46*\lastx+.31,\y)--(10.82,\y);
  \node at (11.4,\y) {$\site$};
  \node[gate,minimum width=2.05cm,minimum height=.54cm] at (13.35,\y) {$\test$};}
\end{tikzpicture}
\caption{An inequality requiring sixteen maps. Each green arrow
adjoins the next singleton and discards the previous one.
The four paths cost $4,2,4,2$ maps, in addition to the four on the
left. The same test notation occurs twice in each row of the
experiment, on different physical registers.}\label{fig:longtree}
\end{figure}

There is a short independent check of the last strict inclusion.
On the basic table in Appendix~\ref{app:budget} every experiment
with at most fifteen maps has nonnegative value, whereas
Figure~\ref{fig:longtree} gives $-6$. In particular the need for
sixteen maps can be established without enumerating the extreme rays.

One might also ask whether it suffices to pass a single label
from one preparation to the next, as in Figure~\ref{fig:longtree}.
It does not. In $164\,904$ indispensable classes every reduced
representation has exactly one branch with successive type sizes
$1,3,2,3,1$.
For example the branch of $D$ in entry $51\,735$ of the catalogue is
\[
             X\ \longrightarrow\ ACX\ \longrightarrow\ AC\
                \longrightarrow\ ABC\ \longrightarrow\ B .
\]
Here the arrows show every change of type, including deletions.
The register $AC$ is kept together for the second preparation.
Without reduction the size sequence need not be unique, since
the chain rule lets us replace $X\to ACX$ by $X\to AX\to ACX$
at the same cost.
Among the reduced paths surviving \eqref{eq:screen} we find only
two possibilities. Either each successive preparation passes on
one label, as in Figure~\ref{fig:longtree}, or the type sizes
are as in this example. If $n'$ counts enlargements after the splits
and $c$ counts branches of the second shape, then
$F(b)=210+6(n'+c)$. All reduced representations of a given extreme
class agree on $n'$ in the enumeration. Thus they also agree on $c$,
which takes only the values zero and one. A path passing on one label at each step
can be shortened by erasing loops without introducing a two-label
intermediate partner. It cannot supply any of the classes
with $c=1$.

\subsection{How much does iteration improve the five-party bound?}\label{sec:treeproj}

The four strict inclusions after $\mathcal C_0$ in
\eqref{eq:depthchain} concern the full entropy vector. How many of
them can we see if we retain only the quantities occurring in the
five-party inequality? Put
\[
  D_0=d-I(X:Y)-P,\qquad
  \pi_5(f)=(D_0,u,t,g,\Delta),
\]
where we evaluate the quantities in \eqref{eq:compact} on the
table $f$. A point belongs to the projection of a cone if
it has a \emph{lift}, that is, a full table in the cone with those
five coordinates. We compare the best bound on $D_0$ from direct
rows with the best one from arbitrary finite preparation trees.

\begin{theorem}[Five-coordinate projection]\label{th:treeproj}
Only the first improvement survives projection.
\begin{equation}\label{eq:projectedchain}
 \pi_5(\mathcal C_0)\supsetneq\pi_5(\mathcal C_1)
       =\pi_5(\mathcal C_\infty).
\end{equation}
For direct rows the cone $\pi_5(\mathcal C_0)$ is given by
\begin{equation}\label{eq:fiveproj}
 u,t\ge0,\qquad g\ge|\Delta|,\qquad
 D_0\le 3u+3t+12g-6|\Delta|.
\end{equation}
For the common cone on the right of \eqref{eq:projectedchain},
retain $u,t\ge0$ and $g\ge|\Delta|$ and replace the bound on $D_0$ by
\begin{equation}\label{eq:treeplanes}
 \begin{gathered}
 D_0\le 3u+\min_{0\le i\le4}
              \frac{b_i t+c_i g-e_i|\Delta|}{q_i},\\[3pt]
 \begin{array}{c|rrrrr}
 i&0&1&2&3&4\\ \hline
 q_i&1&7&22&7&3\\
 b_i&3&99&342&112&49\\
 c_i&12&54&159&49&21\\
 e_i&6&12&27&6&3
 \end{array}
 \end{gathered}
\end{equation}
The term $i=0$ is the direct bound. To obtain all four additional
bounds it suffices to allow one further conditional preparation per row.
\end{theorem}

For example, when $r=s$, the two bounds take the particularly
simple form
\[
\begin{aligned}
 \text{Direct rows}\qquad &D_0\le 3u+3t+12g,\\
 \text{Arbitrary trees}\qquad
     &D_0\le 3u+\min\{3t+12g,\,16t+7g\}.
\end{aligned}
\]
Thus changing the partners helps precisely when $13t<5g$.
For $t=0$ and arbitrary $\Delta$, the improved bound is
$D_0\le 3u+7g-|\Delta|$.

\begin{proof}
\emph{Direct rows.}
The forward inclusion follows from Theorem~\ref{th:main}. For the
reverse inclusion consider the following six rays.
\[
\begin{array}{c|rrrrrr}
 D_0 & 3&6&48&6&6&-6\\
 u   & 1&0&0&0&0&0\\
 t   & 0&2&0&0&0&0\\
 g   & 0&0&4&1&1&0\\
 \Delta&0&0&0&1&-1&0
\end{array}
\]
The supplement gives integer lifts of the first four rays, tested
against every choice of direct rows and tests. Exchanging the rows
gives the fifth. A Bell pair on $XY$ gives a positive multiple of
the last. For a point in
\eqref{eq:fiveproj} use the first three rays for $u,t,g-|\Delta|$,
then the fourth or fifth according to the sign of $\Delta$. The
last ray lowers $D_0$ by any desired amount.

\emph{One further preparation.}
Suppose $\Delta\ge0$. Use the initial pairs $BD,AC$ as in
Figure~\ref{fig:grid}, but take $R=CD$, $S=AB$. Keep the partners
of $C,D$. At $A$ either keep $B$ or replace it by $v$ at a cost
of $3I(v:A\mid B)$, and similarly at $B$ starting with $A$.
The following six choices specify forms $F_j\ge0$. Each entry
$UVWH$ denotes the test $UV/W/H$ and so specifies the final
partner as well.
\begin{center}
\begin{tabular}{@{}cccc@{}}
\toprule
$j$ & Both $R$ tests & $S$ at $A$ & $S$ at $B$\\
\midrule
0 & $CDBA$ & $BACD$ & $BACD$\\
1 & $CDAB$ & $ACBD$ & $BDAC$\\
2 & $DCBA$ & $ACBD$ & $BDAC$\\
3 & $CDBA$ & $ACBD$ & $BACD$\\
4 & $CDBA$ & $ADBC$ & $BDAC$\\
5 & $CDBA$ & $ACBD$ & $BDAC$\\
\bottomrule
\end{tabular}
\end{center}
Set $H_i=b_i t+c_i g-e_i\Delta-q_i(D_0-3u)$ and put
\[
 J=I(C:D\mid AB),\quad K=I(C:D\mid B),\quad
 N=I(A:D\mid BC),\quad M=I(A:C\mid BD).
\]
Expanding gives
\begin{align*}
 H_0&=F_0,\\
 2H_1&=192J+3F_1+4F_3+2F_4+5F_5,\\
 H_2&=336J+6K+6N+3F_1+2F_3+17F_5,\\
 2H_3&=224J+F_2+F_1+12F_5,\\
 2H_4&=96J+4K+2N+2M+F_1+5F_5.
\end{align*}
Exchange the two rows to change the sign of $\Delta$.

\emph{Arbitrary depth.}
For the converse, take $u,t\ge0$, $g\ge\Delta\ge0$ and impose
\eqref{eq:treeplanes}. With $D_0-3u$ as the first coordinate,
$u$ can vary independently of the other four. In these four
coordinates we intersect triples of independent bounding planes
and keep the rays satisfying all the inequalities. Restoring $u$
gives the following list of generators.
\[
\begin{array}{c|rrrrrrrr}
 D_0&3&171&1119&819&6&7&3&-1\\
 u&0&0&0&0&0&0&1&0\\
 t&1&5&25&15&0&0&0&0\\
 g&0&13&107&87&1&1&0&0\\
 \Delta&0&0&35&35&1&0&0&0
\end{array}
\]
The supplement gives a lift of each ray satisfying every finite
tree inequality, checked by the recurrence of
Appendix~\ref{app:budget}. Nonnegative combinations of the lifts
give the reverse inclusion for $\Delta\ge0$, and exchanging the
rows gives it for $\Delta\le0$. Thus the bounds obtained with a
single further preparation per row describe the projection even
at unrestricted depth.

Finally, the third direct ray $(48,0,0,4,0)$ violates
\eqref{eq:treeplanes} by twenty, since $48-7\cdot4=20$.
This proves the strict inclusion in \eqref{eq:projectedchain}.
\end{proof}

For direct rows the description \eqref{eq:fiveproj} also answers
the question of optimal coefficients. Evaluating
$D_0\le a u+b t+c g-e|\Delta|$ on the six direct rays shows that,
for $e\ge0$, it follows precisely when
\[
             a\ge3,\qquad b\ge3,\qquad c\ge12,\qquad c-e\ge6 .
\]
The coefficients of $I(X:Y)$ and $P$ separately must be at least
one even if the remaining coefficients are allowed to vary. Two
tables with $u=t=g=0$ give $(d,I(X:Y),P)=(1,1,0)$ and $(2,0,2)$.
The first is the common bit with its purifying system, and the
second is verified in the supplement. All optimality statements
here and below concern deductions from the stated inequalities.
No quantum realisation of the extremising tables is presumed.

\section{A sharp six-party bound for direct rows}\label{sec:sharp}

What can we do with six systems that we could not do with five?
A \emph{grouping} of a purified five-party inequality substitutes
six pairwise disjoint blocks for its six labels. The blocks may be
empty and their union must be all seven labels of the six-party
purification. Thus any labels unused in the five ordinary arguments
go into the purifying block. This ensures that complementation
commutes with substitution. If all six blocks are nonempty,
exactly one is a pair. We shall separate a table that satisfies
every such grouping of every five-party inequality of
Section~\ref{sec:trees}.

Recall from Section~\ref{sec:class} that on five parties a separation
requires two source rows. On six parties we can supply each row
with a pair independent of the input. This frees the third entry
of each row for a further test. Those two extra tests will give
the separation.

We also determine the best coefficients obtainable with the
direct rows of Theorem~\ref{th:rows}. Each row makes one
conditional preparation after receiving its initial register
or pair. The row inputs themselves may be any disjoint blocks
and need not exhaust the seven labels. We allow either choice of
preparation in each row. We optimise over the tests
directly, independently of the classifications in
Appendix~\ref{app:six}.

Let $A,B,C,D,X,Y$ be the six systems and $Z$ a purifier. Define
\begin{align}
 T={}&S(BD)+S(BX)+S(CD)+S(CX)-S(B)-S(C)-S(D)-S(X)\notag\\
     &+S(BCY)+S(ABCY)-S(AY)-S(BCDXY),\label{eq:sixT}\\
 U={}&S(DY)+S(ACDXY)-S(ABCDX)=S(DY)+S(BZ)-S(YZ),\notag\\
 L={}&2S(BD)+S(B\mid X).\notag
\end{align}
The expression for $T$ has a useful interpretation. By purity,
\begin{equation}\label{eq:Tpositive}
\begin{aligned}
 T={}&I(B:DZ\mid X)+I(C:BXZ\mid D)\\
    &+I(D:CY\mid B)+I(X:BDY\mid C).
\end{aligned}
\end{equation}
Thus $T\ge0$, with equality precisely when all four conditional
mutual informations vanish. The quantity $U$ can have either sign.
On the face $T=0$ we shall prove $L\le4U$. How large a multiple
of $T$ must we add on the right to obtain an unconditional
inequality? The following theorem gives a sufficient coefficient.
We prove its optimality for direct rows in Section~\ref{sec:proj}.

\begin{theorem}\label{th:short}
For any state on six systems,
\begin{equation}\label{eq:short}
              \boxed{\quad 2L\le23T+8U .\quad}
\end{equation}
The inequality holds also in arbitrary dimensions whenever the
displayed entropies of the six systems are finite. It separates
an extreme ray of $\Sigma_6$ that satisfies every grouping of the
five-party inequalities, even those of arbitrary depth.
\end{theorem}

\subsection{A proof with two symmetrised inequalities}

For two independent rows we can make the contributions of the
first two columns symmetric. With the sites, partners and tests
fixed, give weight $1/2$ to each choice of which column of
partners to keep. In column $E$ average the two orders $UV/W/H$
and $VU/H/W$ with weights $3/4$ and $1/4$, independently at each
site. Here $U,V$ denote the ordered pair in the test notation
of Section~\ref{sec:scheme}. By \eqref{eq:testcost} the resulting
form $F^{\rm s}$ retains the terms $3(D_i+C_i)$ and each test
contributes
\[
 c_e^{\rm s}=
 \begin{cases}
     6l-5i-2j &\text{in columns $R$ and $S$},\\
     6l-5i-3j &\text{in column $E$}.
 \end{cases}
\]
For example, the coefficient of $i$ in the first two columns
is the average of $-4$ and $-6$.

\begin{proof}[Proof of Theorem~\ref{th:short}]
Use two independent rows and arrange their sites as follows.
\[
 \begin{array}{c|ccc}
       & R&S&E\\ \hline
      1&B&C&Y\\
      2&D&X&Z
 \end{array}
\]
Thus $A$ is left outside, while the purifier $Z$ is tested.
The table specifies two choices of partners and tests. In each
row supply $PQ$, prepare $P'$ from $Q$, and match $P,Q,P'$ to
the sites $J,K,N$ in that order, as in Figure~\ref{fig:ind}.
The last three entries give the tests in this same order.
\begin{center}
\begin{tabular}{@{}cc cc ccc@{}}
\toprule
Instance & Row & $PQ$ & $JKN$ & $T_J$ & $T_K$ & $T_N$\\
\midrule
1&1&$DX$&$YBC$&$YD/B/X$&$XB/C/D$&$CD/X/B$\\
1&2&$CB$&$XZD$&$CX/D/B$&$ZB/D/C$&$CD/X/B$\\
\addlinespace
2&1&$DX$&$YCB$&$YD/B/X$&$CX/B/D$&$BD/C/X$\\
2&2&$BC$&$ZXD$&$ZB/D/C$&$CX/D/B$&$DB/X/C$\\
\bottomrule
\end{tabular}
\end{center}
In the first row of the first instance, for example, $YD/B/X$
tests $Y$ with the $D$ of the fresh pair, while $CD/X/B$ tests
$C$ with the new register of type $D$ prepared from $X$.
Write $F^{\rm s}_1,F^{\rm s}_2$ for the two resulting forms.
Expanding the conditional mutual informations gives
\begin{equation}\label{eq:shortcert}
 23T+8U-2L=\frac{2F^{\rm s}_1+F^{\rm s}_2}{3}+\mathcal R,
\end{equation}
where
\begin{align*}
\mathcal R={}&14I(DX:Y\mid AZ)+12I(BC:Z\mid AY)\\
 &+8I(BC:X\mid AY)+6I(C:DX\mid AZ)\\
 &+4I(Y:Z)+2I(Y:Z\mid D)+2I(A:D\mid YZ)\\
 &+I(B:Z\mid D)+I(Y:Z\mid B)+I(D:Z\mid B)\\
 &+I(C:X\mid B)+I(A:B\mid YZ).
\end{align*}
For the identity one adds $I(BD:CX)+I(Y:Z)$ once per instance,
uses the symmetric costs above and replaces each set containing
$Z$ by its complement. All summands are nonnegative. The finite-rank
argument in the proof of Theorem~\ref{th:main} again applies.

For the separation we define a table $h_0$ by complementation.
Of $J$ and $J^c$ choose the one containing fewer of $Y,Z$. If
each contains one, choose the set without $A$. Denote the chosen
set by $J$ and put $b=\id_{\{A\in J\}}$,
$k=|J\cap\{B,C\}|$, $l=|J\cap\{D,X\}|$. Then set
\begin{equation}\label{eq:hzero}
 h_0(J)=
 \begin{cases}
  2b+k+l+2\id_{\{k+l>0\}}, & J\cap\{Y,Z\}=\varnothing,\\
  4+l+\id_{\{k=1\}}, & Y\in J,\\
  4+k+\id_{\{l=1\}}, & Z\in J .
 \end{cases}
\end{equation}
We obtain $(T,U,L)=(0,2,9)$. Thus \eqref{eq:short} would
require $18\le16$. All 336 elementary conditional mutual
informations are nonnegative. The coefficient vectors of those
that vanish span a space of dimension 62 in the 63 independent
coordinates, so $h_0$ spans an extreme ray of $\Sigma_6$.
The minimum of \eqref{eq:rows} over two source rows is zero even
when all seven labels are available in the choices of types and test
marginals. For a grouping of a five-party tree inequality into
six nonempty blocks, merge the unique pair and use the unrestricted
recurrence in Appendix~\ref{app:budget} on the resulting six labels.
The minimum is nonnegative for each of the $21$ mergers.
If a block is empty, at most five nonempty blocks remain.
The resulting inequality is basic by Theorem~\ref{th:four}
applied to these blocks.
The finite checks are included in the supplement.
\end{proof}

How much does the coefficient of $C_i$ matter? In \eqref{eq:rows}
replace $3C_i$ by $6C_i$ in every independent row, leaving all
other terms, including $3t_x$ in source rows, unchanged. As in
Section~\ref{sec:gain}, this is a comparison of inequalities.
For this modified family of direct rows the least $\alpha$ in
$L\le\alpha T+4U$ is $13$. The certificate for $13T+4U-L$ in
the supplement uses only symmetrised independent rows and basic
inequalities.

For the converse, let $h$ be the table \texttt{expensive\_point}
in \texttt{anc/six/projection.json}. Write $e_{ij}$ for the entropy
table of a maximally entangled qubit pair on $i,j$ with the other
systems pure. The table $h$ alone violates a mixed inequality.
Instead take
\[
 h^*=h+4e_{AC}+e_{AX}.
\]
Both Bell pairs contribute zero to each of $T,U,L$, so $h^*$
still has $(T,U,L)=(4,112,500)$. On this basic table the minima of
the modified expressions over the $20\,160$ ordered layouts with
nonempty arguments are $64$ for two source rows, $2$ for a mixed
pair and $0$ for two independent rows. These minima use all
directed tests. They are obtained by the minimisation in
\texttt{anc/mixed.py} with $6C_i$ in place of $3C_i$ in the
independent row. The row reductions of Section~\ref{sec:class}
still apply since the extra charge $3C_i$ is nonnegative.
Thus $500\le4\alpha+4\cdot112$ is necessary, giving
$\alpha\ge13$ even when all direct rows are allowed.

\subsection{Three inequivalent ways to use two rows}\label{sec:compare}

There are three ways to choose the two direct rows. Do we need
all three? Write $\mathcal B=\Sigma_6$. Within $\mathcal B$ let
$\mathcal S$ consist of the tables satisfying every inequality
with two source rows, $\mathcal I$ those satisfying every inequality
with two independent rows, and $\mathcal M$ those satisfying every
mixed inequality, with one row of each kind. Put
$\mathcal A=\mathcal S\cap\mathcal I\cap\mathcal M$.

All seven labels are available when choosing reference marginals,
even a label outside both rows. In particular $\mathcal S$ imposes
all substitutions of six blocks into the direct five-party
inequalities. It also allows us to use two labels together as a
site in one row and separately in the tests of the other.

\begin{corollary}\label{cor:independent}
None of the three families follows from the other two together
with the basic inequalities. In fact, for every nonbasic directed
generator from two independent rows, some table in $\mathcal S$
violates its inequality.
\end{corollary}
\begin{proof}
Adjoin a trivial seventh label to the table of
Section~\ref{sec:separation}. This violates a source inequality.
The presence of an independent row on the six remaining labels
makes an inequality basic by \eqref{eq:deficit}.

To separate the independent rows from the other families we use
the four basic tables
$h_{00},h_{01},h_{10},h_{11}$ of \eqref{eq:fourh} in
Appendix~\ref{app:six}. The minima of the two-source forms with
nonempty arguments on these tables are $6,0,0,0$, respectively,
by direct minimisation. By Theorem~\ref{th:class}, every nonbasic
directed generator from two independent rows takes the value $-2$
on at least one of the four tables, after relabelling. Moreover
$h_{00}$ satisfies every mixed inequality. It violates, for example,
the independent generators with singleton $W,H$ satisfying the
criterion of Appendix~\ref{sec:star} in the layout \eqref{eq:layout}.

For the mixed rows, increase $h_0$ by one on the three triples $BCY,ADZ,AXZ$
and their complements. The resulting table is basic and satisfies
every inequality from two rows of the same kind. Take a source
row $(AC,B,Y)$ of types $D,X$, with tests $(AC)D/B/X$ and
$BX/C/D$. Take an independent row $(D,X,Z)$ of types $B,C$ in
the displayed site order, with tests $BD/C/X$, $CX/B/D$ and
$BZ/C/D$. On this table the global terms in \eqref{eq:rows}
sum to two and each row contributes minus two. This gives the
third separation.
\end{proof}

\subsection{All coefficients of the six-party bound}\label{sec:proj}

The three families restrict the full entropy table in different
ways. Do we still need all three to bound $L$ in terms of $T$
and $U$? For this question we can discard all other information
in the table. It is convenient to use the coordinates
\[
             (X_0,Y_0,Z_0)=(T,T+2U,L)
\]
and to write $\pi$ for the map taking a table to this triple.
We shall see that two independent rows give every improvement
on the basic bound obtainable with direct rows.

\begin{theorem}\label{th:proj}
We have
\begin{equation}\label{eq:cones}
 \pi(\mathcal B)=\pi(\mathcal S)\ \supsetneq\
 \pi(\mathcal I)=\pi(\mathcal A).
\end{equation}
Both projected cones obey
\begin{equation}\label{eq:bottom}
       X_0,Y_0\ge0,\qquad Z_0\ge\max\{0,X_0-Y_0\}.
\end{equation}
For the larger cone add just the first upper bound of
Table~\ref{tab:slopes}, and for the smaller add all ten. These
descriptions are exact.
\end{theorem}

\begin{table}[tbp]
\centering
\caption{Upper bounds $d Z_0\le a X_0+b Y_0$. The last column
gives the successive right endpoints on the upper boundary of
$\pi(\mathcal A)$, starting at ratio zero. The last interval
includes $T=0$.}\label{tab:slopes}
\begin{tabular}{@{}rrrr@{}}
\toprule
$a$ & $b$ & $d$ & $Y_0/X_0$\\ \midrule
6&9&4&$6$\\
2697&2818&1307&$1649/57$\\
519&481&224&$6421/221$\\
102819&86281&40331&$11737/360$\\
200777&159508&74708&$90816/2663$\\
333135&262301&122892&$58113/1678$\\
2498823&1926938&903472&$56827/1602$\\
86549&66006&30960&$653/18$\\
1516&1129&530&$51$\\
19&4&2&$\infty$\\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}
We first determine the larger cone. The lower bounds and the
first upper bound have nonnegative expansions in conditional
mutual informations. They imply that $X_0+Y_0$ is positive away
from the origin. Hence we can check the reverse inclusion on
the section $X_0+Y_0=1$, where it suffices to realise each vertex.

Recall the Bell pair tables $e_{ij}$ of Section~\ref{sec:sharp}.
We have
\[
\begin{array}{c|ccccc}
 &e_{DY}&e_{CX}&e_{YZ}&e_{BZ}&h_0\\ \hline
 (X_0,Y_0,Z_0)&(2,0,2)&(2,2,0)&(0,4,0)&(2,0,3)&(0,4,9).
\end{array}
\]
Rescaling to $X_0+Y_0=1$ gives all vertices of the larger section,
and each point belongs to $\pi(\mathcal S)$.

For the smaller cone each line has a certificate
\begin{equation}\label{eq:uppercert}
 m(aX_0+bY_0-dZ_0)=
 \sum_\nu r_\nu I(A_\nu:B_\nu\mid C_\nu)
        +\sum_\lambda s_\lambda F_\lambda
\end{equation}
with positive integer multipliers, using only two independent rows
in each $F_\lambda$. In fact these tests use at most two labels
in $W$ and one in $H$. Each test involves at most one of the
three labels $z,w,a$ in the notation of \eqref{eq:layout}.

The four Bell pair vectors in the display still give the lower
vertices and the first upper vertex. For the other ten upper
vertices we give integer tables, one at each intersection of
consecutive lines and one at $X_0=0$. To verify membership in
$\mathcal A$, minimise the test cost for each site, type and
column, then minimise the row cost for each triple, then choose
the two triples and their preparations. All these minimisations
are exact because the reference labels in different tests
can be reused freely. On seven labels there are
$7!+6\cdot7!/2=20\,160$ ordered arrangements with all six
entries nonempty. Either one label is left outside the rows or
two labels occupy one of the six positions.
Every minimum is nonnegative. The data and checks are described
in Appendix~\ref{app:certs}.

Thus $\pi(\mathcal A)$ contains every vertex of the smaller
section, while \eqref{eq:uppercert} bounds $\pi(\mathcal I)$
from above. Convexity proves \eqref{eq:cones}, since the only
point with $X_0+Y_0=0$ is the origin.
\end{proof}

To read off all coefficients in $L\le\alpha T+\beta U$, write
$(x,y,z)$ for a point of the projected cone. The condition becomes
\[
               (2\alpha-\beta)x+\beta y\ge2z .
\]
For fixed $x,y$ we need check only the largest possible $z$.
By homogeneity and convexity it suffices to test the two endpoints
$(2,0,3)$, $(0,1,2)$ and the nine points
$(1,\theta,(a+b\theta)/d)$ at the finite breakpoints $\theta$
in Table~\ref{tab:slopes}. These represent all vertices of the
upper boundary after rescaling to $x+y=1$. At the last breakpoint
and at $T=0$ we can take, in the original coordinates,
\[
             (T,U,L)=(4,100,446),\qquad(0,13,52).
\]

The second forces $\beta\ge4$ and the first gives
$4\alpha+100\beta\ge446$. Hence at $\beta=4$ the least $\alpha$
is $23/2$, attained by Theorem~\ref{th:short}. For $U\ge25T$
this is the strongest of the ten upper bounds.

\subsection{What is gained by varying the tests?}

The $7!$ permutations of \eqref{eq:short} together with all
two-source inequalities give just the first and last upper planes.
Indeed $8h_0+e_{YZ}$ and $16h_0+e_{BZ}$ belong to $\mathcal S$ and
satisfy all permutations by direct substitution. Their images,
$(0,36,72)$ and $(2,64,147)$, supply the two missing vertices.
Figure~\ref{fig:gap} compares the bounds. At $T=1$, $U=31/2$ the
two planes meet at $L=147/2$ while the direct rows give
$L\le 92381/1301$.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[x=.202cm,y=.64cm]
 \foreach \h in {0,2,4,6}{
   \draw[wireink!18] (0,\h)--(60,\h);
   \node[left] at (0,\h) {$\h$};}

 \fill[prep!16] (6,0)--(28.929825,2.153509)--(29.054299,2.16629)
 --(32.602778,2.559028)--(34.102891,2.731412)--(34.6323,2.79261)
 --(35.472534,2.891074)--(36.277778,2.986111)--(51,4.75)--(32,0)--cycle;
 \draw[wire] (0,7.3)--(0,0)--(60,0);
 \foreach \t in {0,6,15,24,32,41,51,60}{
   \draw[wire] (\t,0)--(\t,-.13);
   \node[below] at (\t,-.18) {$\t$};}
 \draw[prep,line width=1.35pt] (0,0)--(6,0)--(28.929825,2.153509)--(29.054299,2.16629)
 --(32.602778,2.559028)--(34.102891,2.731412)--(34.6323,2.79261)
 --(35.472534,2.891074)--(36.277778,2.986111)--(51,4.75)--(60,7);
 \draw[pairink,dashed,line width=.95pt] (0,0)--(32,0)--(60,7);
 \draw[prep,line width=1.35pt] (2,6.42)--(7,6.42);
 \node[anchor=west] at (8,6.42) {All direct rows};
 \draw[pairink,dashed,line width=.95pt] (2,5.42)--(7,5.42);
 \node[anchor=west] at (8,5.42) {All permutations of \eqref{eq:short}};
 \draw[wireink,thin] (32,0)--(32,2.492314);
 \fill[prep] (32,2.492314) circle[radius=1.55pt];
 \draw[flow] (25,3.8) node[left] {$6485/2602$} --(31.5,2.64);
 \node at (30,-1.23) {$(T+2U)/T$};
 \node[rotate=90] at (-4,3.6) {Decrease in the upper bound on $L/T$};
\end{tikzpicture}
\caption{For $T>0$ the ordinate is the basic upper bound on
$L/T$ less the bound obtained by the indicated method. The
additional gain from varying the tests is shaded. The curves
agree up to ratio $6$ and from $51$ onwards.}\label{fig:gap}
\end{figure}

Finally, if at least one of the seven systems is trivial, the
sharp upper bound common to all such specialisations is
\begin{equation}\label{eq:deletion}
                         L\le 3(T+U).
\end{equation}
Indeed, for each deletion $6(T+U)-2L$ admits a nonnegative
decomposition into basic inequalities. Further grouping preserves
these decompositions. Conversely the four Bell pairs above, together
with $e_{BY}$ of coordinates $(X_0,Y_0,Z_0)=(0,2,3)$, realise all vertices of
the section defined by \eqref{eq:bottom} and \eqref{eq:deletion}.
All five already have $A$ trivial. Thus the loss of one system
changes even the best coefficient of $U$, from four to three.

\section{What fails at four parties?}\label{sec:four}

Could a different choice of tests, or a longer sequence of
preparations, exclude any point of $\Sigma_4$? The obstruction
is the number of disjoint inputs that the rows require.

\begin{theorem}[Four parties]\label{th:four}
Every inequality obtained on four parties by the disjoint rows of
Theorem~\ref{th:rows} and the preparation trees of
Proposition~\ref{prop:trees} follows from strong sub-additivity
and weak monotonicity. This holds for any finite number of rows
of either kind, in any combination, and for arbitrary finite
preparation trees. The row entries may be any pairwise disjoint
blocks of the five labels including the purifier. Empty blocks
and unused labels are allowed, as are all admissible choices of
partners, reference marginals and tests. The parameter $b$ in
\eqref{eq:testrates} may be chosen
separately at each site.
\end{theorem}

\begin{proof}
Fix a table in $\Sigma_4$ and adjoin its purifying label by
complementation. It suffices to consider the two endpoints at
each test, since its contribution \eqref{eq:charges} is affine
in $b$. For row $i$ with entries $(a,c,z)$ let $f_i$ be the sum
of its preparation and test terms in \eqref{eq:rows}, with the
preparation costs of \eqref{eq:treecost}. We claim that
\[
 f_i\ge -I(a:c),\qquad
 f_i\ge0\quad\text{if any of }a,c,z\text{ is empty}.
\]
For a source row, \eqref{eq:treespare} gives
$-f_i\le \chi_p-3u_z$ with $\chi_p\le\min\{I(a:c),D_z\}$.
If $z$ is empty then $u_z=D_z$, proving the claim in this case.

For an independent row let $M$ be the type just before the
first split that assigns sites to both branches. As in
Section~\ref{sec:depth}, the costs up to the split cover
$3I(acz:M)$ by \eqref{eq:pathinc}. On each subsequent branch
the sites have total weight at most three, so the cost of each
enlargement covers the increase in the test savings on that
branch. Thus in bounding the savings by \eqref{eq:testlower} we
may use $M$ in place of each of the three partner types, giving
\[
 -f_i\le I(a:M)+I(c:M)+2I(z:M)-3I(acz:M).
\]
Each of the four summands before the subtraction is at most
$I(acz:M)$, so an empty entry makes the bound nonpositive. In general,
bounding the two copies of $I(z:M)$ this way leaves at most
$I(a:M)+I(c:M)-I(ac:M)=I(a:c)-I(a:c\mid M)$, as claimed.

Two rows with three nonempty entries each would require six
distinct labels. We have only five. Thus at most one row can
contribute negatively, irrespective of how often a label is
reused in the reference marginals. If there is such a row
$(a,c,z)$, then $a\subseteq R$ and $c\subseteq S$, whence
\[
 F=I(R:S)+\mathcal T(Z_*)+\sum_i f_i
   \ge I(R:S)-I(a:c)+\mathcal T(Z_*)\ge0
\]
by the chain rule and subadditivity. If there is no such row,
all terms in the sum are nonnegative.
\end{proof}

For the five-party inequality \eqref{eq:main} we can see this
directly. Choose disjoint blocks $A,B,C,D,X$ from the four labels
and their purifier. Take $Y$ to be the complement of $ABCDX$ in
these five labels. At least one block is empty. If it is one
of $A,B,C,D$, then $d=r+s-z\le\min\{r,s\}=0$. If $X$ is empty,
then $u_X=I(B:AC)\ge r\ge d$, and similarly $u_Y\ge s\ge d$ if
$Y$ is empty. In each case $d\le u$, which suffices in
\eqref{eq:compact} since $g\ge|\Delta|$.

We can also locate the loss in the experiment itself. When one
source is trivial, the cost of post-selection alone is at least
the entire excess $d$.

\begin{proposition}[Cost of omitting a source]\label{prop:four}
Let $\pi_n$ be the squared norm of the vector in \eqref{eq:branch}
and put $\ell_n=-\frac1n\log\pi_n$. If $X$ or $Y$ is trivial
and all four tests use the same $b$ between $r$ and $s$, then
\[
 \liminf_{n\to\infty}\ell_n
 \ge r+s-b+\max\{r,s\}-b\ge\min\{r,s\}\ge d .
\]
\end{proposition}
\begin{proof}
Suppose $X$ is trivial. The subnormalised state $\nu$ prepared by
$V_B J_X$ is independent of $AC$. By \eqref{eq:aux} the input
to $V_B$ is bounded above by $2^{-nS(B)+o(n)}\id$. By
\eqref{eq:innerleg} this gives
$\nu_{B_1}\lesssim2^{-nS(B)}\id$.
Apply $T=T_{AB_1}$ first. The input marginal is a product
$\sigma_A\otimes\nu_{B_1}$ with $\tr\sigma_A\le1$ and all subsequent
maps are contractions. Thus, by \eqref{eq:testleg},
\[
 \pi_n\le \tr[(\sigma_A\otimes\nu_{B_1})T^2]
 \lesssim 2^{-nS(B)}\norm T_\infty\norm{\tr_{B_1}T}_\infty
 \lesssim 2^{-n(r+s-b)}\norm T_\infty .
\]
Now $\norm T_\infty\lesssim 2^{n(b-\max\{r,s\})}$ by the proof of
Lemma~\ref{lem:test}. The case of $Y$ is symmetric.
\end{proof}

Return to the common fair bit on $ABCD$, with $X$ trivial and
$Y$ purifying. Then $r=s=z=u=1$ and $t=g=0$. The upper bound
\eqref{eq:cost} gives $\ell_n\to1$. Thus the normalisation in
any one of the three entropy estimates of Lemma~\ref{lem:three}
already costs the entire excess $d=1$.

Could we split the purifier into $XY$ by an isometry? The
four-party entropy vector leaves entropies such as $S(BX)$
undetermined. If one imposes only the basic constraints
and all disjoint-row inequalities on the extension, every point of
$\Sigma_4$ still has a feasible extension. Indeed take $X$ trivial.
Deleting a trivial label from every block recovers a construction
on at most five labels, so Theorem~\ref{th:four} applies. This argument
also works with any number of extra trivial labels. To make such a
split useful we would have to know more about a particular isometry.

\subsection{The four-party copy argument}\label{sec:zy}

Let us return to the classical copy lemma \eqref{eq:copy}.
We write the Zhang--Yeung inequality
as $Z_C\ge0$ \cite[Theorem~3]{DFZ}, where
\[
 \begin{aligned}
 G&=I(A:B\mid C)+I(A:B\mid D)+I(C:D)-I(A:B),\\
 T_L&=I(A:B\mid L)+I(A:L\mid B)+I(B:L\mid A),\qquad Z_C=G+T_C .
 \end{aligned}
\]
Here $T_L$ is defined for any system $L$ disjoint from $AB$.
For five jointly distributed random variables $A,B,C,D,L$,
Makarychev, Makarychev, Romashchenko and Vereshchagin
\cite[Theorem~1, $n=2$]{MMRV} proved $G+T_L\ge0$. Taking $L=C$
recovers the Zhang--Yeung inequality.

For any state on $ABCDR$ put $J=I(CD:R\mid AB)$. The classical
copy proof rests on the following identity, valid also for
quantum states.
\begin{equation}\label{eq:zycopy}
\begin{aligned}
 G+T_R+3J
 &=I(C:D\mid R)+I(AB:R\mid CD)\\
 &\quad+\sum_{(L,M)\in\{(C,D),(D,C)\}}\big[
 I(A:B\mid LR)+I(L:R\mid A)\\
 &\hspace{32mm}+I(L:R\mid B)+I(M:R\mid ABL)\big]\ge0 .
\end{aligned}
\end{equation}
In the classical case \eqref{eq:copy} gives $J=0$ and $T_R=T_C$,
hence $Z_C\ge0$. If we require a quantum extension of the input, even
the much weaker demand $T_R+3J\le nT_C+o(n)$ can fail on $n$ copies.
Take $(\ket{0000}+\ket{1111})/\sqrt2$. Here $G=T_C=0$, whereas
every extension of the pure tensor power is a product with $R$,
whence $J=0$ and $T_R=n$. In this example dephasing one qubit
preserves all proper marginals and makes the classical copy possible.

A post-selection proof along these lines would suffice if it produced
a state $\xi$ satisfying
\begin{equation}\label{eq:goal}
                (G+T_R+3J)_\xi\le n Z_C(\rho)+o(n).
\end{equation}
Now $G$ itself may change. To see why a favourable success probability need
not suffice, consider two tests sharing the same auxiliary register.

Take $n$ copies of $\rho_{ABCD}$ and supply $R$ independently
in the state $\omega_C=\rho_C^{\otimes n}$. Apply first $E_{AR}$
and then $E_{BR}$, the joint typical projections of
Section~\ref{sec:typ} for the marginals $AC$ and $BC$.
Write $p_n$ for the probability that both accept. For comparison,
on $\omega_{ABC}$ with $C$ renamed $R$, each projection changes
a purification by $o(1)$ in norm. The probability $b_n$ that
both accept on this input therefore tends to one. Applying data
processing for relative entropy \cite{Lindblad} to the binary
outcome gives
\[
 n I(AB:C)\ge b_n\log(1/p_n)-1 .
\]
The first test alone has probability $2^{-nI(A:C)+o(n)}$. Thus
\[
 \Pr(\text{second accepts}\mid\text{first accepts})
       \ge 2^{-nI(B:C\mid A)-o(n)} .
\]
The second projection can, however, take the accepted vector out of
the range of the first. The probability estimate does not give
\eqref{eq:goal}.

The two problems can also be distinguished at the level of formal
entropy vectors. Assign entropy $2$ to each of $A,B,C,D$, entropy $3$
to each pair except $CD$ which has entropy $4$, and entropy $4$ to
the larger sets. On adjoining the purifier $E$, we have
$S(E)=S(iE)=4$ for each $i\in\{A,B,C,D\}$. This is a basic table. By complementation it suffices
to check the unconditioned and singly conditioned inequalities, which
follow immediately from the entries. Yet $I(A:B)=1$ and all the
positive terms in $Z_C$ vanish. On the same table $z\ge2$ and $r,s\le1$
under every permutation of $ABCD$, so $d\le0$. The obstruction to
the five-party proof in this example is already present before any
choice of the auxiliary systems. Whether $\overline{\Sigma_4^*}$
is strictly contained in $\Sigma_4$ remains undecided by our argument.

\appendix
\section{Proof of the environment cutoff}\label{app:cutoff}
We prove Lemma~\ref{lem:cutoff}. Recall the preparation
$W=W_{X,B}$ of \eqref{eq:map}. We discard a subspace of the
environment $XB_2$ with projection $P$, leaving $J=(\id-P)W$.
Given an effect $F$ on $B_1L$, we want to know how much weight
the small eigenvalues of $J^\dagger FJ$ carry in $\omega_{XL}$.
The useful comparison is with a matrix element on the original
state, where the system $B$ is still present.

\subsection{Moving an output index to the input}\label{sec:reshape}

For a map $Z:X\to XB_1B_2$ we turn the output index of $B_2$ into
an input index of $B$. In the matching bases used in \eqref{eq:map}
this defines $N_Z:XB\to XB_1$ by
\[
           (N_Z)_{ui,xj}=Z_{uij,x}.
\]
Thus $x,u$ label the input and output of $X$, respectively, while
$i$ labels $B_1$ and $j$ labels $B_2$ or $B$ (Figure~\ref{fig:reshape}).

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
\foreach \x/\lab in {0/Z,7.6/{N_Z}}{
\begin{scope}[shift={(\x,0)}]
\draw[gate] (1.45,.42) rectangle (3.15,-1.62);
\node at (2.3,-.6) {$\lab$};
\draw[flow] (0,0) node[left] {$X$}--(1.45,0);
\draw[flow] (3.15,0)--(4.6,0) node[right] {$X$};
\draw[flow] (3.15,-.6)--(4.6,-.6) node[right] {$B_1$};
\end{scope}}
\draw[flow,pairink] (3.15,-1.2)--(4.6,-1.2) node[right,text=pairink] {$B_2\ (j)$};
\draw[flow,pairink] (7.6,-1.2) node[left,text=pairink] {$(j)\ B$}--(9.05,-1.2);
\node at (6.1,-.38) {$\longleftrightarrow$};
\end{tikzpicture}
\caption{Rearrangement of the indices of $Z$. In a matrix element of $N_Z$
the original $B$ is contracted with $B_2$ against $\bra{\Omega_{BB_2}}$.
Only the map on the left is applied in the experiment.}\label{fig:reshape}
\end{figure}

The point of this convention is that $W$ becomes a multiple of
a typical projection. Summing over matching indices gives two
identities, with identity operators on untouched systems implicit.
\begin{equation}\label{eq:N}
 N_W=\alpha_{X,B}E_{XB},\qquad
 \tr_B(N_Z^\dagger F N_Z)=Z^\dagger FZ .
\end{equation}
The first identity uses the relabelling of the output $B$ as $B_1$.
In the second, the trace over the input index $B$ on the left is
the contraction of the two output indices $B_2$ on the right.

The following estimate makes the contribution from the discarded
subspace small. It involves different marginals of the two vectors
in the matrix element. We shall exploit this freedom below.

\begin{lemma}[A bound on the discarded matrix element]\label{lem:reshape}
Let $Z:X\to XB_1B_2$ be a contraction and $P$ a projection on
$XB_2$. Suppose $\ket f$ on $XBLR$ has norm at most one and is
supported on a projection $P_*$ on $BR$. Then for every vector
$\ket\chi$ on $XB_1LR$,
\begin{equation}\label{eq:reshape}
 |\bra\chi N_{PZ}\ket f|^2
 \le \norm{\chi_{XR}}_\infty\,
      \norm{\tr_R P_*}_\infty\,\rank P .
\end{equation}
\end{lemma}
\begin{proof}
Write $\ket{\Omega_{BB_2}}=\sum_j\ket j_B\ket j_{B_2}$. By the
definition of $N_{PZ}$ the matrix element is
$(\bra\chi\otimes\bra{\Omega_{BB_2}})PZ\ket f$.
Since $Z$ acts only on $X$, we have $P_*Z\ket f=Z\ket f$.
Move $P$ and $P_*$ to the bra and use $\|Z\ket f\|\le1$.
By Cauchy--Schwarz the squared modulus is bounded by
\begin{align*}
 \norm{P_*P(\ket\chi\otimes\ket{\Omega_{BB_2}})}^2
 &\le \norm{\chi_{XR}}_\infty
        \tr[(\tr_R P_*)^{\mathsf T}\tr_X P]\\
 &\le \norm{\chi_{XR}}_\infty\norm{\tr_R P_*}_\infty\rank P .
\end{align*}
For the first inequality trace out $B_1L$, bound $\chi_{XR}$ by
its operator norm times the identity, and use
$\bra\Omega M\otimes L'\ket\Omega=\tr(M^{\mathsf T}L')$ in the
chosen bases.
\end{proof}

\subsection{Two approximations to the same vector}

\begin{proof}[Proof of Lemma~\ref{lem:cutoff}]
Suppose $F\in\spec{B_1L}{v}$ and set $K=J^\dagger FJ$. We compare
the subspace on which $K$ is small with the one on which $F$ is
large. In the matrix element of Lemma~\ref{lem:reshape} we can
approximate the original vector $\ket\Psi$ independently on the
two sides. This is important because the marginals $BR$ and $XR$
overlap. Controlling the largest eigenvalues of several marginals
of a single nearby state is the simultaneous smoothing problem
studied by Drescher and Fawzi \cite{DF}. Collins \cite{Collins}
showed that simultaneous typicality can fail for three overlapping
marginals. Here we can treat $BR$ and $XR$ separately.

\emph{The ket.}
Start with $\Pi_{XL}\Pi_B\Pi_{R}\ket\Psi$. Across $XL\mid BR$,
remove Schmidt terms whose squared coefficients are below
$2^{-n(S(XL)+2\eps)}$. The discarded squared norm is at most
$2^{-n\eps}$ by the rank of $\Pi_{XL}$. Denote the resulting vector by
$\ket\phi$ and the support of $\phi_{BR}$ by $P_*$. Then
$\|\ket\phi-\ket\Psi\|=o(1)$ and
\begin{align}
 \phi_{BXL}&\lesssim2^{-nS(B\mid XL)}\id_B\otimes\omega_{XL},
 \label{eq:ket1}\\
 \tr_{R}P_*&\lesssim2^{n(S(BR)-S(B))}\id_B .\label{eq:ket2}
\end{align}
For \eqref{eq:ket1}, first apply $\Pi_R$. The reduced operators on
$R$ and $BXL$ then have the same nonzero spectrum, so the latter
is bounded by $2^{-nS(R)+o(n)}\id$. The remaining projections
restrict its support to $\Pi_B\otimes\Pi_{XL}$, and the Schmidt
truncation can be performed on $XL$ alone. Now use
$\Pi_{XL}\lesssim 2^{nS(XL)}\omega_{XL}$ and $S(R)=S(BXL)$.

For \eqref{eq:ket2}, the lower
threshold on the surviving Schmidt coefficients gives
$P_*\le2^{n(S(XL)+2\eps)}\phi_{BR}$. Also
$\phi_B\le\Pi_B\omega_B\Pi_B$ because the other operations are
contractions on its complement. Now use $S(XL)=S(BR)$.

\emph{The bra.}
Fix $\lambda>0$, write $\iota=I(B:L\mid X)$, and set $v'=v+\lambda$.
Let $\ket{\Psi_{B\to B_1}}$ denote $\ket\Psi$ with $B$ relabelled
as $B_1$. Put
\[
 P_0=\indic{K<2^{-n(\iota+v'+\lambda)}},\qquad
 Q=\indic{F\ge2^{-nv'}},\qquad
 \ket\chi=Q\Pi_{XR}\ket{\Psi_{B\to B_1}},
\]
where $P_0$ acts on $XL$ and $Q$ acts on $B_1L$. By the hypothesis
on $F$ and typicality, $\ket\chi$ is within $o(1)$ of the relabelled
input. Also $\chi_{XR}\lesssim2^{-nS(XR)}\id$, since $Q$ acts on
the complement of $XR$. As $E_{XB}$ accepts $\ket\Psi$ with
probability tending to one, $E_{XB}\ket\chi$ is still within $o(1)$
of $\ket\Psi$, identifying $B_1$ with $B$. Hence
\begin{equation}\label{eq:scalar}
 c=\bra\chi E_{XB}P_0\ket\phi=\tr\omega_{XL}P_0+o(1).
\end{equation}
The right hand side is the weight of the small eigenvalues of $K$
in \eqref{eq:spec}, up to $o(1)$. We must show that $c$ tends to
zero for every $\lambda>0$.

\emph{The two matrix elements.}
Write $\alpha=\alpha_{X,B}$. By linearity and \eqref{eq:N},
\[
        \alpha E_{XB}=N_J+N_{PW},\qquad
        \tr_B(N_J^\dagger F N_J)=K .
\]
Since $\ket\chi$ lies in the range of $Q\le 2^{nv'}F$, the
contribution of $N_J$ satisfies
\begin{align*}
 \alpha^{-2}|\bra\chi N_J P_0\ket\phi|^2
 &\le \alpha^{-2}2^{nv'}\|\sqrt F\,N_J P_0\ket\phi\|^2\\
 &\lesssim 2^{n(v'+S(B\mid X)-S(B\mid XL))}
       \tr[\omega_{XL}P_0 K P_0]\lesssim2^{-n\lambda}.
\end{align*}
Here \eqref{eq:ket1} allows us to trace out $B$ using
\eqref{eq:N}. The exponent in the prefactor is $v'+\iota$, since
$S(B\mid X)-S(B\mid XL)=\iota$. The definition of $P_0$ gives the
last inequality.

The vector $P_0\ket\phi$ is still supported on $P_*$ on $BR$.
Lemma~\ref{lem:reshape} with $Z=W$ therefore bounds the other term by
\begin{align*}
 \alpha^{-2}|\bra\chi N_{PW} P_0\ket\phi|^2
 &\le\alpha^{-2}\norm{\chi_{XR}}_\infty
        \norm{\tr_R P_*}_\infty\rank P\\
 &\lesssim2^{n[S(B\mid X)-S(XR)+S(BR)-S(B)+S(X)+t]}\\
 &=2^{n(t-h_{\rm env})}.
\end{align*}
Here we used \eqref{eq:ket2} and \eqref{eq:rankR}. This calculation
explains the threshold in \eqref{eq:coherent}. The second term also
vanishes, since $t<h_{\rm env}$. By \eqref{eq:scalar} the weight of
$P_0$ tends to zero for every $\lambda>0$, proving \eqref{eq:row}.
\end{proof}

\section{Eliminating auxiliary types in source rows}\label{app:prune}

Take the two source rows $(A,C,X)$ and $(B,D,Y)$ in
Theorem~\ref{th:fiveclass}. Let $d_X,d_Y$ be their deficits
in \eqref{eq:sourcebound}. We seek the choices of auxiliary types
for which
\[
        G=I(AB:CD)+I(X:Y)-d_X-d_Y
\]
can be negative on the basic cone. Recall that $p_X,q_X$ are
the types supplied by the first and second preparations in the
row with source $X$, and similarly for $Y$.

\emph{First preparations.}
Put $L=AC$, $M=BD$, $p=p_X$, $k=p_Y$ and $O=(LXp)^c$. Dropping
$v_X\ge0$ in \eqref{eq:sourcebound} gives
\begin{equation}\label{eq:spare}
        d_X+3u_X+2t_X\le I(A:C)-I(A:C\mid p).
\end{equation}
Since $I(A:C)\le I(AB:CD)$, this gives
$G\ge I(X:Y)+3u_X+2t_X-d_Y$. We use this bound and its counterpart
with the two rows exchanged.

The two positive terms defining $d_X$ are bounded by $D_X$ and
$D_X+t_X$, respectively. Also $u_X-v_X=I(p:L)-I(X:O)$ by purity.
It follows that
\[
 d_X\le D_X-3u_X-2t_X-v_X
     \le\min\{I(X:O),I(X:p),I(X:L)\},
\]
where the last two bounds use $D_X\le I(X:p)+u_X$ and
$D_X\le I(X:L)+u_X$. If $p$ contains $M$ or if $p=Y$,
then $d_X\le I(X:Y)$. If $p$ contains $Y$, then
\[
 d_Y\le I(Y:k)\le I(Y:XL)\le I(X:Y)+u_X.
\]
Together with \eqref{eq:spare} this again makes $G$ basic.
An empty type is already excluded. Applying these arguments in
both rows leaves $p\in\{B,D\}$ and $k\in\{A,C\}$.

\emph{Second preparations.}
Write $M=pn,L=kk'$, where $n,k'$ denote the remaining single
labels. Thus $q_X$ is a nonempty subblock of $nXY$. If $q_X$
contains $X$, then $I(X:L\mid p)\le t_X$. Hence
\[
\begin{aligned}
 I(k:p)&\le I(k:X)+u_X\le I(X:Y)+I(k:X\mid Y)+u_X,\\
 I(k:X\mid Y)&\le u_Y+I(k:X\mid MY)=u_Y+I(k:X\mid k')\\
 &\le u_Y+I(k:p\mid k')+t_X .
\end{aligned}
\]
As $I(A:C)-I(A:C\mid p)=I(k:p)-I(k:p\mid k')$,
\eqref{eq:spare} gives $d_X\le I(X:Y)+u_Y$. If $q_X=nY$,
then $t_X=I(nY:L\mid X)$ by purity, and
$d_Y\le I(Y:XL)\le I(X:Y)+t_X$. Thus all choices considered so
far make $G$ basic. We are left with $q_X=n$ or
$Y$, and similarly $q_Y=k'$ or $X$.

To exclude $q_X=Y,q_Y=X$ simultaneously, put
$\chi=I(k:p)-I(k:p\mid k')$. Expansion by purity gives
\[
\begin{aligned}
 &I(X:Y)+u_X+t_X+u_Y+t_Y-\chi\\
 &\quad=I(k:p\mid nX)+I(k:nY\mid p)+I(p:k'\mid kn)\\
 &\qquad+I(p:kX\mid k')+I(k':Y\mid k)+I(n:X\mid k)+I(X:Y\mid p).
\end{aligned}
\]
Consequently $d_X\le I(X:Y)+u_Y+t_Y$, and \eqref{eq:spare}
for the other row finishes the reduction.

\section{Finite certificates}\label{app:certs}

The proofs of the two entropy inequalities are analytic. Here
we describe the finite calculations for the classifications,
the projected cones and the minimum number of direct inequalities
needed to prove \eqref{eq:short}.

The computational supplement \cite{Code}
is available on GitHub. The \texttt{anc} directory in the source
archive contains the code, data and certificates, with instructions
in \texttt{anc/README.txt}.
After extracting the archive, run \texttt{python3 anc/verify.py}
to check the direct rows, the tree bounds and the projections.
These checks require only Python 3.10 or later and its standard
library. Appendix~\ref{app:treedata} describes
how we determine which inequalities are indispensable.

\subsection{Coordinates and basic identities}

Choose one label as purifier. By complementation it suffices to
store the entropies of the nonempty subsets of the remaining
labels. Number these subsets by adding the powers $1,2,4,\ldots$
assigned to their members in the order $ABCDX$ or $ABCDXY$.
For example, $AC$ has index $1+4=5$. This is the binary mask
of the subset. After clearing denominators we can check a linear
identity by comparing its $31$ or $63$ integer coefficients.

In $I(i:j\mid K)$ we identify $K$ with its complement outside
$ij$. There are thus $\binom62 2^3=120$ and $\binom72 2^4=336$
elementary forms, respectively. Call a form \emph{tight} on a
table when it vanishes there. On the two separating tables of
Sections~\ref{sec:separation} and~\ref{sec:sharp} there are 62 and
189 tight elementary forms. Their coefficient vectors have ranks
30 and 62, respectively.

Testing whether a linear inequality follows from strong
sub-additivity and weak monotonicity is a linear programming
problem, as in the quantum entropy prover of Huang, Rippchen
and Berta \cite{HRB}. The dual problem asks for a decomposition
into basic inequalities. We certify that a form $H$ is basic by
giving an identity
$mH=\sum_{\nu}c_\nu I_\nu$ with $m$ a positive integer and the
$c_\nu$ nonnegative integers. The $I_\nu$ can be elementary or
block conditional mutual informations. When a certificate uses
an elementary term from the loss of a test, we must also verify
that the term occurs in a chain rule expansion of the loss.
For example, with $l=I(UV:WH)$ and $i=I(U:W)$,
\[
 l-i=I(V:WH\mid U)+I(U:H\mid W)
     =I(V:W\mid U)+I(UV:H\mid W).
\]
In splitting any one block term $I(A:B\mid C)$ we may use the
elementary term $I(a:b\mid CD)$ if $a\in A$, $b\in B$ and
$D\subseteq AB\setminus\{a,b\}$. Order $D\cap A$ and $D\cap B$
first in the two chain rules. We use only one such term from each
loss in a given identity.

For the 52 identities in Theorem~\ref{th:fiveclass}, $G'$ is
symmetric under interchanging columns. Interchanging rows as well
leaves four cases, $p_X=B$, $q_X\in\{D,Y\}$, $p_Y\in\{A,C\}$,
$q_Y=m_Y$. For each matching the program enumerates the assignments
of the remaining labels to $W,H$ or neither. It checks an identity
for every excluded choice and every conflicting pair, and evaluates
all allowed choices on the indicated tables. To count distinct
forms, expand them and choose a representative under all permutations
of the six labels. The witness for each indispensable pattern is tested
against every relabelling of all other patterns.

For the two independent rows of Appendix~\ref{app:six} one first
checks \eqref{eq:relax}. To each test assign the set of bit pairs
$(\epsilon_1,\epsilon_2)$ for which the loss $L_e$ in
\eqref{eq:sixloss} vanishes on the table \eqref{eq:fourh}.
These sets agree with the rule in Theorem~\ref{th:class}.
Each nonempty set fixes zero, one or both bits, so that pairwise
consistency suffices for a simultaneous assignment.
For Proposition~\ref{prop:mixed} the certificates are for the row
bounds before selecting tests. For each surviving arrangement the
program finds actual tests by minimising separately at each site.

\subsection{Checking the projections}

For the six-party projection in Section~\ref{sec:proj}, each
upper bound is certified by an identity of the form
\eqref{eq:uppercert} specifying every $F_\lambda$. In the other
direction we must show that every proposed ray is attained by
a table satisfying all the inequalities. We call such a table
a \emph{lift} of the ray.

For a proposed lift $h$, first minimise the cost $c_e(h)$ over
tests for each site, partner and column. Then minimise over the
types and matchings in each row. Write the resulting minimum,
including the preparation terms, for a row of kind $\sigma$
(source or independent) on $(a,c,x)$ as
$f_\sigma(a,c,x)$. The final minimisation at six parties is over
\[
 I_h(ab:cd)+I_h(x:y)+f_\sigma(a,c,x)+f_{\sigma'}(b,d,y)
\]
for the $20\,160$ layouts and both choices of each of $\sigma,\sigma'$.
We need only check the mixed case in one order, since the list of
layouts already includes the exchange of rows. Empty arguments and extra
rows have been dealt with in Section~\ref{sec:class}. The check
in \texttt{mixed.py} uses this procedure directly, independently
of both classifications. The tables in \texttt{mixed.json} project
onto all eleven upper rays. A ray can survive the addition of
new constraints even when its original lift does not. Of the eleven
tables supplied for the independent construction alone, nine fail
a mixed inequality. All eleven projected rays remain attainable.

\subsection{How many direct inequalities are needed for the short bound?}

Consider a proof of $Q=23T+8U-2L\ge0$ by nonnegative linear
combination. We allow arbitrarily many basic inequalities, two-source
inequalities and mixed inequalities. How many summands from two
independent rows are needed? The last column gives the coefficients
of these summands in a shortest proof.
\begin{center}
\begin{tabular}{@{}lcc@{}}
\toprule
Allowed summands & Minimum & Weights\\
\midrule
Symmetric forms $F^{\rm s}$ & 2 & $2/3,\ 1/3$\\
Directed forms & 2 & $1/4,\ 3/4$\\
Directed forms with singleton $W,H$ & 3 & $1/2,\ 1/4,\ 1/4$\\
\bottomrule
\end{tabular}
\end{center}
The two-term directed proof uses just one grouped test,
$ZB/DX/C$. The three identities are in \texttt{six/projection.json}.
Each directed summand uses two independent rows and one application
of strong sub-additivity to the selected state. In the first line
of the table we count the symmetric average $F^{\rm s}$ as one
summand.

For the lower bounds we use the tables and test directions in
\texttt{six/minimum.json}. In each case take a table $h$ satisfying
all the inequalities, with $Q(h)=0$ and strict inequality for
two-source and mixed forms having nonempty arguments. Terms reducing
to basic inequalities can always be expanded into elementary forms.
Every summand with positive coefficient must vanish at $h$.
Keeping every minimiser in the procedure above therefore lists
all possible summands $F$ from two independent rows.

A test direction is simply a vector on which we evaluate the
proposed linear identity. It need not be an entropy vector.
For each family there is a direction on which all the tight
elementary forms vanish and $F=Q=50$ for every candidate $F$.
Hence the coefficients of the candidates must sum to one.

\emph{Symmetric forms.}
Seven further directions give nonnegative values on every tight
elementary form. For each candidate $F$ at least one of these
directions gives $F>Q$, excluding a proof with that sole candidate.

\emph{Directed forms.}
A second direction vanishes on the tight elementary forms and gives
$F-Q=3$ or $-1$ on every candidate. A single summand is therefore
impossible. Two summands would need coefficients $1/4$ and $3/4$,
respectively.

\emph{Directed forms with singleton references.}
For this restriction we use sixteen additional directions. All are
nonnegative on the tight elementary forms and on $F-Q$ for every
candidate of the first kind ($F-Q=3$ on the second direction).
For each candidate of the second kind, one of these directions
gives $F-Q>0$. Evaluating on that direction excludes any pair
containing this candidate.

\section{Five-party trees and their certificates}\label{app:treedata}

\subsection{Minimisation on an entropy table}\label{app:budget}

The strict inclusions in \eqref{eq:depthchain} can be checked
without enumerating the indispensable inequalities. Fix a basic
table, a test site $e$ and its column. Starting with a register
of type $r$, let $V_j(r)$ be the minimum cost of the branch serving
$e$, including the final test, with at most $j$ enlargements.
Since discarding a subblock is free, $V_0(r)$ is the minimum test
cost over all partners contained in $r$, both orders of the pair
and all choices of reference blocks. For $L=\{e\}$ we have
\begin{equation}\label{eq:pathdp}
 V_{j+1}(r)=
 \min_{\substack{p\subseteq r\\q\subseteq(pL)^c}}
       \{3I(q:L\mid p)+V_j(pq)\}.
\end{equation}
We first discard everything outside $p$ and then adjoin $q$.
The choice $q=\varnothing$ permits a shorter path.

Before the split we must supply both sites of the row. For each
current type, minimise the sum of the two branch costs over all
partitions of that type. This gives the cost of splitting
immediately. Starting from these values, iterate
\eqref{eq:pathdp} with $L$ containing both sites until the values
stop changing. There are finitely many types and all costs of
moving between them are nonnegative, so a minimising path need
never visit a type twice. Add the outer costs, minimise over the
initial types and finally minimise over the $720$ layouts with the
global terms included. The two rows can be minimised independently
since comparison types can be reused.

For the first depth witness multiply the table $f_0$ of
Section~\ref{sec:separation} by $37$. Subtract eight from each
of the entries $C,D$ and six from $CD$, making the same changes
on the complements. The other three
tables are in \texttt{anc/trees/normal-form/branches.json}.
The program \texttt{normal.py} there checks every minimum and
each of the four individual experiments in the proof of
Theorem~\ref{th:depth}. The eight lifts for
Theorem~\ref{th:treeproj} are in \texttt{lifts.json} in the same
directory.

For the total number of maps, reserve one $J$ per row and divide
the remaining budget of $W$ maps between the rows. At a split,
divide the available budget between the branches. At each type
minimise over splitting immediately and spending one unit to
enlarge first, allowing free deletions in either case.
The table for Figure~\ref{fig:longtree}, in the mask order of
Appendix~\ref{app:certs}, is
\[
\begin{array}{rrrrrrrr}
551&551&738&551&735&738&920&551\\
738&735&920&738&917&917&1096&548\\
735&734&921&737&553&921&737&734\\
921&918&734&921&735&734&548&
\end{array}
\]
It satisfies all $120$ elementary inequalities. With two $J$ and
budgets of zero through fourteen $W$, respectively, the minima are
\[
 548,\ 283,\ 18,\ 18,\ 12,\ 12,\ 6,\ 6,\ 6,\ 6,\ 0,\ 0,\ 0,\ 0,\ -6 .
\]
This check is implemented independently in
\texttt{anc/trees/total5.py}. It allows arbitrary types on both
sides of the split and throughout the common path.

\subsection{Screening and elimination}\label{app:elimination}

\emph{Which forms survive?}
Recall the five tables of Section~\ref{sec:treecount} and the
lower bound $G$ obtained by assigning $-I(e:r_0)$ to the branch
starting at $r_0$ and serving $e$. After reducing the common path
each row has two choices for $p$, two for $q$ and two matchings.
Of the resulting $64$ configurations, $16$ give a basic $G$.
In $32$ cases $G$ is negative on just one of the five tables and
in $16$ cases it is negative on three.

To compute the loss $F-G$ we need only consider tests in which
$U,V,W,H$ are nonempty and together omit at least one label.
Indeed, if they exhaust the purification, then
\[
 l-i-j=I(U:H\mid W)+I(V:W\mid H)\ge0
\]
by purity. Such a test has nonnegative cost, and the saving at
the other site is at most the cost of preparing the row.
This leaves at most two labels for the final partner, since the
site and the two reference blocks use at least three. Nor can a
reduced path pass through the full set of five labels outside its
site. This set is comparable with every type, so it could only be
the peak of a path with two steps. Such a peak is the union of
the starting singleton and the final partner, of size at most three.

Consequently the elementary terms in \eqref{eq:pathloss} and
\eqref{eq:testlower} can be taken with both the conditioning set
and its complement outside the two arguments nonempty. For instance
\[
 I(UW:VH)-I(W:H)=I(U:V\mid W)+I(U:H\mid WV)+I(W:V\mid H).
\]
There are $105$ such elementary forms. For fixed $G$ let $M$
consist of the tables on which $G<0$. Record the zero set in $M$
of each elementary form. If the terms occurring in $F-G$ have no
common zero in $M$, take a minimal collection $K$ with this property.
It has at most three members, since one positive term per table
suffices. For each such collection the file \texttt{cmi5.json.gz}
in \texttt{anc/trees} supplies a basic decomposition of
$G+\sum_{j\in K}I_j$. Adding back the remaining terms proves that
$F$ is basic. For $|K|=0,1,2,3$ there are respectively
$16,1836,1140,588$ distinct identities. This proves \eqref{eq:screen}.
Enumerating the reduced paths and tests with zero loss on a common
table in $M$ leaves $1\,411\,981\,312$ directed choices for the
fixed layout, before identifying equal forms.

\emph{Which forms can imply one another?}
Fix the preparations up to the split and the matchings. Each of
the four branches then contributes a coefficient vector chosen
independently from a finite list. We call such a set of choices
a product. To minimise a linear functional over a product it
suffices to minimise over the four lists separately.

The program \texttt{faces5.py} specifies supporting tables
$z_0,z_1$ and checks all $90$ distinct relabellings of $f_0$
and $180$ of $f_1$, relabelling $z_a$ along with $f_a$. On each
product the minimum at $z_a$ is nonnegative. When it is zero,
the minimisers are precisely the choices giving $-2$ at $f_a$.
Every elementary form tight at $z_a$ is also tight at $f_a$.

A nonbasic form is negative on at most one relabelling of $f_0$.
If there is none, it is negative on a unique relabelling of $f_1$.
Thus we count first the classes on the face defined by $z_0$ and
then the remaining classes on the face defined by $z_1$. We discard
the overlap only after checking implications.

On either face the set of nonbasic coefficient vectors has the form
\[
 \mathcal X=\bigcup_t\Big(v_t+\sum_{j\in P_t}L_j\Big).
\]
Here $t$ indexes the products, $v_t$ is the fixed contribution and
the sum means choosing one vector from each of the four lists
$L_j$, $j\in P_t$, and adding them. There are $64$ products on the
first face and $128$ on the second. We identify two products if
a permutation fixing $f_a$ takes one to the other, and take one
representative from each class.
We must still test the points of each representative against
all possible competitors.

On the second face we can reduce the set of competitors as well.
Let $q(J)=1$ if $J$ is nonempty and proper and contains both or
neither of $X,Y$, and zero otherwise. The functional $q-3f_1$
vanishes on the elementary forms tight at $z_1$ and is constant
on each product. It gives zero on $64$ products and four on the rest.
Every product can be taken to one of the former by a permutation
fixing $f_1$.
Any implication of a point with value zero can use only points
of value zero. Thus on the second face we henceforth restrict
$\mathcal X$ to the exposed subface $(q-3f_1)(x)=0$, keeping
all $64$ products at that level.

\emph{Testing a single point.}
Let $\mathcal J$ be the set of elementary forms tight at $z_a$. A point
$x\in\mathcal X$ is indispensable if and only if there is a
functional strictly positive on
\[
       \mathcal J\ \cup\ \{y-x:y\in\mathcal X,\ y\ne x\}.
\]
Indeed, either the origin is strictly separated from the convex
hull of this finite set or it lies in that hull. In the latter
case we have a nontrivial nonnegative combination equal to zero.
It must involve a difference $y-x$, since every elementary form
takes the value two on $b(J)=|J|(6-|J|)$. Collecting the
coefficients of $x$ and dividing by their sum gives an expression
for $x$ as a convex combination of other points plus basic terms.
Conversely every such expression precludes strict separation.

On the first face the displayed directions span a space of
dimension $26$. On the second face the dimension is $25$ for
all $128$ products and drops to $24$ on the exposed subface
used in the test. The program \texttt{prepare5.py} checks these
ranks by integer elimination and verifies that the coordinate
projections preserve the dimensions $26$ and $24$ used in the
two tests. Thus no implication is lost by the change of coordinates.

To check a proposed functional we minimise separately in the four
lists of each product. A minimising vector different from $x$ must
have strictly larger value. If we find $x$ itself, we check each
single change for a tie. This suffices, since any simultaneous
change has a cost equal to the sum of the individual changes.
Thus $x$ can have several representations but no distinct vector
can tie with it. Conversely a
certificate of redundancy for a partial choice works for every
completion if the competing products contain the same unassigned
sets. Indeed the remaining terms cancel from every difference.
This permits elimination on pairs and triples before testing
complete choices.

\begin{center}
\begin{tabular}{@{}lrr@{}}
\toprule
 & $f_0$ & $f_1$\\
\midrule
Elementary forms tight at $z_a$ & 42 & 50\\
Products up to permutations fixing $f_a$ & 10 & 32\\
Full choices tested & $211\,841$ & $6\,751\,813$\\
Indispensable, with repetitions & $84\,808$ & $1\,839\,308$\\
Already counted on the first face & 0 & $25\,440$\\
Other repetitions & $33\,113$ & $212\,745$\\
Remaining classes & $51\,695$ & $1\,601\,123$\\
\bottomrule
\end{tabular}
\end{center}
For the count we identify equal vectors and those related by
permutations fixing the chosen table. There are eight such
permutations for $f_0$ and four for $f_1$. In exactly $138$
classes a nonidentity permutation fixes the vector itself.
In each case it is unique and exchanges three pairs of labels.
Every other class contains $6!=720$ distinct labelled vectors. Thus
there are three inequivalent choices of purifier in each of the
$138$ classes and six in every other class.

The program \texttt{solver.cpp} uses numerical search to propose
a separating functional or a positive dependence. It accepts a
decision only after checking strict integer scalar products or an
integer identity. The check is performed during enumeration.
The supplement supplies the complete catalogue, the generators
of the certificates and the verification code. To regenerate the
elimination run \texttt{python3 anc/trees/verify5.py --full} with
a C++17 compiler. The catalogue can be read independently with
\texttt{anc/trees/catalogue.py}.

\section{Six-party classifications for direct rows}\label{app:six}

Here we give the two classifications used to describe the
six-party constructions in Section~\ref{sec:sharp}. We use the
direct rows of Theorem~\ref{th:rows}, allowing arbitrary disjoint
blocks of the seven labels as inputs, with unused labels permitted.
For two independent rows we determine exactly
which choices of tests give a nonbasic inequality. For a source
row and an independent row we determine the arrangements of
sites and auxiliary types for which some such tests exist.

\subsection{Which tests can be used together?}\label{sec:star}

Write the two independent rows as $(x,y,z)$ and $(u,v,w)$ in
column order. Outside the first row the labels are partitioned
into the two auxiliary types $P,Q$ and the remainder $O=(xyzPQ)^c$.
Suppose one site of the first row contains more than one label.
At most three labels then remain outside that row. Either one of
$P,Q,O$ is empty or they are singletons and one of them lies in
$w$. By \eqref{eq:deficit} the first deficit is at most $I(z:w)$.
The second is at most $I(u:v)\le I(xu:yv)$, so the inequality
is basic. The same argument applies with the rows exchanged.
Hence the only possible layout for a nonbasic inequality is
\begin{equation}\label{eq:layout}
 \begin{array}{c|ccc}
       & R&S&E\\ \hline
      1&x&y&z\\
      2&u&v&w
 \end{array}
 \qquad
 \mathcal O=\{x,u,y,v\},\qquad \mathcal Z=\{z,w,a\},
\end{equation}
where $a$ is outside both rows and may occur in a test. We call
the labels of $\mathcal O$ ordinary and those of $\mathcal Z$
special. In particular $a$ is special.

The issue is whether all six tests admit a common separating
table. There are four tables to consider, indexed by a pair of
bits $(\epsilon_1,\epsilon_2)$, one for each row. Each test
imposes conditions on these same two bits.

\begin{theorem}\label{th:class}
For independent preparations, all inequalities through five parties
are basic. At six parties a directed generator is nonbasic precisely
when it has the form \eqref{eq:layout}, the auxiliary types in the
two rows are $\{u,v\}$ and $\{x,y\}$ respectively, and a single
choice of $(\epsilon_1,\epsilon_2)$ satisfies the following rules
for all six tests. In every test $UV/W/H$ both $W,H$ must be nonempty.
\begin{enumerate}
\item If $UVWH$ contains at most one special label, require
$\epsilon_i=0$ for every row $i$ contained in $UVWH$.
Waive this condition for row $i$ if the tested site is in
$S$ or $E$ and the whole row lies in $UW$.
\item A test containing more than one special label is allowed only
on $S$. In the row containing $U$ denote the other ordinary label
by $j$ and the special one by $b$. For $(W,H)=(jb,a)$ both bits
must be one. For $(W,H)=(ba,j)$ the opposite row's bit must be one.
These are the only additional possibilities.
\end{enumerate}
\end{theorem}

For these auxiliary types, if both reference blocks in every test
are singletons, the rule reduces to requiring at most one special
label per test. Indeed $(0,0)$ then works for all six tests. For
larger reference blocks, two tests that are individually
admissible can impose contradictory conditions on the same bit.

\begin{proof}
\emph{The auxiliary pairs.}
Recall the preparation terms $D_i,C_i$ in \eqref{eq:indpar}.
For $M=PQ$ in the first row put
\[
 A_1=I(x:M)+I(y:M)+2I(z:M)-3D_1,\qquad
 B_1=I(P:xyz)+I(Q:xyz)-D_1
\]
and similarly for row two. Both expressions bound the deficit from
above. For $A_1$ enlarge the partners. For $B_1$ keep one term of
each type and bound the other two by $D_1$. With
$B_0=I(xu:yv)+I(z:w)$ we thus have
\begin{equation}\label{eq:relax}
                  2F\ge 2B_0-\sum_i(A_i+B_i).
\end{equation}
For a nonbasic inequality each of $P,Q,O$ must be nonempty,
and none can equal $\{w\}$, by \eqref{eq:deficit}. Thus $w$
belongs to a block of size two. There are three choices of its
companion and three choices of which block is $O$. The same holds for $z$ in the
other row. The 81 possibilities reduce to 25 under row exchange
and simultaneous exchange of the first two columns, symmetries
of the lower bound in \eqref{eq:relax}. For 24 of them the right
hand side is basic, by the identities in the supplement. This
leaves exactly the two indicated pairs.

\emph{Sufficiency of the rule.}
For these pairs write $G=B_0-A_1-A_2$ and let $M_e$ be the union
of the two auxiliary types in the row of site $e$. Then
\begin{equation}\label{eq:sixloss}
 F=G+3(C_1+C_2)+\sum_e L_e,\qquad
 L_e=c_e+w_e I(e:M_e)\ge\Lambda_e\ge0 ,
\end{equation}
where $w_e$ is the site weight in \eqref{eq:testlower}.
For bits $\epsilon_1,\epsilon_2$ define $h_{\epsilon_1\epsilon_2}$
as follows. Choose between $J$ and its complement so that $J$
contains at most one special label and write $k=|J\cap\mathcal O|$.
For $t_1=xyz,t_2=uvw$ put
\begin{equation}\label{eq:fourh}
 h_{\epsilon_1\epsilon_2}(J)=
 \begin{cases}
  k+2\id_{\{k>0\}}, & J\cap\mathcal Z=\varnothing,\\
  4+k-2\sum_{i=1}^2\epsilon_i\id_{\{t_i\subseteq J\}},
      & |J\cap\mathcal Z|=1 .
 \end{cases}
\end{equation}
On each of these four tables the elementary forms are nonnegative,
$G=-2$ and both $C_i$ vanish for every order of the sites.
Evaluation of $L_e$ gives zero precisely when the test at $e$
satisfies the rule for the chosen bits. Thus a common assignment
gives $F=-2$ on the corresponding basic table.

\emph{Necessity of the rule.}
Each of the six sites has two possible partners, and either member
of the pair can be $U$. Each remaining label can enter $W,H$ or
neither. Excluding empty reference blocks gives
$6\cdot2\cdot2(3^5-2\cdot2^5+1)=4320$ choices of a single test.
Of these, $3696$ admit no bit assignment. Nine
identities of the form $G+J_e\ge0$, with $J_e$ an elementary term
bounded by $L_e$, cover these exclusions by symmetry and the chain
rule. A conflict among individually admissible choices forces
opposite values on one bit, hence already occurs in a pair of
tests. Six identities $G+J_e+J_f\ge0$ cover the 2976 conflicting
pairs at distinct sites. Appendix~\ref{app:certs} describes the
verification, including the direct evaluation of \eqref{eq:fourh}.
\end{proof}

For a fixed site and partner there are $64,68,24$ individually
admissible tests on $R,S,E$ respectively. The four additional tests
on $S$ really enlarge the family. For example take $JKN=xyz$ and
$PQ=uv$ in the first row, $JKN=uvw$ and $PQ=xy$ in the second.
Use, in order,
\[
\begin{array}{ccc}
 xu/v/a&vy/uw/a&zu/y/v\\
 ux/v/a&vy/uw/a&wx/y/v .
\end{array}
\]
The middle tests require both bits to be one. A table in the
supplement gives $F=-4$ while satisfying every independent
inequality with at most one special label per test, and every
inequality with two source rows.

\subsection{What changes if the rows are different?}\label{sec:mixed}

At six parties it is possible to use the two preparations side by
side. There is now an important distinction between grouping a
\emph{site} and making a substitution throughout an inequality. For
example, a site $AC$ can be tested as a whole in one row while the
labels $A,C$ are used separately as auxiliary types in the other.
A global substitution of $AC$ into a five-party inequality would
miss this freedom.

The following describes exactly the mixed arrangements for which
\emph{some} tests yield a nonbasic inequality. Denote the source row
by $(A,C,X)$, the independent one by $(B,D,Y)$, and the seventh
label by $Z$. Use lower case $p,q$ for the source row's types and
upper case $P,Q$ for the independent pair.
\begin{proposition}\label{prop:mixed}
Up to relabelling and exchanging the two site columns, there are
two possibilities.
\begin{enumerate}
\item With $Z$ outside the rows, $\{P,Q\}=\{A,C\}$. For
$p\in\{B,D\}$ take any nonempty block $q$ of at most two labels
in $\{B,D,Y,Z\}\setminus\{p\}$. The other possibility is $p=BD$
and $q=Y$ or $Z$.
\item With $Z$ joined to the site $A$, choose two distinct members
of $\{A,C,Z\}$ as $P,Q$. Then $p$ is $B$ or $D$ and $q$ is
the other member or $Y$.
\end{enumerate}
Both source matchings and all orders $J,K,N$ with either order of
the independent pair are possible.
\end{proposition}
\begin{proof}
Consider the partition of the labels outside the independent row
into $P,Q,O$. Joining $Z$ to a site of that row leaves only three
external labels, one of them $X$. Joining $Z$ to the source $X$
leaves only two external labels outside the enlarged source. In
either case some block of the partition is empty or contained in
the source. Thus \eqref{eq:deficit} bounds the independent row's
deficit by $\mathcal T(Z_*)$, and $I(R:S)$ covers the source row.
Up to exchanging the first two columns, $Z$ can therefore only
lie outside both rows or join $A$ to form the site $AZ$.

For each of these two layouts we bound the deficits by
\eqref{eq:sourcebound} and \eqref{eq:deficit}, or directly by
\eqref{eq:testlower}. The supplement gives nonnegative elementary
expansions excluding all but $336$ of the $230\cdot300$
arrangements in the first case and $288$ of the $62\cdot300$ in
the second. The survivors are precisely the listed choices.
For each one, minimising the test costs on the supplied tables
gives a negative value of $F$ on at least one table. This is
checked for both orders of the site columns.
\end{proof}

The minimisation in Section~\ref{sec:proj} includes all the tests
of both kinds of row, independently of these classifications.


\begin{thebibliography}{99}
\small

\bibitem{Pippenger}
N. Pippenger, The inequalities of quantum information theory,
\emph{IEEE Trans. Inf. Theory} \textbf{49}, 773--789 (2003).
\doi{10.1109/TIT.2003.809569}.

\bibitem{CDW}
M. Christandl, B. Durhuus and L.~H. Wolff, Tip of the quantum entropy
cone, \emph{Phys. Rev. Lett.} \textbf{131}, 240201 (2023).
\arxiv{2306.00199}.

\bibitem{LR}
E.~H. Lieb and M.~B. Ruskai, Proof of the strong subadditivity of
quantum-mechanical entropy, \emph{J. Math. Phys.} \textbf{14},
1938--1941 (1973). \doi{10.1063/1.1666274}.

\bibitem{LW}
N. Linden and A. Winter, A new inequality for the von Neumann entropy,
\emph{Commun. Math. Phys.} \textbf{259}, 129--138 (2005).
\arxiv{quant-ph/0406162}.

\bibitem{CLW}
J. Cadney, N. Linden and A. Winter, Infinitely many constrained
inequalities for the von Neumann entropy, \emph{IEEE Trans. Inf. Theory}
\textbf{58}, 3657--3663 (2012). \arxiv{1107.0624}.

\bibitem{Majenz}
C. Majenz, \emph{Entropy in quantum information theory --- communication
and cryptography}, Ph.D. thesis, University of Copenhagen (2017).
\arxiv{1810.10436}.

\bibitem{Peng}
X. Peng (contributor), Nonpolyhedrality of the quantum entropy cone,
\href{https://hexagonmath.org/2612.02058v1}{Hexagon 2612.02058v1}
(2026).

\bibitem{ZY}
Z. Zhang and R.~W. Yeung, On characterization of entropy function via
information inequalities, \emph{IEEE Trans. Inf. Theory} \textbf{44},
1440--1452 (1998). \doi{10.1109/18.681320}.

\bibitem{DFZ}
R. Dougherty, C. Freiling and K. Zeger, Non-Shannon information
inequalities in four random variables (2011). \arxiv{1104.3602}.

\bibitem{Sun}
H. Sun, Which classical entropy inequalities hold for quantum states?
A five-party counterexample and the pure Gaussian cone (2026).
\arxiv{2612.03820}.

\bibitem{Fanizza}
M. Fanizza, Quantum entropies violate classical entropy inequalities
without entanglement (2026). \arxiv{2612.06097}.

\bibitem{HOW}
M. Horodecki, J. Oppenheim and A. Winter, Quantum state merging and
negative information, \emph{Commun. Math. Phys.} \textbf{269},
107--136 (2007). \arxiv{quant-ph/0512247}.

\bibitem{CC}
L. Csirmaz and E.~P. Csirmaz, Information inequalities for five random
variables, \emph{Computation} \textbf{14}, 42 (2026).
\doi{10.3390/computation14020042}.

\bibitem{Matus}
F. Mat\'u\v{s}, Infinitely many information inequalities,
in \emph{Proc. IEEE Int. Symp. Inf. Theory}, 41--44 (2007).
\doi{10.1109/ISIT.2007.4557201}.

\bibitem{KRS}
R. K\"onig, R. Renner and C. Schaffner, The operational meaning of
min- and max-entropy, \emph{IEEE Trans. Inf. Theory} \textbf{55},
4337--4347 (2009). \arxiv{0807.1338}.

\bibitem{Schumacher}
B. Schumacher, Quantum coding, \emph{Phys. Rev. A} \textbf{51},
2738--2747 (1995). \doi{10.1103/PhysRevA.51.2738}.

\bibitem{HT}
M. Hayashi and M. Tomamichel, Correlation detection and an operational
interpretation of the R\'enyi mutual information, \emph{J. Math. Phys.}
\textbf{57}, 102201 (2016). \arxiv{1408.6894}.

\bibitem{ZZHE}
M. \.{Z}ukowski, A. Zeilinger, M.~A. Horne and A.~K. Ekert,
``Event-ready-detectors'' Bell experiment via entanglement swapping,
\emph{Phys. Rev. Lett.} \textbf{71}, 4287 (1993).
\doi{10.1103/PhysRevLett.71.4287}.

\bibitem{ON}
T. Ogawa and H. Nagaoka, Strong converse and Stein's lemma in quantum
hypothesis testing, \emph{IEEE Trans. Inf. Theory} \textbf{46},
2428--2433 (2000). \arxiv{quant-ph/9906090}.

\bibitem{FR}
O. Fawzi and R. Renner, Quantum conditional mutual information and
approximate Markov chains, \emph{Commun. Math. Phys.} \textbf{340},
575--611 (2015). \arxiv{1410.0664}.

\bibitem{BBH}
M. Berta, F.~G.~S.~L. Brand\~ao and C. Hirche, On composite quantum
hypothesis testing, \emph{Commun. Math. Phys.} \textbf{385},
55--77 (2021). \arxiv{1709.07268}.

\bibitem{MMRV}
K. Makarychev, Y. Makarychev, A. Romashchenko and N. Vereshchagin,
A new class of non-Shannon-type inequalities for entropies,
\emph{Commun. Inf. Syst.} \textbf{2}, 147--166 (2002).
\doi{10.4310/CIS.2002.v2.n2.a3}.

\bibitem{Lindblad}
G. Lindblad, Completely positive maps and entropy inequalities,
\emph{Commun. Math. Phys.} \textbf{40}, 147--151 (1975).
\doi{10.1007/BF01609396}.

\bibitem{DF}
L. Drescher and O. Fawzi, On simultaneous min-entropy smoothing,
in \emph{Proc. IEEE Int. Symp. Inf. Theory}, 161--165 (2013).
\arxiv{1312.7642}.

\bibitem{Collins}
B. Collins, The failure of simultaneous quantum typicality (2026).
\arxiv{2609.25726}.

\bibitem{Code}
M. Berta, M. Fanizza and T.~C. Fraser, Computational
supplement to \emph{The quantum entropy cone beyond strong
sub-additivity} (2026).
\href{https://github.com/fanizzamarco/quantum-entropy-cone}{GitHub repository
\texttt{fanizzamarco/quantum-entropy-cone}},
\href{https://github.com/fanizzamarco/quantum-entropy-cone/blob/paper-v2/five-party-postselection-source.zip}{source archive, tag \texttt{paper-v2}}.

\bibitem{HRB}
S.-L. Huang, T. Rippchen and M. Berta, Quantum Entropy Prover,
in \emph{Proc. IEEE Int. Symp. Inf. Theory}, 1--6 (2025).
\arxiv{2501.16025}.

\end{thebibliography}
\end{document}